\documentclass[11pt,a4paper]{article}

\usepackage{amssymb,amsmath,amsthm}
\usepackage{mathrsfs}

\numberwithin{equation}{section}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[thm]{Definition}

\begin{document}

\title{Five squares from three numbers: effective finiteness}

\date{December 15, 2026}

\author{A. Dujella and S. Slijep\v{c}evi\'{c}}

\maketitle

\begin{abstract}
Problem 5.18 in the list of open problems on Diophantine tuples \cite{locbib:Dujella2026c} asks whether $(5,7,24)$ is the only triple of integers $1<a<b<c$ such that $c+1$, $ab+1$, $ac+1$, $bc+1$ and $abc+1$ are all perfect squares. We prove that there are only finitely many such triples. More precisely, if $m=\lceil c/\sqrt{ab+1}\,\rceil$, then every such triple other than $(5,7,24)$ satisfies $5\le m<2^{8300}$ and $\log(c+1)<2m^{500000}$; in particular, every solution satisfies $\log\log(c+1)<2.88\cdot10^{9}$. The bound for $m$ comes from integer linear forms in three quantities attached to the triple, with coefficients that are explicit polynomials in $m$ of Pad\'e type. For fixed $m$, the bound for $c$ follows from a theorem of B\'erczes, Evertse and Gy\H{o}ry on hyperelliptic equations. The proof uses four short exact computations. We also determine the geometric Mordell--Weil rank of the associated elliptic K3 surface to be $3$, and show that its Mordell--Weil group over $\mathbb Q(m)$ is isomorphic to $\mathbb Z^3$. Whether $(5,7,24)$ is the only solution remains open.
\end{abstract}

\section{Introduction} \label{sec:intro}

A set of positive integers is called a \emph{Diophantine $m$-tuple} if it has $m$ elements and the product of any two of them, increased by $1$, is a perfect square. The first Diophantine quadruple, $\{1,3,8,120\}$, was found by Fermat; for the history of the subject and its present state we refer to the book \cite{locbib:Dujella2024}. Two recent papers add the condition that the product of all elements, increased by $1$, is also a square. Dujella and Szalay \cite{bib:dujella2025} proved that there are infinitely many triples of integers $a,b,c>1$ for which $ab+1$, $ac+1$, $bc+1$ and $abc+1$ are perfect squares. Dujella, Kazalicki and Petri\v{c}evi\'c \cite{bib:dujella2026a} proved that no triple of positive integers makes the seven numbers $a+1$, $b+1$, $c+1$, $ab+1$, $ac+1$, $bc+1$, $abc+1$ squares, while infinitely many triples of rational numbers do.

The question between these two results is Problem~5.18 in the list of open problems \cite{locbib:Dujella2026c} which accompanies \cite{locbib:Dujella2024}: \emph{let $a,b,c$ be integers with $1<a<b<c$ such that $c+1$, $ab+1$, $ac+1$, $bc+1$ and $abc+1$ are all perfect squares; is it true that $(a,b,c)=(5,7,24)$?} We call such a triple a \emph{solution}. For $(5,7,24)$ the five numbers are $5^2$, $6^2$, $11^2$, $13^2$ and $29^2$. The five conditions say that $\{a,b,c\}$ and $\{1,ab,c\}$ are both Diophantine triples. To our knowledge, it has not been proved before that there are only finitely many solutions.

Our main result is the following; it is Theorem~\ref{thm:fin_main} below. \emph{Let $1<a<b<c$ be integers such that $c+1$, $ab+1$, $ac+1$, $bc+1$ and $abc+1$ are perfect squares, and let $m=\lceil c/\sqrt{ab+1}\,\rceil$. Then either $(a,b,c)=(5,7,24)$, or
\[
5\le m<2^{8300}\qquad\text{and}\qquad\log(c+1)<2m^{500000}.
\]
Consequently every such triple, $(5,7,24)$ included, satisfies $\log\log(c+1)<4150000001\,\log2<2.88\cdot10^{9}$; in particular, there are only finitely many such triples.}

We call $m$ the \emph{label} of the solution. The label of $(5,7,24)$ is $4$, and no other solution has label $4$. A solution is determined by its label and by $c$ (Lemma~\ref{lem:fin_fibre}), so the theorem reduces Problem~5.18 to the examination of an explicit finite set. That set is far too large to be examined, and whether $(5,7,24)$ is the only solution remains open. The exponents $8300$ and $500000$ have no significance of their own. The second rounds the bound $\log X<2^{594944}m^{218624}$, $X=\sqrt{c+1}$, of Proposition~\ref{prop:fin_capp}; the first is a convenient common value for the bound of Lemma~\ref{lem:fin_tall} and for the slope at which that lemma takes over from Lemma~\ref{lem:fin_sparsecap}.

The proof has a short arithmetic part and a longer analytic part. The arithmetic part starts from the fact that $c$ extends both pairs $\{a,b\}$ and $\{1,ab\}$, which have the same product, to Diophantine triples. This forces $c=a+b+2\sqrt{ab+1}$ (Lemma~\ref{lem:fin_regular}); in the terminology of the subject, $\{a,b,c\}$ is a regular triple. Write $ab+1=r^2$, $c+1=X^2$ and $abc+1=Y^2$ with positive integers $r$, $X$, $Y$. Then $F=Xr-Y$ is a positive integer, $F^2+X^2+r^2-2FXr=2$, and the label is the second root $m=2FX-r$ of this relation, regarded as a quadratic equation in $r$ (Lemma~\ref{lem:fin_fibre}). We fibre the set of solutions by the label. For a fixed label $m\ge5$ the solutions give points, with coordinates in the ring of integers of $\mathbb Q(\sqrt{m^2-1})$, on a curve $y^2=Q(u)$, where $Q$ is a quartic polynomial without multiple roots. By Siegel's theorem \cite{locbib:Siegel1929} there are only finitely many such points. Effective bounds for equations of this kind go back to Baker \cite{locbib:Baker1969}, and the explicit theorem of B\'erczes, Evertse and Gy\H{o}ry \cite{bib:berczes2013} gives $\log(c+1)<2m^{500000}$ (Proposition~\ref{prop:fin_capp}).

The analytic part bounds the label. It rests on the principle that an integer of absolute value less than $1$ is zero. Let $(a,b,c)$ be a solution with label $m$, and let $X$ and $F$ be as above. The three positive integers
\[
H=X^2,\qquad V=FX,\qquad Z=b-a
\]
satisfy two equations whose coefficients are polynomials in $m$, the \emph{fibre equations} \eqref{eq:fin_hvconic} and \eqref{eq:fin_hvsquare}. For $m\ge17$ they force $V$ and $Z$ to be very close to affine functions of $H$:
\[
V=xH+B(x)+\eta,\qquad Z=g(x)\,H+G(x)+\zeta,\qquad|\eta|,|\zeta|\le\frac{6m}H,\qquad x=m-\sqrt{m^2-1},
\]
where $g(y)=\sqrt{1-8y}$ and $B$, $G$ are explicit algebraic functions of $y$ (Lemma~\ref{lem:fin_approx}). Now let $u,v,w,\theta$ be polynomials with integer coefficients in a variable $M$; we call such a quadruple a \emph{row}. The integer
\[
\Lambda=u(m)\,H+v(m)\,V+w(m)\,Z+\theta(m)
\]
is equal to $H\,f(x)+k(x)+v(m)\,\eta+w(m)\,\zeta$, where
\[
f=u+y\,v+g\,w,\qquad k=\theta+B\,v+G\,w
\]
are functions of $y$, and $M$ stands for $(y+y^{-1})/2$, which takes the value $m$ at $y=x$. We call $f$ and $k$ the \emph{jets} of the row. Since $x$ is about $1/(2m)$, the integer $\Lambda$ is small for large $m$ as soon as $f$ vanishes at $y=0$ to an order exceeding the \emph{slope} $T=\log H/\log m$, $k$ vanishes at $y=0$, and the degrees of $v$ and $w$ stay below $T-1$; it is then zero. Four such rows whose determinant does not vanish at $M=m$ cannot exist, since the non-zero vector $(H,V,Z,1)$ would be annihilated by an invertible matrix. Thus every construction of rows with integer coefficients of controlled size, with the required vanishing and with a proof of independence, gives a bound for $m$ in a range of slopes.

The scheme is in the spirit of the method of Thue and Siegel \cite{locbib:Chudnovsky1983}, with the label in the role of the variable. Size, vanishing and independence pull against each other in different ways as the slope grows, and we use three constructions.
\begin{description}
\item[Low slopes, $2\le T\le13/2$.] Here $H$ is too small for the approximation above, which is replaced by an expansion to fourth order in $1/H$. The rows have degree at most $5$ and are found by exact linear algebra in ten cases; their determinants are non-zero constants (in one case, a $3\times3$ minor of three rows). The result is $m<2^{350}$ (Lemma~\ref{lem:fin_lowbound}).
\item[Middle slopes, $13/2\le T\le8300$.] The rows are built from the Laurent polynomials $y^\ell+y^{-\ell}$, which we call modes: $w$ is a combination of modes, and $u+y\,v$ is minus a truncation of the Laurent series of $g\,w$. Six modes suffice for $T<315/2$; the determinant that has to be non-zero is then computed for each of the $151$ degrees which occur. Beyond that, the second jet has to vanish to higher order. Multiplying the row by the fixed polynomial $4(M^2-1)(16M-65)$ turns this into a few linear conditions (Lemma~\ref{lem:fin_elim}), and independence is proved for all degrees at once (Lemma~\ref{lem:fin_sparsespan}). The result is $m<10^{2440}$ (Lemma~\ref{lem:fin_sparsecap}).
\item[The tall range, $T\ge8300$.] The number of vanishing conditions now grows with $T$. Apart from the constant term, the coefficients of $g$ are, up to the factor $-4$ and a shift of the index by one, the moments of the measure $\sqrt{(8-z)/z}\,dz/(4\pi)$ on $(0,8)$. So the vanishing of coefficients of $g\,w$ is an orthogonality relation, and polynomials with prescribed orthogonality are produced by differential operators of Rodrigues type applied to arbitrary polynomials. Independence is again proved in general (Lemma~\ref{lem:fin_rankrange}). The result is $m<2^{8300}$ (Lemma~\ref{lem:fin_tall}).
\end{description}
The two independence statements are the heart of the paper. In both, a linear relation among the rows at $M=m$ is rewritten, through integral representations and integration by parts, as the orthogonality of one explicit piecewise algebraic function on $(0,\infty)$ to all polynomials of degree at most some $n$. Such a function, unless it is zero, changes sign at least $n+1$ times; Descartes' rule of signs (with Rolle's theorem in the tall range) shows that ours changes sign at most $n$ times, so it vanishes, and its poles then show that the relation is trivial.

Four steps of the proof of Theorem~\ref{thm:fin_main} are finite exact computations: the linear algebra for the low slopes (Lemma~\ref{lem:fin_lowcert}), the non-vanishing of $151$ determinants for six modes (Lemma~\ref{lem:fin_sixcert}), the non-vanishing of $8145$ determinants and some inequalities between explicit integers for the sparse rows (Lemma~\ref{lem:fin_sparsecert}), and two polynomial identities for the bound on each fibre (Proposition~\ref{prop:fin_capp}). They are carried out in rational arithmetic or in residues modulo the prime $10^9+7$, and no floating-point number enters. Appendix~\ref{sec:code} lists them; the scripts, which run in less than a quarter of a minute altogether, and their outputs are deposited at Zenodo.

The last section goes beyond Theorem~\ref{thm:fin_main}. It states, without proofs, the sharpest results which we have obtained by the same methods: every solution other than $(5,7,24)$ has $26\le m\le2^{149}$, with a much smaller bound for $c$ in terms of $m$, and for $m>2^{110}$ the remaining candidates form an explicit finite list. It also describes the approaches by which we tried to prove uniqueness and the obstructions which they met, and it returns to a fixed label. A solution with label $m$ gives a rational point on the specialisation at $m$ of a curve $\mathcal E$ of genus one over $\mathbb Q(m)$, and we show that $\mathcal E(\mathbb Q(m))\cong\mathbb Z^3$ and that the rank does not grow over $\overline{\mathbb Q}(m)$ (Proposition~\ref{prop:fin_rank3p}). The upper bound for the rank follows the method of van Luijk \cite{bib:luijk2005}, as used for elliptic K3 surfaces by Naskr{\fontencoding{T1}\selectfont\k{e}}cki \cite{bib:naskrecki2016a}, and needs one more exact computation, of two $L$-functions over finite fields. This result is not used in the proof of Theorem~\ref{thm:fin_main}; it describes the curves on which the remaining difficulty lies.

The paper is organised as follows. Section~\ref{sec:labels} attaches the label and the integers $H,V,Z$ to a solution and derives the fibre equations. Section~\ref{sec:main} proves Theorem~\ref{thm:fin_main} from four statements, the bound on each fibre and three bounds for the label, which are proved in the remaining sections. Section~\ref{sec:cap}, which is independent of what follows it, proves the bound on each fibre. Section~\ref{sec:rows} sets up rows, jets and values and collects the tools common to the later constructions. The low slopes are treated in Section~\ref{sec:low}, the middle slopes in Section~\ref{sec:mid} and the tall range in Section~\ref{sec:tall}; these three sections do not depend on one another. The shortest way to the mechanism leads from Lemma~\ref{lem:fin_approx} to Subsection~\ref{subsec:six} and the proof of Lemma~\ref{lem:fin_middle}; the two hardest arguments are the proofs of Lemma~\ref{lem:fin_sparsespan} and Lemma~\ref{lem:fin_rankrange}. Section~\ref{sec:open} contains the further results, the obstructions and the open questions.

Throughout, square roots of positive real numbers are positive. Sections~\ref{sec:labels} to~\ref{sec:cap} use the letters of a solution; from Section~\ref{sec:rows} on, $m$, $H$, $V$, $Z$ denote real or integer numbers which satisfy the fibre equations and need not come from a solution. Section~\ref{sec:cap} uses the notation of \cite{bib:berczes2013} and several letters, among them $D$, $g$, $k$, $L$, $M$ and $T$, in a sense local to that section.

\section{Solutions, labels and fibres} \label{sec:labels}

This section attaches to a solution the integers used in the rest of the paper and the two equations which they satisfy.

\begin{definition}
A \textbf{solution} is a triple $(a,b,c)$ of integers with $1<a<b<c$ such that the five integers
\[
c+1,\qquad ab+1,\qquad ac+1,\qquad bc+1,\qquad abc+1
\]
are perfect squares. All square roots below are the positive ones. For a solution put
\[
r=\sqrt{ab+1},\qquad X=\sqrt{c+1},\qquad Y=\sqrt{abc+1},
\]
which are positive integers. The \textbf{fibre data} of the solution are the integers
\begin{equation}\label{eq:fin_data}
F=Xr-Y,\qquad m=2FX-r,\qquad H=X^2,\qquad V=FX,\qquad Z=b-a .
\end{equation}
The integer $m$ is the \textbf{label} of the solution.

\textbf{Fibre equations.} For real numbers $m,X,F,Z$ the \textbf{fibre equations in the coordinates} $(X,F,Z)$ are
\begin{align}
X^2-2mXF+F^2&=2-m^2,\label{eq:fin_conic}\\
Z^2&=(X^2-1)^2-4(2XF-m)(X^2-1)+4 ,\label{eq:fin_square}
\end{align}
and for real numbers $m,H,V,Z$ the \textbf{fibre equations in the coordinates} $(H,V,Z)$ are
\begin{align}
V^2-2mHV+H^2+(m^2-2)H&=0,\label{eq:fin_hvconic}\\
Z^2&=(H-1)^2-4(2V-m)(H-1)+4.\label{eq:fin_hvsquare}
\end{align}
The \textbf{slope} of real numbers $m>1$ and $H>0$ is $T=\log H/\log m$.
\label{def:fin_sol}
\end{definition}

The next lemma says that $\{a,b,c\}$ is a \emph{regular} Diophantine triple, in the terminology of \cite{locbib:Dujella2024}. Its proof rests on the fact that $\{a,b,c\}$ and $\{1,ab,c\}$ are both Diophantine triples, and it compares the two integers which the classical theory of regular triples attaches to them; the identity \eqref{eq:fin_reg_prod} is classical in that theory.

\begin{lemma}

Every solution $(a,b,c)$ satisfies
\[
c=a+b+2r .
\]
\label{lem:fin_regular}
\end{lemma}

\begin{proof}
The integer $D_1$ defined below is non-negative and satisfies $D_1D_1^+=(c-a-b)^2-4r^2$ with a large positive integer $D_1^+$; we show that $D_1<1$, so that $D_1=0$. The squares $c+1$ and $abc+1$ enter only through the inequality $c\le ab+1$, which is proved first.

Let $s=\sqrt{ac+1}$ and $t=\sqrt{bc+1}$; they are positive integers by the definition of a solution. Throughout, $r^2=ab+1$, $s^2=ac+1$, $t^2=bc+1$, $X^2=c+1$, $Y^2=abc+1$. Put $\Delta=(a-1)(b-1)$, so $0<\Delta<ab$, and consider the integers
\[
D_1=a+b+c+2abc-2rst,\qquad D_2=1+ab+c+2abc-2rXY .
\]

\emph{The inequality $c\le ab+1$.} Expanding the products gives
\[
(XY)^2-(st)^2=(c+1)(abc+1)-(ac+1)(bc+1)=c(ab-a-b+1)=c\Delta>0 .
\]
Hence $\kappa=XY-st$ is positive and
\begin{equation}\label{eq:fin_reg_kappa}
\kappa=\frac{c\Delta}{XY+st},\qquad D_1-D_2=a+b-1-ab+2r(XY-st)=2r\kappa-\Delta .
\end{equation}
Since $(XY)^2=(c+1)(abc+1)>abc^2$ and $(st)^2=(ac+1)(bc+1)>abc^2$, we have $XY+st>2c\sqrt{ab}$, so $\kappa<\Delta/(2\sqrt{ab})$. With $r^2-ab=1$ this gives
\[
D_1-D_2<\Delta\Bigl(\frac{r}{\sqrt{ab}}-1\Bigr)=\frac{\Delta}{\sqrt{ab}\,\bigl(r+\sqrt{ab}\bigr)}<\frac{\Delta}{2ab}<\frac12 .
\]
Suppose that $c\ge ab+2$. Then
\[
r^2c^2-(XY)^2=(ab+1)c^2-(c+1)(abc+1)=c(c-ab-1)-1\ge c-1>0,
\]
so $st<XY<rc$ and $XY+st<2rc$. By \eqref{eq:fin_reg_kappa}, $\kappa>\Delta/(2r)$ and $D_1-D_2>0$. Thus the integer $D_1-D_2$ lies strictly between $0$ and $1/2$, which is impossible. Hence $c\le ab+1$.

\emph{The integer $D_1$ is non-negative.} Expanding the square and using $t^2=bc+1$, $r^2s^2=(ab+1)(ac+1)$,
\[
(at-rs)^2=a^2(bc+1)+(ab+1)(ac+1)-2arst=aD_1+1 .
\]
Hence $aD_1\ge-1$, and $a>1$ gives $D_1>-1$, that is, $D_1\ge0$.

\emph{The product identity.} Put $D_1^+=a+b+c+2abc+2rst>0$. Then
\begin{align*}
D_1D_1^+&=(a+b+c+2abc)^2-4(ab+1)(ac+1)(bc+1)\\
&=(a+b+c)^2+4abc(a+b+c)+4a^2b^2c^2-4\bigl(a^2b^2c^2+abc(a+b+c)+ab+ac+bc+1\bigr)\\
&=(a+b+c)^2-4(ab+ac+bc)-4 ,
\end{align*}
that is,
\begin{equation}\label{eq:fin_reg_prod}
D_1D_1^+=(c-a-b)^2-4r^2 .
\end{equation}

\emph{Conclusion.} By \eqref{eq:fin_reg_prod} and $D_1\ge0$, $D_1^+>0$, we have $|c-a-b|\ge2r$. Since $r^2=ab+1>a^2$, we have $a<r$, so $a+b-2r<b<c$; this excludes $c\le a+b-2r$. Hence $c\ge a+b+2r$, and in particular $0<c-a-b<c$. Further $r>\sqrt{ab}$, $s>\sqrt{ac}$ and $t>\sqrt{bc}$ give $rst>abc$, hence $D_1^+>4abc$. By \eqref{eq:fin_reg_prod},
\[
0\le D_1=\frac{(c-a-b)^2-4r^2}{D_1^+}<\frac{c^2}{4abc}=\frac{c}{4ab}<1,
\]
where the last inequality uses $c\le ab+1<4ab$. Thus $D_1=0$, and \eqref{eq:fin_reg_prod} with $c-a-b>0$ gives $c=a+b+2r$.
\end{proof}

The lemma which follows collects what we need about the fibre data. For a fixed $F$ the relation \eqref{eq:fin_markoff} is an equation of Pell type in $X$ and $r$; we use it in another way, as a quadratic equation for $r$ whose second root is the label. Items (ii) and (v) identify the label with the integer $m$ of Theorem~\ref{thm:fin_main} and single out $(5,7,24)$; item (iii) gives the fibre equations, which are all that Sections~\ref{sec:cap} to~\ref{sec:tall} use of a solution; item (iv) reduces finiteness to bounds for $m$ and $X$.

\begin{lemma}

Let $(a,b,c)$ be a solution. Then:
\begin{enumerate}
\item[(i)] $r\ge5$, $4r\le c\le r^2$, $2\sqrt r<X\le r$ and $0<F<\sqrt r<X$. Moreover
\begin{equation}\label{eq:fin_markoff}
F^2+X^2+r^2-2FXr=2 .
\end{equation}
\item[(ii)] The label satisfies $m=\lceil c/r\rceil$ and $4\le m\le X$; in particular $H\ge m^2$.
\item[(iii)] The integers $m,X,F,Z$ satisfy the fibre equations \eqref{eq:fin_conic} and \eqref{eq:fin_square}, the integers $m,H,V,Z$ satisfy the fibre equations \eqref{eq:fin_hvconic} and \eqref{eq:fin_hvsquare}, and $F/X=V/H=m-\sqrt{m^2-1-(m^2-2)/H}$.
\item[(iv)] The solution is determined by the pair $(m,X)$: $F$ is the smaller root of \eqref{eq:fin_conic}, regarded as a quadratic equation in $F$, and
\[
c=X^2-1,\qquad r=2FX-m,\qquad a+b=c-2r,\qquad ab=r^2-1 .
\]
\item[(v)] $m=4$ if and only if $(a,b,c)=(5,7,24)$.
\end{enumerate}
\label{lem:fin_fibre}
\end{lemma}

\begin{proof}

Throughout, $r^2=ab+1$, $X^2=c+1$, $Y^2=abc+1$, and $c=a+b+2r$ by Lemma~\ref{lem:fin_regular}.

\emph{The bounds $r\ge5$ and $4r\le c\le r^2$.} Since $a\ne b$, $(a+b)^2=(b-a)^2+4ab\ge4r^2-3>(2r-1)^2$, so the integer $a+b$ is at least $2r$ and $c=a+b+2r\ge4r$. As $ab\ge6$, $r\ge3$. If $r=3$ then $ab=8$, $(a,b)=(2,4)$, $c=12$, and $c+1=13$ is not a square. If $r=4$ then $ab=15$, $(a,b)=(3,5)$, $c=16$, and $c+1=17$ is not a square. Hence $r\ge5$. From $(a-2)(b-2)\ge0$ we get $a+b\le ab/2+2=(r^2+3)/2$, so
\[
c\le\frac{r^2+3}{2}+2r\le r^2 ,
\]
the last inequality being $r^2-4r-3\ge0$, which holds for $r\ge5$.

\emph{The bounds for $X$ and $F$, and \eqref{eq:fin_markoff}.} From $4r<X^2=c+1\le r^2+1<(r+1)^2$ we get $2\sqrt r<X\le r$. Next,
\[
X^2r^2-Y^2=(c+1)(ab+1)-(abc+1)=ab+c=X^2+r^2-2>0 .
\]
Hence $F=Xr-Y>0$, and since $Xr+Y>Xr$,
\[
F=\frac{X^2+r^2-2}{Xr+Y}<\frac Xr+\frac rX<1+\frac{\sqrt r}{2}<\sqrt r<X ,
\]
where $X\le r$, $X>2\sqrt r$ and $\sqrt r>2$ were used. Squaring $Y=Xr-F$ and inserting $Y^2=X^2r^2-X^2-r^2+2$ gives \eqref{eq:fin_markoff}. This proves (i).

\emph{The label.} By \eqref{eq:fin_markoff} and the definition $m=2FX-r$,
\[
rm=r(2FX-r)=F^2+X^2-2=c+F^2-1 .
\]
Since $F$ is an integer with $1\le F<\sqrt r$, we have $0\le F^2-1<r$, so $c/r\le m<c/r+1$, that is, $m=\lceil c/r\rceil$. From $c\ge4r$ we get $m\ge4$. From $c\le r^2$ we get $c/r\le\sqrt c$, so $m\le\lceil\sqrt c\rceil=\lceil\sqrt{X^2-1}\rceil=X$. This proves (ii).

\emph{The fibre equations.} Equation \eqref{eq:fin_markoff} says that $r$ is a root of the polynomial $U^2-2FXU+F^2+X^2-2$ in the variable $U$. Its other root is $2FX-r=m$, so $F^2+X^2+m^2-2FXm=2$, which is \eqref{eq:fin_conic}. Further $a+b=c-2r$ and $ab=r^2-1$ give
\[
Z^2=(a+b)^2-4ab=(c-2r)^2-4(r^2-1)=c^2-4rc+4 ,
\]
and \eqref{eq:fin_square} follows on inserting $c=X^2-1$ and $r=2FX-m$. Multiplying \eqref{eq:fin_conic} by $X^2$ and writing $H=X^2$, $V=FX$ gives \eqref{eq:fin_hvconic}, and \eqref{eq:fin_square} is \eqref{eq:fin_hvsquare} in these coordinates. Solving \eqref{eq:fin_conic} for $F$ gives $F=mX\pm\sqrt{(m^2-1)X^2-(m^2-2)}$; the root with the plus sign is at least $mX>X$, and $F<X$, so $F$ is the smaller root and $F/X=m-\sqrt{m^2-1-(m^2-2)/H}$. This proves (iii).

\emph{The solution is determined by $(m,X)$.} By the last step, $m$ and $X$ determine $F$. Then $c=X^2-1$ and $r=2FX-m$ are determined, and so are $a+b=c-2r$ and $ab=r^2-1$, hence the pair $a<b$. This proves (iv).

\emph{The label $4$.} The triple $(5,7,24)$ is a solution: $c+1=5^2$, $ab+1=6^2$, $ac+1=11^2$, $bc+1=13^2$, $abc+1=29^2$. For it $r=6$, $X=5$, $Y=29$, $F=1$ and $m=2\cdot5-6=4$.

Conversely, let $m=4$. Then $c/r\le4$, and with $c\ge4r$ this gives $c=4r$, so $a+b=2r$ and $ab=r^2-1$, that is, $(a,b)=(r-1,r+1)$. Further $X^2=4r+1$, so $X$ is odd, $X\ge5$ (as $r\ge5$), and $4r=X^2-1$. Now $Y^2=abc+1=4r^3-4r+1$, and therefore
\[
64Y^2=4(X^2-1)^3-64(X^2-1)+64=4X^6-12X^4-52X^2+124 ,
\]
\begin{equation}\label{eq:fin_label4}
(2X^3-3X)^2-(8Y)^2=61X^2-124 .
\end{equation}
Put $N=2X^3-3X$. For $X\ge16$ we have $0<61X^2-124<2N-1$, because $2N-1-(61X^2-124)=X^2(4X-61)-6X+123\ge3X^2-6X+123>0$. By \eqref{eq:fin_label4} this gives $(N-1)^2<(8Y)^2<N^2$, which is impossible. For the odd $X$ with $5\le X\le15$ the values are:
\begin{itemize}
\item $X=5$, $r=6$: $4r^3-4r+1=841=29^2$;
\item $X=7$, $r=12$: $82^2=6724<6865<6889=83^2$;
\item $X=9$, $r=20$: $178^2=31684<31921<32041=179^2$;
\item $X=11$, $r=30$: $328^2=107584<107881<108241=329^2$;
\item $X=13$, $r=42$: $544^2=295936<296185<297025=545^2$;
\item $X=15$, $r=56$: $837^2=700569<702241<702244=838^2$.
\end{itemize}
Hence $X=5$, $r=6$ and $(a,b,c)=(5,7,24)$. This proves (v).
\end{proof}

\section{Proof of the main theorem from four bounds} \label{sec:main}

We now derive the main theorem from four statements which are proved in the later sections: a bound for $X$ in terms of the label (Proposition~\ref{prop:fin_capp}), and bounds for the label in three ranges of the slope (Lemma~\ref{lem:fin_lowbound}, Lemma~\ref{lem:fin_sparsecap} and Lemma~\ref{lem:fin_tall}). All four are statements about integer solutions of the fibre equations and can be read with Definition~\ref{def:fin_sol} alone.

\begin{thm}

Let $1<a<b<c$ be integers such that $c+1$, $ab+1$, $ac+1$, $bc+1$ and $abc+1$ are all perfect squares, and let
\[
m=\Bigl\lceil \frac{c}{\sqrt{ab+1}}\Bigr\rceil .
\]
Then either $(a,b,c)=(5,7,24)$, or
\begin{equation}\label{eq:fin_main_bounds}
5\le m<2^{8300}\qquad\text{and}\qquad \log(c+1)<2m^{500000}.
\end{equation}
Consequently every such triple, $(5,7,24)$ included, satisfies
\[
\log\log(c+1)<4150000001\,\log 2<2.88\cdot10^{9};
\]
in particular, there are only finitely many such triples.
\label{thm:fin_main}
\end{thm}

\begin{proof}
The label $m$ is bounded by three lemmas which together cover all slopes $T\ge2$; for a given label, the size of the solution is then bounded by Proposition~\ref{prop:fin_capp}.

Let $(a,b,c)$ be a solution, and let $r$, $X$ and the fibre data $F,m,H,V,Z$ be as in Definition~\ref{def:fin_sol}. By Lemma~\ref{lem:fin_fibre}(ii) the label is $m=\lceil c/r\rceil$, which is the integer $m$ of the statement, and $4\le m\le X$, so $H=X^2\ge m^2$. By Lemma~\ref{lem:fin_fibre}(v), $m=4$ only for $(a,b,c)=(5,7,24)$. Assume from now on that $(a,b,c)\ne(5,7,24)$, so $m\ge5$.

\emph{The bound for $m$.} By Lemma~\ref{lem:fin_fibre}(i) we have $0<F<X$, hence $0<V=FX<X^2=H<mH$; and $Z=b-a>0$. By Lemma~\ref{lem:fin_fibre}(iii) the integers $m,H,V,Z$ satisfy the fibre equations \eqref{eq:fin_hvconic} and \eqref{eq:fin_hvsquare}. So $(m,H,V,Z)$ satisfies the common hypotheses of Lemma~\ref{lem:fin_lowbound}, Lemma~\ref{lem:fin_sparsecap} and Lemma~\ref{lem:fin_tall}. Put $T=\log H/\log m$; then $T\ge2$. Three cases cover all $T$.
\begin{itemize}
\item If $T\le 13/2$, then $m^2\le H\le m^{13/2}$, and Lemma~\ref{lem:fin_lowbound} gives $m<2^{350}$.
\item If $13/2\le T\le 8300$, then Lemma~\ref{lem:fin_sparsecap} gives $m<10^{2440}<2^{8300}$.
\item If $T\ge 8300$, then Lemma~\ref{lem:fin_tall} gives $m<2^{8300}$.
\end{itemize}
Hence $5\le m<2^{8300}$ in every case.

\emph{The bound for $c$.} By Proposition~\ref{prop:fin_capp}, $\log X<m^{500000}$. Since $c+1=X^2$,
\[
\log(c+1)=2\log X<2m^{500000}<2\cdot2^{8300\cdot500000}=2^{4150000001},
\]
so $\log\log(c+1)<4150000001\log2<2.88\cdot10^{9}$. The same bound holds for $(5,7,24)$, where $\log\log 25<2$.

\emph{Finiteness.} By Lemma~\ref{lem:fin_fibre}(iv) a solution is determined by the pair $(m,X)$. Both $m$ and $X$ lie in explicit finite ranges, so there are only finitely many solutions, and all of them can in principle be listed.
\end{proof}

It remains to prove the four statements used in this proof.

\section{The bound on each fibre} \label{sec:cap}

For a fixed label the fibre equations are a conic and a condition that a quartic expression be a square. Uniformising the conic over $\mathbb Q(\sqrt{m^2-1})$ turns an integer point of the fibre into a point with integral coordinates on a curve $y^2=g(u)$ with a quartic polynomial $g$, and the following theorem of B\'erczes, Evertse and Gy\H{o}ry \cite{bib:berczes2013} bounds such points. Apart from classical facts such as Descartes' rule of signs, it is the only result from the literature which the proof of Theorem~\ref{thm:fin_main} uses. We state it in the notation of its source, except that the variable of the polynomial is called $u$.

Let $K$ be a number field of degree $d$ and discriminant $D_K$, with ring of integers $O_K$ and set of places $M_K$: the real infinite places are the embeddings $\sigma\colon K\hookrightarrow\mathbb R$, the complex infinite places are the pairs $\{\sigma,\overline\sigma\}$ of conjugate complex embeddings $K\hookrightarrow\mathbb C$, and the finite places are the non-zero prime ideals $\mathfrak p$ of $O_K$. The normalised absolute values are
\begin{gather*}
|\alpha|_v=|\sigma(\alpha)|\ \ (v=\sigma\text{ real}),\qquad
|\alpha|_v=|\sigma(\alpha)|^2\ \ (v=\{\sigma,\overline\sigma\}\text{ complex}),\\
|\alpha|_v=(N_K\mathfrak p)^{-\operatorname{ord}_{\mathfrak p}(\alpha)}\ \ (v=\mathfrak p\text{ finite}),
\end{gather*}
where $N_K\mathfrak p=\#O_K/\mathfrak p$, and the logarithmic height of $\alpha\in K$ is
\[
h(\alpha)=\frac1d\log\prod_{v\in M_K}\max(1,|\alpha|_v).
\]
Let $S$ be a finite set of places of $K$ containing all infinite places, let $s=\#S$, and let $O_S=\{x\in K:\ |x|_v\le1\text{ for }v\in M_K\setminus S\}$ be the ring of $S$-integers. Put $Q_S=1$ if $S$ consists only of infinite places, and $Q_S=\prod_{i=1}^tN_K\mathfrak p_i$ if $\mathfrak p_1,\dots,\mathfrak p_t$ are the prime ideals in $S$. Let
\[
f(u)=a_0u^n+a_1u^{n-1}+\dots+a_n\in O_S[u]
\]
be a polynomial of degree $n\ge3$ without multiple roots, let $b$ be a non-zero element of $O_S$, and put
\[
\widehat h=\frac1d\sum_{v\in M_K}\log\max\bigl(1,|b|_v,|a_0|_v,\dots,|a_n|_v\bigr).
\]
Then every solution $x,y\in O_S$ of the equation $f(x)=by^2$ satisfies
\begin{equation}\label{eq:fin_beg_bound}
h(x),\ h(y)\ \le\ (4ns)^{212n^4s}\,|D_K|^{8n^3}\,Q_S^{20n^3}\,e^{50n^4d\,\widehat h}.
\end{equation}

\begin{prop}

Let $m\ge5$ be an integer and let $X,F,Z$ be integers satisfying the fibre equations \eqref{eq:fin_conic} and \eqref{eq:fin_square}. Then $X\ne0$ and
\begin{equation}\label{eq:fin_capp_bound}
\log|X|<2^{594944}\,m^{218624}<m^{500000}.
\end{equation}
In particular, every solution $(a,b,c)$ other than $(5,7,24)$ has label $m\ge5$ and satisfies $\log X<m^{500000}$, and hence $c<\exp\bigl(2m^{500000}\bigr)$.
\label{prop:fin_capp}
\end{prop}

\begin{proof}

The bound is an application of the theorem of B\'erczes, Evertse and Gy\H{o}ry on hyperelliptic equations over number fields \cite{bib:berczes2013}, over the real quadratic field $K=\mathbb Q(\sqrt D)$, $D=m^2-1$. What is specific to our situation is the passage from the fibre equations to an integral point of $K$ on a quartic without multiple roots.

Clearly $X\ne0$, since otherwise \eqref{eq:fin_conic} gives $F^2=2-m^2<0$. Put $k=2-m^2$, $\varepsilon=m+\sqrt D$ and $\varepsilon'=m-\sqrt D$. By \eqref{eq:fin_conic} the element $T=F-\varepsilon X$ of $\mathbb Z[\sqrt D]$ has norm $k$, and $\xi=T^2$ satisfies
\[
2\sqrt D\,TX=k-\xi,\qquad 2\sqrt D\,TF=\varepsilon k-\varepsilon'\xi .
\]
Multiplying \eqref{eq:fin_square} by $(4D\xi)^2$ and using these relations gives $y^2=g(\xi)$ with $y=4D\xi Z\in\mathbb Z[\sqrt D]$, where, with $L(u)=k-u$, $M(u)=\varepsilon k-\varepsilon'u$, $A=L^2-4Du$ and $B=A-8LM+16mDu$, the polynomial $g=AB+64D^2u^2\in\mathbb Z[\sqrt D][u]$ is a quartic with leading coefficient $1-8\varepsilon'\ne0$. To see that $g$ has no multiple root we relate it, by a M\"obius transformation, to the quartic $R_m(t)=(k-q)^2-4(2kt-mq)(k-q)+4q^2$, where $q=t^2-2mt+1$; expanded,
\begin{equation}\label{eq:fin_capp_rm}
\begin{aligned}
R_m(t)={}&(5-4m)t^4+(8m^2-20m+16)t^3+(-4m^3+22m^2-32m+6)t^2\\
&+(-4m^3+24m^2-12m-16)t+m^4-4m^3-2m^2+4m+5.
\end{aligned}
\end{equation}
One has
\begin{equation}\label{eq:fin_capp_moebius}
k^2g(u)=L(u)^4\,R_m\!\Bigl(\frac{M(u)}{L(u)}\Bigr),
\end{equation}
because $t=M(u)/L(u)$ satisfies $t-\varepsilon=2\sqrt D\,u/L(u)$ and $t-\varepsilon'=2\sqrt D\,k/L(u)$, so that $L^2q=4Dku$, $L^2(k-q)=kA$ and $L^2(2kt-mq)=k(2LM-4mDu)$. The discriminant of $R_m$ is
\begin{equation}\label{eq:fin_capp_disc}
\begin{gathered}
\operatorname{disc}R_m=2^{12}(m^2-2)^4\,\Omega(m),\\
\Omega(m)=4m^8-60m^7+264m^6-168m^5-939m^4+420m^3+1742m^2-1056m+65,
\end{gathered}
\end{equation}
and $\Omega(m)\equiv m^8+2m^2+2\equiv2\pmod3$ for every integer $m$. The expansion \eqref{eq:fin_capp_rm}, the identity \eqref{eq:fin_capp_moebius} and the discriminant \eqref{eq:fin_capp_disc} are polynomial identities, checked by direct expansion with computer algebra (Computation C4). So $R_m$ has four distinct roots $t_i$, and by \eqref{eq:fin_capp_moebius} the roots of $g$ are their images $k(\varepsilon-t_i)/(\varepsilon'-t_i)$ under a M\"obius transformation, again distinct.

The theorem is applied with $S$ the two real places of $K$, $b=1$ and $f=g$, so that $d=s=2$, $Q_S=1$ and $n=4$. Two inputs remain: $|D_K|\le4D<4m^2$, since $D_K$ divides the discriminant of $\mathbb Z[\sqrt D]$; and $\widehat h\le\frac12\log(16m^{17})$, from the elementary bounds $|a_i|\le16m^9$ and $|a_i|\le m^8$ for the coefficients of $g$ at the two real embeddings. The theorem then gives
\[
h(\xi)\le32^{108544}\,|D_K|^{512}\,e^{25600\,\widehat h}<2^{594944}\,m^{218624}.
\]
Finally $h(\xi)\ge\log\max(|T_+|,|T_-|)$ for the two real conjugates $T_\pm$ of $T$, and $|T_--T_+|=2\sqrt D\,|X|$, so $\log|X|<h(\xi)$. The second inequality of \eqref{eq:fin_capp_bound} follows from $2^9<m^4$. The last sentence of the statement follows from Lemma~\ref{lem:fin_fibre}.
\end{proof}

\section{Rows and their values on a fibre} \label{sec:rows}

From here on a solution plays no role: $m$, $H$, $V$ and $Z$ are real or integer numbers which satisfy the fibre equations \eqref{eq:fin_hvconic} and \eqref{eq:fin_hvsquare}, with $Z\ge0$ and $V<mH$. This section describes the mechanism behind the three bounds for the label and collects the tools shared by Sections~\ref{sec:mid} and~\ref{sec:tall}. For fixed $m$ and large $H$ the conic \eqref{eq:fin_hvconic} makes $V/H$ tend to the root $x=m-\sqrt{m^2-1}$ of $(y+y^{-1})/2=m$ in $(0,1)$, and \eqref{eq:fin_hvsquare} then makes $Z/H$ tend to $\sqrt{1-8x}$. It is therefore natural to work with a variable $y$, to let $M=(y+y^{-1})/2$ play the role of the label, and to approximate $V$ and $Z$ to second order by $yH+B(y)$ and $g(y)H+G(y)$ at $y=x$. The definition which follows fixes the notation for all of this and, to have one place of reference, also the objects which enter only later: the multiplier and the elimination of the second jet are used from Subsection~\ref{subsec:rows_elim} on, the modes in Section~\ref{sec:mid}, the measure $\mu$ from Lemma~\ref{lem:fin_gcoef} on. On a first reading the paragraphs on the series, on rows and jets and on the base point suffice; they are all that Lemma~\ref{lem:fin_approx} and Section~\ref{sec:low} use.

\begin{definition}
Let $y$ be a complex variable and put
\begin{equation}\label{eq:fin_series}
\begin{gathered}
M=\frac{y+y^{-1}}2,\qquad g(y)=\sqrt{1-8y},\\
B(y)=\frac{y^{-1}-6y+y^3}{4(1-y^2)},\qquad
G(y)=\frac{-1+10y+y^2-6y^3}{(1-y^2)\,g(y)},
\end{gathered}
\end{equation}
where $g$ is the holomorphic branch on $|y|<1/8$ with $g(0)=1$; we regard $G$ as a function on $|y|<1/8$ and $B$ as a function on $0<|y|<1$. These functions are expanded in Laurent series at $y=0$; we write $g=\sum_{j\ge0}g_jy^j$ and $g_j=0$ for $j<0$.

\textbf{Laurent notation.} For a Laurent series $P=\sum_jP_jy^j$ with finitely many negative exponents write $[P]_j=P_j$. For a Laurent polynomial $P$ put $P^{\#}(y)=P(1/y)$ and $\|P\|=\sum_j|P_j|$, the \textbf{Laurent norm}; $P$ is \textbf{symmetric} if $P^{\#}=P$, and it \textbf{has exponents in} $[\alpha,\beta]$ if $P_j=0$ for $j\notin[\alpha,\beta]$. A polynomial $P$ in $M$ is, through \eqref{eq:fin_series}, a symmetric Laurent polynomial in $y$; the sum of the absolute values of its coefficients as a polynomial in $M$ is its \textbf{monomial norm} $\|P\|_M$.

The \textbf{symmetric projection} of a Laurent series $P$ with finitely many negative exponents is the symmetric Laurent polynomial
\begin{equation}\label{eq:fin_symproj}
\mathcal H(P)=[P]_0+\sum_{j>0}[P]_{-j}\,(y^j+y^{-j}).
\end{equation}
The \textbf{skew division} of a Laurent polynomial $A$ is the pair
\begin{equation}\label{eq:fin_skew}
v_A=\frac{A-A^{\#}}{y-y^{-1}},\qquad u_A=A-y\,v_A .
\end{equation}

\textbf{Rows and jets.} A \textbf{row} is a quadruple $\rho=(u,v,w,\theta)$ of polynomials in $M$ with real coefficients, regarded through \eqref{eq:fin_series} as symmetric Laurent polynomials in $y$. Its \textbf{first jet} and \textbf{second jet} are the functions on $0<|y|<1/8$
\begin{equation}\label{eq:fin_jetdef}
f_\rho=u+y\,v+g\,w,\qquad k_\rho=\theta+B\,v+G\,w .
\end{equation}
For real numbers $m,H,V,Z$ the \textbf{value} of the row is
\begin{equation}\label{eq:fin_value}
\Lambda_\rho(m;H,V,Z)=u(m)\,H+v(m)\,V+w(m)\,Z+\theta(m),
\end{equation}
where $u(m),\dots,\theta(m)$ are the values of the four polynomials at $M=m$.

\textbf{Multiplier.} Put
\begin{equation}\label{eq:fin_mult}
D=4(M^2-1)(16M-65),\qquad b_0=\frac{B}{y-y^{-1}},\qquad\chi=\frac Gg,\qquad L=D\,(2b_0-\chi).
\end{equation}
We regard $b_0$, $\chi$ and $L$ as functions on $0<|y|<1/8$, expanded in Laurent series at $y=0$.

\textbf{Elimination of the second jet.} For a Laurent polynomial $A$ and a symmetric Laurent polynomial $w$ put
\begin{equation}\label{eq:fin_elim}
R_A=D\big((b_0-\chi)A-b_0A^{\#}\big),\qquad E_A=R_A-\mathcal H(R_A),\qquad\rho_{w,A}=\big(D\,u_A,\ D\,v_A,\ D\,w,\ -\mathcal H(R_A)\big).
\end{equation}
Here $R_A$ is expanded in its Laurent series at $y=0$, which has finitely many negative exponents because $b_0$ and $\chi$ extend holomorphically to $y=0$; so $\mathcal H(R_A)$ is defined. We call $\rho_{w,A}$ the \textbf{quadruple with eliminated second jet} built from $w$ and $A$, and $E_A$ its \textbf{remainder}.

\textbf{Modes.} For an integer $\ell\ge0$ the \textbf{mode} $w_\ell$ of index $\ell$ and its \textbf{coefficients} $c_\ell(j)$ are
\begin{equation}\label{eq:fin_modes}
w_0=1,\qquad w_\ell=y^\ell+y^{-\ell}\ \ (\ell\ge1),\qquad c_\ell(j)=[g\,w_\ell]_j\quad(j\in\mathbb Z),
\end{equation}
that is, $c_0(j)=g_j$ and $c_\ell(j)=g_{j-\ell}+g_{j+\ell}$ for $\ell\ge1$. For an integer $d\ge\ell$ the \textbf{truncation of degree} $d$ of the mode is the Laurent polynomial
\begin{equation}\label{eq:fin_modetrunc}
A_\ell=-\sum_{j=-\ell}^{d}c_\ell(j)\,y^j ;
\end{equation}
the degree $d$ is not shown in the notation and is fixed in each context.

\textbf{Base point and approximation errors.} For a real number $m>1$ the \textbf{base point} of $m$ is the solution $x\in(0,1)$ of $(x+x^{-1})/2=m$, and $\xi$ is its inverse:
\begin{equation}\label{eq:fin_base}
x=m-\sqrt{m^2-1},\qquad\xi=\frac1x=m+\sqrt{m^2-1} .
\end{equation}
If $x<1/8$, then for real numbers $H,V,Z$ the \textbf{approximation errors} of $(m,H,V,Z)$ are
\begin{equation}\label{eq:fin_errors}
\eta=V-xH-B(x),\qquad\zeta=Z-g(x)H-G(x).
\end{equation}

\textbf{Weight and measure.} For a real variable $z$ put
\begin{equation}\label{eq:fin_measure}
\phi(z)=\sqrt{(8-z)/z}\quad(0<z<8),\qquad d\mu(z)=\frac{\phi(z)\,dz}{4\pi}\quad\text{on }(0,8).
\end{equation}
\label{def:fin_jets}
\end{definition}

\begin{lemma}

Let $m\ge17$, $H\ge11$, $V$ and $Z\ge0$ be real numbers with $V<mH$ which satisfy the fibre equations \eqref{eq:fin_hvconic} and \eqref{eq:fin_hvsquare}. Let $x$ be the base point of $m$ and $\eta,\zeta$ the approximation errors of $(m,H,V,Z)$. Then
\begin{equation}\label{eq:fin_approx}
\begin{gathered}
\frac1{2m}<x<\frac1{2m-1},\qquad 0\le\eta\le\frac m{2H},\qquad|\zeta|\le\frac{6m}H,\\
g(x)>\frac45,\qquad|G(x)|<\frac54,\qquad\Big|\frac{G(x)}{g(x)}\Big|<\frac43 ,
\end{gathered}
\end{equation}
and for every row $\rho=(u,v,w,\theta)$
\begin{equation}\label{eq:fin_valueid}
\Lambda_\rho(m;H,V,Z)=H\,f_\rho(x)+k_\rho(x)+v(m)\,\eta+w(m)\,\zeta .
\end{equation}
\label{lem:fin_approx}
\end{lemma}

\begin{proof}
Put $\sigma=\sqrt{m^2-1}$. Then $x=1/(m+\sigma)$ and $m-1<\sigma<m$ give the bounds for $x$; in particular $0<8x<8/33<1/4$, so $x$ lies in the domain of $g$ and $G$, $g(x)^2=1-8x>3/4$ and $g(x)>4/5$. Since $x^{-1}+x=2m$ and $x^{-1}-x=2\sigma$,
\begin{equation}\label{eq:fin_bx}
B(x)=\frac{(x+x^{-1})^2-8}{4(x^{-1}-x)}=\frac{m^2-2}{2\sigma}.
\end{equation}
Moreover the identity of rational functions
\[
\big(2y+2y^{-1}-2+8y\big)(1-y^2)-2\,(y^{-1}-6y+y^3)=2\,(-1+10y+y^2-6y^3)
\]
shows that
\begin{equation}\label{eq:fin_gx}
2\,g(x)\,G(x)=4m-2+8x-8B(x).
\end{equation}

\emph{The conic.} The roots of \eqref{eq:fin_hvconic} in $V$ are $mH\pm\sigma H\sqrt{1-z}$ with $z=(m^2-2)/(\sigma^2H)\in(0,1/H)$. As $V<mH$, we have $V=mH-\sigma H\sqrt{1-z}$. For $0\le z\le1$,
\[
0\le1-\frac z2-\sqrt{1-z}=\frac{z^2/4}{1-z/2+\sqrt{1-z}}\le\frac{z^2}2 .
\]
Hence $V=(m-\sigma)H+\sigma Hz/2+\eta$ with $0\le\eta\le\sigma Hz^2/2<\sigma/(2H)<m/(2H)$, and $\sigma Hz/2=B(x)$ by \eqref{eq:fin_bx}. This is the assertion on $\eta$.

\emph{The square.} Write $g=g(x)$, $G=G(x)$, $B=B(x)$. Expanding \eqref{eq:fin_hvsquare} gives $Z^2=H^2-8VH+(4m-2)H+8V+5-4m$. Substituting $V=xH+B+\eta$ and using \eqref{eq:fin_gx},
\begin{equation}\label{eq:fin_resid}
Z^2-(gH+G)^2=-8(H-1)\eta+5-(4m-8B)-G^2 .
\end{equation}
By \eqref{eq:fin_bx}, $4m-8B=4(2-mx)/\sigma$, and $1/2<mx<1$; as $\sigma>16$, this gives $0<4m-8B<3/8$. With $0<8x<1/4$, \eqref{eq:fin_gx} yields $-2<2gG<-11/8$, so $G<0$, $|G|<1/g<5/4$ and $|G/g|<1/g^2<4/3$. In \eqref{eq:fin_resid} we have $0\le8(H-1)\eta\le4m$ and $3<5-(4m-8B)-G^2<5$, so the right-hand side has absolute value at most $4m$. Finally $gH+G>\tfrac45H-\tfrac54\ge\tfrac23H$ for $H\ge11$, and $Z\ge0$; therefore
\[
|\zeta|=\frac{|Z^2-(gH+G)^2|}{Z+gH+G}\le\frac{4m}{2H/3}=\frac{6m}H .
\]

\emph{The value.} Since $(x+x^{-1})/2=m$, the Laurent polynomials $u,v,w,\theta$ take at $y=x$ the values $u(m),\dots,\theta(m)$. Substituting $V=xH+B+\eta$ and $Z=gH+G+\zeta$ in \eqref{eq:fin_value} and collecting the terms with and without $H$ gives \eqref{eq:fin_valueid}, by \eqref{eq:fin_jetdef}.
\end{proof}

All three bounds for the label use Lemma~\ref{lem:fin_approx} in the way sketched in the introduction, which we now state in the notation of this section. Let $\rho=(u,v,w,\theta)$ be a row with entries in $\mathbb Z[M]$, and let $m,H,V,Z$ be integers. Then the value $\Lambda_\rho(m;H,V,Z)$ is an integer, and by \eqref{eq:fin_valueid} and \eqref{eq:fin_approx} its absolute value is at most
\[
H\,|f_\rho(x)|+|k_\rho(x)|+\big(|v(m)|+|w(m)|\big)\frac{6m}H .
\]
With $H=m^T$ and $x<1/(2m-1)$, each of the three terms is a constant times a negative power of $m$ when $f_\rho$ vanishes at $y=0$ to an order larger than $T$, $k_\rho$ vanishes at $y=0$, and $v$, $w$ have degree less than $T-1$; the constants depend on the size of the coefficients of the row. For $m$ beyond an explicit bound the value then vanishes, and four such rows with a determinant that does not vanish at $M=m$ give the contradiction. The degree of a row is thus tied to the slope from both sides, and the first jet has to vanish to an order beyond the degree; this is what the constructions of the next sections achieve, each in its range. The argument is carried out in full for the first time in the proof of Lemma~\ref{lem:fin_middle}.

\subsection{Laurent polynomials and the multiplier} \label{subsec:rows_tools}

In Sections~\ref{sec:mid} and~\ref{sec:tall} the third entry $w$ of a row is a symmetric Laurent polynomial in $y$, and $u+y\,v$ is minus a truncation $A$ of the Laurent series of $g\,w$, so that the first jet begins beyond the truncation. The next three lemmas are routine. The first passes between Laurent polynomials in $y$ and polynomials in $M$, with control of sizes. The second collects the facts on the coefficients of $g$: up to powers of $2$ they are Catalan numbers, and they are the moments of the measure $\mu$, which is the source of every integral formula below. The third records the multiplier explicitly.

\begin{lemma}

Let $n\ge1$ be an integer.
\begin{enumerate}
\item[(a)] Let $A$ be a Laurent polynomial with exponents in $[-n,n]$. Then $v_A$ and $u_A$ are symmetric Laurent polynomials with exponents in $[-(n-1),n-1]$ and $[-n,n]$ respectively, and
\[
u_A+y\,v_A=A,\qquad \|v_A\|\le n\|A\|,\qquad \|u_A\|\le(n+1)\|A\| .
\]
If $[A]_{-n}=0$, then $u_A$ has exponents in $[-(n-1),n-1]$. If $A$ has integer coefficients, so have $u_A$ and $v_A$.
\item[(b)] A symmetric Laurent polynomial $P$ with exponents in $[-n,n]$ is a polynomial of degree at most $n$ in $M$, and $\|P\|_M\le3^n\|P\|$. If $P$ has integer coefficients as a Laurent polynomial, then $P\in\mathbb Z[M]$.
\item[(c)] Let $P$ be a Laurent series with $[P]_j=0$ for $j<-n$. Then $\mathcal H(P)$ is a symmetric Laurent polynomial with exponents in $[-n,n]$, the series $P-\mathcal H(P)$ has only positive exponents, and $\|\mathcal H(P)\|\le2\sum_{j\le0}|[P]_j|$.
\end{enumerate}
\label{lem:fin_laurent}
\end{lemma}

\begin{proof}
For (a), write $A-A^{\#}=\sum_{j=1}^n(A_j-A_{-j})(y^j-y^{-j})$ and
\[
S_j=\frac{y^j-y^{-j}}{y-y^{-1}}=\sum_{i=0}^{j-1}y^{\,j-1-2i}\qquad(j\ge1),
\]
a symmetric Laurent polynomial with exponents in $[-(j-1),j-1]$, integer coefficients and $\|S_j\|=j$. Hence $v_A=\sum_{j=1}^n(A_j-A_{-j})S_j$ is symmetric, has exponents in $[-(n-1),n-1]$, and $\|v_A\|\le\sum_{j=1}^nj\,(|A_j|+|A_{-j}|)\le n\|A\|$. By definition $u_A+yv_A=A$, so $\|u_A\|\le\|A\|+\|v_A\|\le(n+1)\|A\|$, and $u_A$ has exponents in $[-n,n]$. Since $v_A$ is symmetric,
\[
u_A-u_A^{\#}=A-A^{\#}-(y-y^{-1})v_A=0 ,
\]
so $u_A$ is symmetric. The coefficient of $y^n$ in $u_A$ is $A_n-[v_A]_{n-1}=A_n-(A_n-A_{-n})=A_{-n}$; if it vanishes, the symmetric polynomial $u_A$ has exponents in $[-(n-1),n-1]$. Integrality is preserved because the $S_j$ have integer coefficients.

For (b), let $T_j\in\mathbb Z[M]$ be defined by $T_0=1$, $T_1=M$, $T_{j+1}=2MT_j-T_{j-1}$. Then $y^j+y^{-j}=2T_j(M)$ for $j\ge1$, by induction from $(y+y^{-1})(y^j+y^{-j})=(y^{j+1}+y^{-j-1})+(y^{j-1}+y^{-j+1})$. The polynomial $T_j$ has degree $j$, and the sum $N_j$ of the absolute values of its coefficients satisfies $N_0=N_1=1$ and $N_{j+1}\le2N_j+N_{j-1}$, hence $N_j\le3^j$. Writing $P=P_0+\sum_{j=1}^nP_j(y^j+y^{-j})=P_0+\sum_{j=1}^n2P_jT_j(M)$ gives the degree bound, the integrality, and
\[
\|P\|_M\le|P_0|+\sum_{j=1}^n2|P_j|\,3^j\le3^n\|P\| .
\]

For (c), the definition \eqref{eq:fin_symproj} shows that $\mathcal H(P)$ is symmetric with exponents in $[-n,n]$ and that $[\mathcal H(P)]_j=[P]_j$ for every $j\le0$; so $P-\mathcal H(P)$ has only positive exponents. The norm bound follows by counting each $[P]_{-j}$, $j>0$, twice.
\end{proof}

\begin{lemma}

For an integer $k\ge0$ let $C_k=\frac{(2k)!}{k!\,(k+1)!}$ be the $k$-th Catalan number.
\begin{enumerate}
\item[(a)] $g_0=1$ and $g_j=-2^{j+1}C_{j-1}$ for $j\ge1$. In particular every $g_j$ is an integer, and $g_j<0$ for $j\ge1$.
\item[(b)] $j\,g_j=4(2j-3)\,g_{j-1}$ for $j\ge1$, and $|g_j|\le8^j$ for $j\ge0$.
\item[(c)] $\int_0^8z^k\,d\mu(z)=2^kC_k$ for every integer $k\ge0$. Consequently
\begin{equation}\label{eq:fin_rodgmom}
g_j=-4\int_0^8z^{j-1}\,d\mu(z)\qquad(j\ge1).
\end{equation}
\end{enumerate}
\label{lem:fin_gcoef}
\end{lemma}

\begin{proof}
For (a), the binomial series gives $\sqrt{1-4t}=\sum_{n\ge0}\binom{1/2}{n}(-4t)^n=1-2\sum_{n\ge1}C_{n-1}t^n$, because $\binom{1/2}{n}(-4)^n=-\frac2n\binom{2n-2}{n-1}=-2C_{n-1}$ for $n\ge1$. Putting $t=2y$ gives $g_j=-2\cdot2^jC_{j-1}$ for $j\ge1$.

For (b), differentiating $g^2=1-8y$ gives $g\,g'=-4$, hence $(1-8y)\,g'=-4g$. Comparing the coefficients of $y^{j-1}$ gives $j\,g_j-8(j-1)\,g_{j-1}=-4g_{j-1}$, which is the recurrence. It shows $g_1=-4$ and $|g_j|=\frac{4(2j-3)}{j}|g_{j-1}|<8\,|g_{j-1}|$ for $j\ge2$, so $|g_j|\le8^j$ for all $j\ge0$.

For (c), the substitution $z=8t$ and the beta integral give
\[
\int_0^8z^k\,d\mu(z)=\frac{8^{k+1}}{4\pi}\int_0^1t^{k-1/2}(1-t)^{1/2}\,dt=\frac{8^{k+1}}{4\pi}\,\frac{\Gamma(k+\frac12)\,\Gamma(\frac32)}{\Gamma(k+2)}=2^k\,\frac{(2k)!}{k!\,(k+1)!}=2^kC_k ,
\]
where we used $\Gamma(k+\frac12)=\frac{(2k)!}{4^kk!}\sqrt\pi$ and $\Gamma(\frac32)=\frac{\sqrt\pi}2$. By (a), $g_j=-4\cdot2^{j-1}C_{j-1}$ for $j\ge1$, which is \eqref{eq:fin_rodgmom}.
\end{proof}

\begin{lemma}

\begin{enumerate}
\item[(a)] $D$, $4Db_0$, $D\chi$ and $2L$ are Laurent polynomials with integer coefficients and exponents in $[-3,3]$; $D$ and $Db_0$ are symmetric. Explicitly
\begin{align*}
D&=8y^3-65y^2-8y+130-8y^{-1}-65y^{-2}+8y^{-3},\\
4Db_0&=-4(M^2-2)(16M-65)=-\big(8y^3-65y^2-40y+390-40y^{-1}-65y^{-2}+8y^{-3}\big),\\
D\chi&=-\big(6y^3-49y^2-8y+130-6y^{-1}-81y^{-2}+8y^{-3}\big),\\
2L&=4y^3-33y^2+24y-130+28y^{-1}-97y^{-2}+8y^{-3}.
\end{align*}
In particular $\sum_a|[2L]_a|=324$.
\item[(b)] The Laurent polynomials $D$ and $2L$ factor as
\begin{equation}\label{eq:fin_multfact}
D=\frac{(1-y^2)^2(8y-1)(y-8)}{y^3},\qquad 2L=\frac{(y-8)(y^2+1)(4y^3-y^2+12y-1)}{y^3}.
\end{equation}
\item[(c)] Let $m>1$ be a real number with base point $x$. Then $x<1/8$ if and only if $m>65/16$, and in that case the value of $D$ at $y=x$ is $4(m^2-1)(16m-65)>0$.
\end{enumerate}
\label{lem:fin_mult}
\end{lemma}

\begin{proof}
All assertions are direct computations with $M=(y+y^{-1})/2$, from which
\[
M^2-1=\frac{(1-y^2)^2}{4y^2},\qquad M^2-2=\frac{1-6y^2+y^4}{4y^2},\qquad 16M-65=\frac{(8y-1)(y-8)}{y}.
\]
\emph{The explicit forms.} By \eqref{eq:fin_mult},
\[
D=\frac{(1-y^2)^2(8y-1)(y-8)}{y^3}=\frac{(1-2y^2+y^4)(8y^2-65y+8)}{y^3},
\]
which expands to the first line of (a) and is the first identity of \eqref{eq:fin_multfact}. By \eqref{eq:fin_series}, $y-y^{-1}=-(1-y^2)/y$ and $g^2=1-8y$,
\[
b_0=-\frac{1-6y^2+y^4}{4(1-y^2)^2}=-\frac{M^2-2}{4(M^2-1)},\qquad\chi=\frac{-1+10y+y^2-6y^3}{(1-y^2)(1-8y)} .
\]
Thus $4Db_0=-4(M^2-2)(16M-65)=-(y^2-6+y^{-2})(8y-65+8y^{-1})$, which expands to the second line, and
\[
D\chi=-\frac{(1-y^2)(y-8)(-1+10y+y^2-6y^3)}{y^3}=-\frac{6y^6-49y^5-8y^4+130y^3-6y^2-81y+8}{y^3},
\]
which is the third line. The fourth line is $2L=4Db_0-2D\chi$. The four expansions show the integrality and the range of the exponents, and summing the absolute values of the seven coefficients of $2L$ gives $324$. The functions $D$ and $Db_0$ are polynomials in $M$, hence symmetric.

\emph{The factorisation of $2L$.} We have $(y^2+1)(4y^3-y^2+12y-1)=4y^5-y^4+16y^3-2y^2+12y-1$, and multiplying by $y-8$ gives $4y^6-33y^5+24y^4-130y^3+28y^2-97y+8$, which is $y^3\cdot2L$ by the fourth line of (a).

\emph{The base point.} The function $y\mapsto(y+y^{-1})/2$ is decreasing on $(0,1)$ and takes the value $65/16$ at $y=1/8$. Since $x\in(0,1)$ and $(x+x^{-1})/2=m$, we have $x<1/8$ if and only if $m>65/16$. At $y=x$ we have $M=m$, so $D$ takes the value $4(m^2-1)(16m-65)$ by \eqref{eq:fin_mult}, which is positive for $m>65/16$.
\end{proof}

\subsection{Rows with eliminated second jet} \label{subsec:rows_elim}

For a row built from $w$ and $A$ as above, the choice $\theta=-\mathcal H(B\,v+G\,w)$ makes the second jet vanish at $y=0$, but only to the first order. This is enough for the six-mode rows of Subsection~\ref{subsec:six}; it limits the gain from the term $k_\rho(x)$ to one power of $m$, while the coefficients of the rows grow exponentially with their degree. For larger slopes the second jet has to be controlled further. The device is to multiply the row by the polynomial $D=4(M^2-1)(16M-65)$, which clears the denominators of $B/(y-y^{-1})$ and of $G/g$. By Lemma~\ref{lem:fin_elim} the second jet of the resulting row is $\chi$ times the first jet plus a remainder $E_A=LA-\mathcal H(LA)$, which is a Laurent polynomial computed from $A$ and a fixed Laurent polynomial $L$ with seven terms; the vanishing of its first coefficients is a set of linear conditions on $A$. Lemma~\ref{lem:fin_cauchy} expresses the values of such a row at $M=m$ by integrals against $\mu$; it is used only in the two independence lemmas, Lemma~\ref{lem:fin_sparsespan} and Lemma~\ref{lem:fin_rankrange}.

\begin{lemma}

Let $n\ge1$ be an integer, let $A$ be a Laurent polynomial and $w$ a symmetric Laurent polynomial, both with real coefficients and exponents in $[-n,n]$.
\begin{enumerate}
\item[(a)] The entries of $\rho_{w,A}$ are symmetric Laurent polynomials with exponents in $[-(n+3),n+3]$; in particular $\rho_{w,A}$ is a row. If $A$ and $w$ have integer coefficients, then the four entries of $4\rho_{w,A}$ lie in $\mathbb Z[M]$.
\item[(b)] The jets of the row $\rho=\rho_{w,A}$ are
\begin{equation}\label{eq:fin_elimjets}
f_\rho=D\,(A+g\,w),\qquad k_\rho=\chi\,f_\rho+E_A .
\end{equation}
\item[(c)] The remainder is
\begin{equation}\label{eq:fin_elimrem}
E_A=LA-\mathcal H(LA)=\sum_{j=1}^{n+3}\big([LA]_j-[LA]_{-j}\big)\,y^j .
\end{equation}
\item[(d)] Let $m>65/16$ be a real number, $x$ its base point and $\xi=1/x$. There is an invertible real $4\times4$ matrix $\Xi_m$, depending only on $m$, such that the vector $\rho_{w,A}(m)\in\mathbb R^4$ of the values of the four entries at $M=m$ is
\begin{equation}\label{eq:fin_elimval}
\rho_{w,A}(m)=\big(A(x),\ A(\xi),\ w(x),\ \mathcal H(LA)(x)\big)\,\Xi_m
\end{equation}
for all $n$, $A$ and $w$ as above.
\end{enumerate}
\label{lem:fin_elim}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:fin_mult}(a), $D$, $Db_0$, $D\chi$ and $L$ are Laurent polynomials with exponents in $[-3,3]$, and $D$ and $Db_0$ are symmetric. Hence $R_A=(Db_0-D\chi)A-Db_0A^{\#}$ and $LA$ are Laurent polynomials with exponents in $[-(n+3),n+3]$, and
\begin{equation}\label{eq:fin_elimdiff}
R_A-LA=-Db_0\,(A+A^{\#})
\end{equation}
is a symmetric Laurent polynomial. We also use that $\mathcal H$ is linear and that $\mathcal H(S)=S$ for every symmetric Laurent polynomial $S$, both by \eqref{eq:fin_symproj}.

\emph{Proof of (a).} By Lemma~\ref{lem:fin_laurent}(a), $u_A$ and $v_A$ are symmetric with exponents in $[-n,n]$, so $Du_A$, $Dv_A$ and $Dw$ are symmetric with exponents in $[-(n+3),n+3]$; by Lemma~\ref{lem:fin_laurent}(c) the same holds for $\mathcal H(R_A)$. By Lemma~\ref{lem:fin_laurent}(b) the four entries are polynomials in $M$, so $\rho_{w,A}$ is a row. Let $A$ and $w$ have integer coefficients. Then $u_A$ and $v_A$ have integer coefficients by Lemma~\ref{lem:fin_laurent}(a), and so have $Du_A$, $Dv_A$, $Dw$ and $4R_A=(4Db_0)(A-A^{\#})-4(D\chi)A$ by Lemma~\ref{lem:fin_mult}(a). The coefficients of $\mathcal H(4R_A)$ are coefficients of $4R_A$ by \eqref{eq:fin_symproj}. By Lemma~\ref{lem:fin_laurent}(b) a symmetric Laurent polynomial with integer coefficients lies in $\mathbb Z[M]$; this gives the integrality of $4\rho_{w,A}$.

\emph{Proof of (b).} By Lemma~\ref{lem:fin_laurent}(a), $u_A+y\,v_A=A$, so $f_\rho=D(u_A+y\,v_A)+g\,Dw=D(A+g\,w)$ by \eqref{eq:fin_jetdef}. By \eqref{eq:fin_skew} and \eqref{eq:fin_mult}, $B\,v_A=b_0(A-A^{\#})$ and $G\,w=\chi\,g\,w=\chi\,(A+g\,w)-\chi A$. Therefore
\[
k_\rho=-\mathcal H(R_A)+D\,b_0(A-A^{\#})+D\chi\,(A+g\,w)-D\chi A=\chi f_\rho+R_A-\mathcal H(R_A)=\chi f_\rho+E_A .
\]

\emph{Proof of (c).} By \eqref{eq:fin_elimdiff}, $\mathcal H(R_A)=\mathcal H(LA)-Db_0(A+A^{\#})$, hence $E_A=R_A-\mathcal H(R_A)=LA-\mathcal H(LA)$. The second form follows from \eqref{eq:fin_symproj}, since $LA$ has exponents in $[-(n+3),n+3]$.

\emph{Proof of (d).} By Lemma~\ref{lem:fin_mult}(c), $0<x<1/8$ and $D$ takes at $y=x$ the value $D(m)=4(m^2-1)(16m-65)>0$. A symmetric Laurent polynomial takes the same value at $y=x$ and at $y=\xi$, namely its value at $M=m$. From $A=u_A+y\,v_A$ we get $A(x)=u_A(m)+x\,v_A(m)$ and $A(\xi)=u_A(m)+\xi\,v_A(m)$, so
\[
u_A(m)=\frac{\xi A(x)-xA(\xi)}{\xi-x},\qquad v_A(m)=\frac{A(\xi)-A(x)}{\xi-x}.
\]
By \eqref{eq:fin_elimdiff} and $A^{\#}(x)=A(\xi)$,
\[
-\mathcal H(R_A)(x)=(Db_0)(x)\,\big(A(x)+A(\xi)\big)-\mathcal H(LA)(x).
\]
Thus $\rho_{w,A}(m)$ is the image of $\big(A(x),A(\xi),w(x),\mathcal H(LA)(x)\big)$ under right multiplication by the matrix
\[
\Xi_m=\begin{pmatrix}\frac{D(m)\,\xi}{\xi-x}&-\frac{D(m)}{\xi-x}&0&(Db_0)(x)\\ -\frac{D(m)\,x}{\xi-x}&\frac{D(m)}{\xi-x}&0&(Db_0)(x)\\ 0&0&D(m)&0\\ 0&0&0&-1\end{pmatrix},
\]
which depends only on $m$; its rows hold the coefficients of $A(x)$, $A(\xi)$, $w(x)$ and $\mathcal H(LA)(x)$ in the four entries of $\rho_{w,A}(m)$. This matrix is block triangular with the diagonal blocks $\frac{D(m)}{\xi-x}\begin{pmatrix}\xi&-1\\-x&1\end{pmatrix}$, $D(m)$ and $-1$. These are invertible, the first because its determinant is $D(m)^2/(\xi-x)\ne0$.
\end{proof}

\begin{lemma}

Let $I\ge4$ and $n\ge I$ be integers, let $W\in\mathbb R[z]$ be a polynomial with exponents in $[I,n]$, and put
\begin{equation}\label{eq:fin_cauchyw}
w(y)=W(y)+W(1/y),\qquad A=-\sum_{j=-n}^{n}[g\,w]_j\,y^j .
\end{equation}
Let $x\in(0,1/8)$ and $\xi=1/x$, and suppose that $W(x)=W(\xi)=0$. Then
\begin{align}
A(\tau)&=-4\tau^{n+1}\int_0^8\frac{z^{n}\big(W(z)+W(1/z)\big)}{1-z\tau}\,d\mu(z)\qquad(\tau\in\{x,\xi\}),\label{eq:fin_cauchya}\\
\mathcal H(LA)(x)&=4\int_0^8\frac{L(1/z)\,W(z)\,(z^2-1)}{z\,(z-x)(z-\xi)}\,d\mu(z),\label{eq:fin_cauchyh}
\end{align}
where $L(1/z)$ is the value at $y=1/z$ of the Laurent polynomial $L$ of Lemma~\ref{lem:fin_mult}(a), and where $z^{n}W(z)/(1-z\tau)$, $z^{n}W(1/z)/(1-z\tau)$ and the integrand of \eqref{eq:fin_cauchyh} are polynomials in $z$.
\label{lem:fin_cauchy}
\end{lemma}

\begin{proof}
Both formulas follow from the moment identity \eqref{eq:fin_rodgmom} of Lemma~\ref{lem:fin_gcoef}(c) by summing geometric series. Note that $x\xi=1$, that $w$ is a symmetric Laurent polynomial with exponents in $[-n,n]$, and that $[g\,w]_j=\sum_i[w]_i\,g_{j-i}$ vanishes for $j<-n$, because $g_k=0$ for $k<0$; so $[A]_j=-[g\,w]_j$ for every $j\le n$.

\emph{Proof of \eqref{eq:fin_cauchya}.} For real $\tau$ and an integer $N\ge0$, \eqref{eq:fin_rodgmom} gives
\[
\sum_{k=0}^Ng_k\tau^k=1-4\tau\int_0^8\sum_{k=1}^N(z\tau)^{k-1}\,d\mu(z)=1-4\tau\int_0^8\frac{1-(z\tau)^N}{1-z\tau}\,d\mu(z),
\]
the integrand being a polynomial in $z$. By \eqref{eq:fin_cauchyw}, $A=-\sum_{|i|\le n}[w]_i\,y^i\sum_{k=0}^{n-i}g_ky^k$. Since $\sum_i[w]_i\tau^i(z\tau)^{n-i}=(z\tau)^{n}w(1/z)$ and $w$ is symmetric, we get for real $\tau\ne0$
\[
A(\tau)=-w(\tau)+4\tau\int_0^8\frac{w(\tau)-(z\tau)^{n}w(z)}{1-z\tau}\,d\mu(z),
\]
again with a polynomial integrand. As $W(x)=W(\xi)=0$, we have $w(x)=w(\xi)=W(x)+W(\xi)=0$, and \eqref{eq:fin_cauchya} follows for $\tau\in\{x,\xi\}$. The functions $z^{n}W(z)$ and $z^{n}W(1/z)$ are polynomials, because $W$ has degree at most $n$. The factor $1-z\tau$ vanishes only at $z=1/\tau$, which is $\xi$ for $\tau=x$ and $x$ for $\tau=\xi$; at both points $W(z)$ and $W(1/z)$ vanish. So the two quotients are polynomials.

\emph{Proof of \eqref{eq:fin_cauchyh}.} Put $\Psi(\tau)=\sum_{j\ge0}[LA]_{-j}\tau^j$, a polynomial. By \eqref{eq:fin_symproj},
\[
\mathcal H(LA)(x)=\Psi(x)+\Psi(\xi)-\Psi(0).
\]
Let $j\ge0$. By Lemma~\ref{lem:fin_mult}(a), $L$ has exponents in $[-3,3]$, so $[LA]_{-j}=\sum_{|i|\le3}[L]_i[A]_{-j-i}$, where the indices satisfy $-j-i\le3\le n$; hence $[A]_{-j-i}=-[g\,w]_{-j-i}$ and $[LA]_{-j}=-[L\,g\,w]_{-j}$. The series $L(y)\,g(y)\,W(y)$ has only exponents at least $I-3>0$, so $[LA]_{-j}=-[g\cdot L(y)W(1/y)]_{-j}$. Put
\[
\mathcal F(z)=L(1/z)\,W(z)=\sum_k\mathcal F_kz^k ,
\]
a polynomial with exponents in $[I-3,n+3]$; then $L(y)W(1/y)=\sum_k\mathcal F_ky^{-k}$. For $k\ge1$, by \eqref{eq:fin_rodgmom},
\[
\sum_{j\ge0}[g\,y^{-k}]_{-j}\tau^j=\sum_{j=0}^kg_{k-j}\tau^j=\tau^k-4\int_0^8\frac{z^k-\tau^k}{z-\tau}\,d\mu(z).
\]
Summing over $k$ with the weights $-\mathcal F_k$,
\[
\Psi(\tau)=-\mathcal F(\tau)+4\int_0^8\frac{\mathcal F(z)-\mathcal F(\tau)}{z-\tau}\,d\mu(z)\qquad(\tau\in\mathbb R),
\]
with a polynomial integrand. Since $W(x)=W(\xi)=0$ and $I-3>0$, we have $\mathcal F(x)=\mathcal F(\xi)=\mathcal F(0)=0$, and therefore
\[
\mathcal H(LA)(x)=4\int_0^8\mathcal F(z)\Big(\frac1{z-x}+\frac1{z-\xi}-\frac1z\Big)d\mu(z)=4\int_0^8\frac{\mathcal F(z)\,(z^2-1)}{z\,(z-x)(z-\xi)}\,d\mu(z),
\]
because $z(z-\xi)+z(z-x)-(z-x)(z-\xi)=z^2-x\xi=z^2-1$. As $\mathcal F$ vanishes at $0$, $x$ and $\xi$, the integrand is a polynomial.
\end{proof}

\section{Low slopes} \label{sec:low}

For slopes up to $13/2$ the errors $\eta$ and $\zeta$ of Lemma~\ref{lem:fin_approx}, which are of size $m/H$, are too large in comparison with the main terms, and two terms of the expansion of $V$ and $Z$ in powers of $1/H$ do not suffice. We use four. Their coefficients $P_j(m)$ and $Q_j(m)$ are values of algebraic functions which are holomorphic near $M=\infty$, and the conditions on a pair $(v,w)$ of polynomials are that certain Laurent coefficients at $M=\infty$ of the combinations $v\,P_j+w\,Q_j$ vanish. These are finitely many linear equations with rational coefficients. Lemma~\ref{lem:fin_lowslp} bounds the value of a row which satisfies them. Lemma~\ref{lem:fin_lowcert} exhibits, by an exact computation for each of ten triples of parameters, rows with integer coefficients whose determinant is a nonzero constant (for one of the triples, three rows with a constant minor), so that independence holds at every $m$. Lemma~\ref{lem:fin_lowbound} draws the conclusion; the ten triples correspond to the position of $T$ relative to the nearest integer. This section uses from Section~\ref{sec:rows} only the notions of a row and of its value. The definition comes first; that the functions which it introduces are well defined and holomorphic for $|M|>8$ is the first item of Lemma~\ref{lem:fin_lowslp}.

\begin{definition}

Let $M$ be a complex variable with $|M|>8$. With principal branches of the square roots, the \textbf{low-slope coefficient functions} are
\begin{equation}\label{eq:fin_lowa}
\omega=M\sqrt{1-M^{-2}},\qquad P_0=M-\omega,\qquad P_1=\frac{M^2-2}{2\omega},\qquad P_2=\frac{P_1^2}{2\omega},\qquad P_3=\frac{P_1P_2}{\omega},
\end{equation}
\begin{equation}\label{eq:fin_lowb}
\begin{gathered}
Q_0=\sqrt{1-8P_0},\qquad Q_1=\frac{4M-2+8P_0-8P_1}{2Q_0},\\
Q_2=\frac{5-4M+8P_1-8P_2-Q_1^2}{2Q_0},\qquad Q_3=\frac{8P_2-8P_3-2Q_1Q_2}{2Q_0}.
\end{gathered}
\end{equation}

For a function $\Phi$ holomorphic on $|M|>8$ with at most a pole at $M=\infty$, write $\Phi=\sum_{i}[\Phi]_{M^i}M^i$ for its Laurent expansion at $M=\infty$ (finitely many $i>0$), $\deg_M\Phi$ for the largest $i$ with $[\Phi]_{M^i}\ne0$, and $\operatorname{pol}\Phi=\sum_{i\ge0}[\Phi]_{M^i}M^i$ for its \textbf{polynomial part}.

For polynomials $v,w\in\mathbb R[M]$ put
\begin{equation}\label{eq:fin_lowl}
L_j=L_j(v,w)=v\,P_j+w\,Q_j\qquad(j=0,1,2,3).
\end{equation}
The \textbf{low row} of $(v,w)$ is the row
\begin{equation}\label{eq:fin_lowrow}
\rho(v,w)=(u,v,w,\theta),\qquad u=-\operatorname{pol}L_0,\qquad\theta=-\operatorname{pol}L_1 .
\end{equation}
For integers $k\ge1$, $e\in\{0,1\}$ and $d\ge0$ the \textbf{constraint space} $\mathcal K(k,e,d)$ is the set of pairs $(v,w)\in\mathbb R[M]^2$ with $\deg v,\deg w\le d$ and
\begin{equation}\label{eq:fin_lowk}
[L_0]_{M^{-i}}=0\ \ (1\le i\le k),\qquad\deg_ML_2\le k-1+e,\qquad\deg_ML_3\le2k-1+e .
\end{equation}
\label{def:fin_low}
\end{definition}

\begin{lemma}

\begin{enumerate}
\item[(a)] For every complex number $M$ with $|M|>8$ one has $\omega\ne0$, $P_0=M^{-1}/\bigl(1+\sqrt{1-M^{-2}}\bigr)$ and $|P_0|<1/15$. Consequently the functions $\omega$, $P_j$ and $Q_j$ ($0\le j\le3$) of \eqref{eq:fin_lowa} and \eqref{eq:fin_lowb} are well defined and holomorphic on $|M|>8$, and each of them has at most a pole at $M=\infty$.
\item[(b)] Let $m\ge32$, $H\ge m^2$, $V$ and $Z\ge0$ be real numbers with $V<mH$ which satisfy \eqref{eq:fin_hvconic} and \eqref{eq:fin_hvsquare}, and let $T=\log H/\log m$ be the slope. Let $1\le k\le6$, $e\in\{0,1\}$ and $0\le d\le4$ be integers, let $h>0$, and let $(v,w)\in\mathcal K(k,e,d)$ be a pair all of whose coefficients have absolute value at most $h$. Then the low row $\rho=\rho(v,w)$ satisfies
\begin{equation}\label{eq:fin_lowvalp}
|\Lambda_\rho(m;H,V,Z)|\le2^{47}h\,\big(m^{T-k-1}+m^{-1}+m^{k-1+e-T}+m^{2k-1+e-2T}+m^{d+2-3T}\big).
\end{equation}
\end{enumerate}
\label{lem:fin_lowslp}
\end{lemma}

\begin{proof}

Item (a) is elementary: for $|M|>8$ one has $|\sqrt{1-M^{-2}}-1|\le|M|^{-2}$, which gives $\omega\ne0$, the formula for $P_0$ and $|P_0|<1/15$, hence $\operatorname{Re}(1-8P_0)>0$ and $Q_0\ne0$; the other functions are rational expressions in $M,\omega,P_0,Q_0$ with denominators powers of $\omega$ and $Q_0$.

For (b), the point is that $V/H$ and $Z/H$ are the values at $z_0=1/H$ of two functions holomorphic near $z=0$ whose first four Taylor coefficients are $P_j(m)$ and $Q_j(m)$. Indeed, with $\sigma=\sqrt{m^2-1}$ and $c=(m^2-2)/(m^2-1)$, the conic \eqref{eq:fin_hvconic} and $V<mH$ give $V=H\,P(z_0)$ for $P(z)=m-\sigma\sqrt{1-cz}$, and \eqref{eq:fin_hvsquare} gives $Z=H\,Q(z_0)$ for $Q=\sqrt W$, $W(z)=1-8P(z)+(4m-2+8P(z))z+(5-4m)z^2$; comparing coefficients in $P^2-2mP+1+(m^2-2)z=0$ and in $Q^2=W$ with \eqref{eq:fin_lowa} and \eqref{eq:fin_lowb} identifies the coefficients. Hence
\[
\Lambda_\rho(m;H,V,Z)=H\,(u+L_0)(m)+(\theta+L_1)(m)+\frac{L_2(m)}H+\frac{L_3(m)}{H^2}+\varepsilon ,
\]
where the Taylor remainders of $P$ and of $Q$ (the latter by Cauchy's estimate on $|z|=1/(8\sqrt m)$, where $|Q|<6/5$) give $|\varepsilon|<2^{15}h\,m^{d+2-3T}$.

The four main terms are where the definition of $\mathcal K(k,e,d)$ enters. By (a) each $L_j$ has a Laurent expansion in $M$ on $|M|>8$; by \eqref{eq:fin_lowrow} and \eqref{eq:fin_lowk}, $u+L_0$ has only exponents of $M$ below $-k$, $\theta+L_1$ only negative exponents, and $L_2$, $L_3$ no exponents above $k-1+e$ and $2k-1+e$. Cauchy's estimates on the circle $|M|=16$, where elementary bounds give $\max|L_j|<2^{18}h,\,2^{25}h,\,2^{32}h,\,2^{40}h$ for $j=0,1,2,3$, and geometric summation at $M=m\ge32$ then bound the four terms by $2^{47}h\,m^{T-k-1}$, $2^{30}h\,m^{-1}$, $2^{33}h\,m^{k-1+e-T}$ and $2^{41}h\,m^{2k-1+e-2T}$. Together with the bound for $\varepsilon$ this is \eqref{eq:fin_lowvalp}.
\end{proof}

\begin{lemma}

Let $\mathcal R$ be the list of the ten triples $(k,e,d)$
\[
(2,0,3),\ (2,1,3),\ (3,0,4),\ (3,1,3),\ (4,0,4),\ (4,1,3),\ (5,0,4),\ (5,1,4),\ (6,0,4),\ (6,1,4).
\]
\begin{enumerate}
\item[(a)] For every $(k,e,d)\in\mathcal R$ other than $(2,0,3)$ let $(u_i,v_i,w_i,\theta_i)$, $1\le i\le4$, be the four quadruples of polynomials in $\mathbb Z[M]$ listed for $(k,e,d)$ in the table of rows of Computation C1 of the appendix (the table is part of the deposited data). Then $(v_i,w_i)\in\mathcal K(k,e,d)$ and $\rho(v_i,w_i)=(u_i,v_i,w_i,\theta_i)$ for $1\le i\le4$; all coefficients of these polynomials have absolute value at most $33397249878<2^{36}$; and the determinant of the $4\times4$ matrix with rows $\rho(v_1,w_1),\dots,\rho(v_4,w_4)$ is a nonzero constant polynomial.
\item[(b)] The three pairs
\begin{gather*}
(-4M^3+96,\ -M^3-2M^2-6M+40),\qquad(-4M^3+96M,\ -M^3-2M^2+18M-8),\\
(-4M^3+16M^2,\ -M^3+2M^2+2M)
\end{gather*}
lie in $\mathcal K(2,0,3)$, and their low rows are
\begin{align*}
\rho_1&=(M^3+2M^2-60,\ -4M^3+96,\ -M^3-2M^2-6M+40,\\
&\qquad2M^4-M^3-2M^2-44M+76),\\
\rho_2&=(M^3+2M^2-24M-12,\ -4M^3+96M,\ -M^3-2M^2+18M-8,\\
&\qquad2M^4-M^3-50M^2+28M+28),\\
\rho_3&=(M^3-2M^2-8M+4,\ -4M^3+16M^2,\ -M^3+2M^2+2M,\\
&\qquad2M^4-9M^3+2M^2+12M-4).
\end{align*}
The determinant of the $3\times3$ matrix formed by the first three entries of $\rho_1,\rho_2,\rho_3$ is the constant $-3072$, and each $\rho_i=(u,v,w,\theta)$ satisfies identically
\begin{equation}\label{eq:fin_lowsection}
u\,(M-1)^2+v\,(M-1)+w\,(M^2-4M+2)+\theta=0 .
\end{equation}
\end{enumerate}
\label{lem:fin_lowcert}
\end{lemma}

\begin{proof}
This is a finite exact computation over $\mathbb Q$, carried out by computer (Computation C1 of the appendix); what is computed is the following.

\emph{Reduction to rational linear algebra.} By Lemma~\ref{lem:fin_lowslp}(a) the functions $P_j,Q_j$ of Definition~\ref{def:fin_low} have Laurent expansions at $M=\infty$. Their coefficients are rational, and they are determined by \eqref{eq:fin_lowa}, \eqref{eq:fin_lowb} from the series of $\sqrt{1-M^{-2}}$ in powers of $M^{-1}$ and from the square root with constant term $1$ of the power series $1-8P_0$. Their leading exponents of $M$ are $-1,1,1,1$ for $P_0,\dots,P_3$ and $0,0,1,1$ for $Q_0,\dots,Q_3$. For $v=\sum_{i\le d}v_iM^i$ and $w=\sum_{i\le d}w_iM^i$ the coefficient $[L_j]_{M^\ell}$ is the linear form $\sum_iv_i[P_j]_{M^{\ell-i}}+\sum_iw_i[Q_j]_{M^{\ell-i}}$ in the $2d+2$ unknowns, with rational coefficients. Since $\deg_ML_2,\deg_ML_3\le d+1$, the conditions \eqref{eq:fin_lowk} are the finitely many equations $[L_0]_{M^{-i}}=0$ ($1\le i\le k$), $[L_2]_{M^\ell}=0$ ($k+e\le\ell\le d+1$), $[L_3]_{M^\ell}=0$ ($2k+e\le\ell\le d+1$). Thus $\mathcal K(k,e,d)$ is the real span of the rational kernel of an explicit rational matrix, and by \eqref{eq:fin_lowrow} the low row of a rational kernel vector lies in $\mathbb Q[M]^4$.

\emph{The computation.} For each triple of $\mathcal R$: the Laurent expansions are computed exactly; the reduced echelon basis of the rational kernel is taken, the unknowns being ordered as $v_0,\dots,v_d$, then $w_0,\dots,w_d$; each basis vector is multiplied by the positive rational number that makes its low row a primitive vector of $\mathbb Z[M]^4$; the conditions \eqref{eq:fin_lowk}, in the form
\[
u+L_0=O(M^{-k-1}),\qquad\theta+L_1=O(M^{-1}),\qquad\deg_ML_2\le k-1+e,\qquad\deg_ML_3\le2k-1+e,
\]
are checked again on the scaled rows; and the determinant of the first four rows is computed in $\mathbb Q[M]$. For the nine triples of (a) these first four scaled rows are the rows of the table of Computation C1; at $(5,1,4)$ the kernel has dimension $5$ and its fifth basis vector is not used. The outcome is: the numbers of equations are $6,4,6,4,6,4,6,5,6,6$ in the order of $\mathcal R$, the matrices have full row rank except at $(2,0,3)$ (rank $5$), so the kernels have dimensions $3,4,4,4,4,4,4,5,4,4$; the largest absolute values of the coefficients of the rows used are
\begin{gather*}
96,\quad124,\quad80560,\quad909,\quad2217488,\quad191505,\quad46064656,\quad282083797,\\
33397249878,\quad33397249878 ;
\end{gather*}
and for the nine triples of (a) the determinant of the first four rows is the constant
\begin{gather*}
-8000,\qquad67341980041000,\qquad45697600,\\
1704593994078376914240,\qquad2198202547107840,\\
46326530569261816644289024,\qquad734462071435609948637433589376,\\
85170143771096317469843530300929319936\\
\text{(for both $(6,0,4)$ and $(6,1,4)$, whose equations coincide)}.
\end{gather*}
At $(2,0,3)$ the three basis rows are $\rho_1,\rho_2,\rho_3$ of (b). The $3\times3$ determinant and the three identities \eqref{eq:fin_lowsection} are polynomial identities with small integer coefficients.

\end{proof}

\begin{lemma}

Let $m\ge2$, $H$, $V$ and $Z\ge0$ be integers with $V<mH$ which satisfy \eqref{eq:fin_hvconic} and \eqref{eq:fin_hvsquare}. If
\[
m^2\le H\le m^{13/2},
\]
then $m<2^{350}$.
\label{lem:fin_lowbound}
\end{lemma}

\begin{proof}

For a suitable triple $(k,e,d)$, the values at $(m;H,V,Z)$ of the integral low rows of Lemma~\ref{lem:fin_lowcert} are integers of absolute value less than $1$, hence zero; the constant determinant then gives a contradiction.

Suppose $m\ge2^{350}$ and put $T=\log H/\log m\in[2,13/2]$. Choose a triple $(k,e,d)$ of the list $\mathcal R$ of Lemma~\ref{lem:fin_lowcert} as follows: if $|T-k|\le1/4$ for some $k\in\{2,\dots,6\}$, take $e=0$ and $d=3$ for $k=2$, $d=4$ for $k\ge3$; otherwise $k+1/4<T<k+3/4$ for some $k\in\{2,\dots,5\}$, or $25/4<T\le13/2$ and $k=6$, and we take $e=1$ and $d=3,3,3,4,4$ for $k=2,3,4,5,6$.

\emph{The five exponents.} In each case the exponents of $m$ in \eqref{eq:fin_lowvalp} are at most $-1/4$. For $e=0$ and $|T-k|\le1/4$: $T-k-1\le-3/4$, $k-1-T\le-3/4$ and $2k-1-2T\le-1/2$. For $e=1$ and $k+1/4\le T\le k+3/4$: $T-k-1\le-1/4$, $k-T\le-1/4$ and $2k-2T\le-1/2$. Finally $d+2-3T\le-1$: for $k=2$ we have $d=3$ and $T\ge2$; for $k\ge3$ we have $d\le4$ and $T\ge11/4$.

\emph{Vanishing of the values.} Let $\rho$ be one of the rows of Lemma~\ref{lem:fin_lowcert} for the chosen triple: one of the four rows of (a), or one of $\rho_1,\rho_2,\rho_3$ of (b). It is the low row of a pair $(v,w)\in\mathcal K(k,e,d)$ with integer coefficients of absolute value less than $2^{36}$, and its entries lie in $\mathbb Z[M]$. Hence $\Lambda_\rho(m;H,V,Z)$ is an integer, and by Lemma~\ref{lem:fin_lowslp}(b) with $h=2^{36}$
\[
|\Lambda_\rho(m;H,V,Z)|\le5\cdot2^{83}\,m^{-1/4}\le5\cdot2^{83-87.5}<1 .
\]
Therefore $\Lambda_\rho(m;H,V,Z)=0$ for each of these rows; that is, the vector $(H,V,Z,1)$ is annihilated by the matrix whose rows are the values of the rows at $M=m$.

\emph{Conclusion.} If $(k,e,d)\ne(2,0,3)$, the four rows of Lemma~\ref{lem:fin_lowcert}(a) have a determinant which is a nonzero constant, so the matrix of their values at $M=m$ is invertible; this contradicts $(H,V,Z,1)\ne0$. If $(k,e,d)=(2,0,3)$, the $3\times4$ matrix of the values of $\rho_1,\rho_2,\rho_3$ at $M=m$ has a $3\times3$ minor equal to $-3072$, so its kernel has dimension one. By \eqref{eq:fin_lowsection} the kernel contains $\big((m-1)^2,\ m-1,\ m^2-4m+2,\ 1\big)$, and it contains $(H,V,Z,1)$. Both vectors have last coordinate $1$, so they are equal and $H=(m-1)^2<m^2$, contrary to the hypothesis. Hence $m<2^{350}$.
\end{proof}

\section{Middle slopes} \label{sec:mid}

In this section the slope lies between $13/2$ and $8300$, and the rows are built from modes. Two constructions are needed: six modes without multiplier for $T<315/2$, in Subsection~\ref{subsec:six}, and rows with eliminated second jet built from a number of modes that does not depend on the degree, in Subsection~\ref{subsec:sparse}. The result of the section is Lemma~\ref{lem:fin_sparsecap}.

\subsection{Six modes} \label{subsec:six}

Fix the degree $d=\lfloor T-3/2\rfloor$. Each of the modes $w_0,\dots,w_5$ gives a row whose first jet begins at $y^{d+1}$ and whose second jet begins at $y$. Two linear conditions on a combination of the six rows push the first jet to $y^{d+3}$, and they leave a space of dimension four when they are independent. The determinant of four combinations is a polynomial in $M$. Lemma~\ref{lem:fin_sixmode} shows that it is not the zero polynomial as soon as one $6\times6$ determinant $\Delta_d$ of rational numbers, formed with values at $M=5/4$, is nonzero, and Lemma~\ref{lem:fin_sixcert} verifies this by computation for the $151$ degrees which occur. An integer root $m$ of a nonzero polynomial is bounded by the size of its coefficients, and this is how Lemma~\ref{lem:fin_middle} concludes. Its proof is the model for the proofs of Lemma~\ref{lem:fin_sparsecap} and Lemma~\ref{lem:fin_tall}.

\begin{definition}

Let $d\ge5$ be an integer. For $0\le\ell\le5$ let $w_\ell$ be the mode of index $\ell$, $c_\ell(j)$ its coefficients and $A_\ell$ its truncation of degree $d$, and put
\begin{equation}\label{eq:fin_sixrow}
v_\ell=v_{A_\ell},\qquad u_\ell=u_{A_\ell},\qquad\theta_\ell=-\mathcal H\big(B\,v_\ell+G\,w_\ell\big).
\end{equation}
The \textbf{six-mode rows of degree} $d$ are the quadruples $\rho_\ell=(u_\ell,v_\ell,w_\ell,\theta_\ell)$, $0\le\ell\le5$. The \textbf{six-mode constraint space} is
\begin{equation}\label{eq:fin_sixker}
\mathcal K_d=\Big\{\lambda\in\mathbb R^6:\ \sum_{\ell=0}^5\lambda_\ell c_\ell(d+1)=\sum_{\ell=0}^5\lambda_\ell c_\ell(d+2)=0\Big\},
\end{equation}
and for $\lambda\in\mathbb R^6$ we write $\rho_\lambda=\sum_{\ell=0}^5\lambda_\ell\rho_\ell$. The \textbf{certificate determinant} $\Delta_d$ is the determinant of the $6\times6$ matrix whose row of index $\ell$ is
\begin{equation}\label{eq:fin_sixcert}
\big(c_\ell(d+1),\ c_\ell(d+2),\ A_\ell(2),\ A_\ell(1/2),\ w_\ell(2),\ \theta_\ell(2)\big),
\end{equation}
the last four entries being the values of the Laurent polynomials $A_\ell,w_\ell,\theta_\ell$ at $y=2$ and $y=1/2$. The \textbf{size constants} of degree $d$ are the integers
\begin{equation}\label{eq:fin_sixsizes}
U_d=2(d+1)(d+6)\,8^{d+5},\qquad Q_d=8(2d+1)U_d+10^6,\qquad K_d=3^{d+1}\,8^{2d+15}\,Q_d .
\end{equation}
\label{def:fin_six}
\end{definition}

\begin{lemma}

Let $d\ge5$ be an integer and $0\le\ell\le5$.
\begin{enumerate}
\item[(a)] The Laurent polynomials $u_\ell$, $v_\ell$, $w_\ell$ and $4\theta_\ell$ are symmetric, have integer coefficients, and have exponents in $[-d,d]$, $[-(d-1),d-1]$, $[-\ell,\ell]$ and $[-d,d]$ respectively. In particular $\rho_\ell$ is a row.
\item[(b)] The Laurent expansions at $y=0$ of the two jets are
\[
f_{\rho_\ell}=\sum_{j>d}c_\ell(j)\,y^j,\qquad k_{\rho_\ell}=\sum_{j>0}[k_{\rho_\ell}]_j\,y^j .
\]
Consequently, for $\lambda\in\mathcal K_d$ the jets $f_{\rho_\lambda}$ and $k_{\rho_\lambda}$ extend holomorphically to $|y|<1/8$ and vanish at $y=0$ to order at least $d+3$ and at least $1$ respectively.
\item[(c)] The $c_\ell(j)$ are integers with $|c_\ell(j)|\le2\cdot8^{j+\ell}$ for $j\ge0$, and
\[
\|u_\ell\|\le U_d,\qquad\|v_\ell\|\le U_d,\qquad\|w_\ell\|\le2,\qquad\|4\theta_\ell\|\le Q_d .
\]
\item[(d)] If $\Delta_d\ne0$, then $\dim\mathcal K_d=4$, and for every basis $\lambda^{(1)},\dots,\lambda^{(4)}$ of $\mathcal K_d$ the determinant of the $4\times4$ matrix with rows $\rho_{\lambda^{(1)}},\dots,\rho_{\lambda^{(4)}}$, a polynomial in $M$, does not vanish at $M=5/4$.
\end{enumerate}
\label{lem:fin_sixmode}
\end{lemma}

\begin{proof}
We first record what is used of the coefficients of $g$, $B$ and $G$. By Lemma~\ref{lem:fin_gcoef}(a),(b) the $g_j$ are integers and $|g_j|\le8^j$ for all $j\ge0$. Therefore the $c_\ell(j)$ are integers, and $|c_\ell(j)|\le|g_{j-\ell}|+|g_{j+\ell}|\le2\cdot8^{j+\ell}$ for $j\ge0$, where $g_i=0$ for $i<0$; this is the first assertion of (c). Next,
\[
4B=(y^{-1}-6y+y^3)\sum_{i\ge0}y^{2i}=y^{-1}-5y-4\sum_{i\ge1}y^{2i+1},
\]
so the coefficients of $4B$ are integers of absolute value at most $5$ and $B$ has no exponent below $-1$. Finally $G$ is the product of $(-1+10y+y^2-6y^3)/(1-y^2)=-1+10y+4y^3+4y^5+\cdots$ and $(1-8y)^{-1/2}=\sum_{j\ge0}2^j\binom{2j}jy^j=1+4y+24y^2+160y^3+1120y^4+8064y^5+\cdots$; it is a power series with integer coefficients $G_i=[G]_i$, and
\begin{equation}\label{eq:fin_sixg}
(G_0,\dots,G_5)=(-1,\ 6,\ 16,\ 84,\ 496,\ 3236).
\end{equation}

\emph{Proof of (a).} The Laurent polynomial $A_\ell$ has integer coefficients and exponents in $[-\ell,d]\subset[-d,d]$. By Lemma~\ref{lem:fin_laurent}(a) with $n=d$, $u_\ell$ and $v_\ell$ are symmetric with integer coefficients and exponents in $[-d,d]$ and $[-(d-1),d-1]$. The statement for $w_\ell$ is clear. The series $Bv_\ell+Gw_\ell$ has no exponent below $-d$, because $B$ has none below $-1$, $v_\ell$ none below $-(d-1)$, $G$ none below $0$ and $w_\ell$ none below $-\ell\ge-d$; and $4(Bv_\ell+Gw_\ell)$ has integer coefficients. By Lemma~\ref{lem:fin_laurent}(c), $4\theta_\ell=-\mathcal H\big(4(Bv_\ell+Gw_\ell)\big)$ is symmetric with exponents in $[-d,d]$, and by \eqref{eq:fin_symproj} its coefficients are, up to sign, coefficients of $4(Bv_\ell+Gw_\ell)$, hence integers. By Lemma~\ref{lem:fin_laurent}(b) the four entries of $\rho_\ell$ are then polynomials in $M$ with rational coefficients, so $\rho_\ell$ is a row.

\emph{Proof of (b).} By Lemma~\ref{lem:fin_laurent}(a), $u_\ell+yv_\ell=A_\ell$, so by \eqref{eq:fin_jetdef} $f_{\rho_\ell}=A_\ell+gw_\ell=\sum_{j>d}c_\ell(j)y^j$; the last equality holds by \eqref{eq:fin_modes} and \eqref{eq:fin_modetrunc}, because $g\,w_\ell$ has no exponent below $-\ell$. Also $k_{\rho_\ell}=P-\mathcal H(P)$ with $P=Bv_\ell+Gw_\ell$, which has only positive exponents by Lemma~\ref{lem:fin_laurent}(c). For $\lambda\in\mathcal K_d$ the coefficients of $y^{d+1}$ and $y^{d+2}$ in $f_{\rho_\lambda}=\sum_\ell\lambda_\ell f_{\rho_\ell}$ vanish by \eqref{eq:fin_sixker}. Both jets are holomorphic on $0<|y|<1/8$ by \eqref{eq:fin_jetdef}; a Laurent expansion at $0$ without negative exponents means that the singularity at $0$ is removable, and the orders of vanishing are read off from the expansions.

\emph{Proof of (c).} The bound for $c_\ell(j)$ was shown at the beginning. The Laurent polynomial $A_\ell$ has at most $d+6$ nonzero coefficients, each of absolute value at most $2\cdot8^{d+5}$ (for $j<0$ one has $|c_\ell(j)|=|g_{j+\ell}|\le8^5$), so $\|A_\ell\|\le2(d+6)8^{d+5}$, and Lemma~\ref{lem:fin_laurent}(a) gives $\|v_\ell\|\le d\|A_\ell\|\le U_d$ and $\|u_\ell\|\le(d+1)\|A_\ell\|\le U_d$. Every coefficient of $4Bv_\ell$ is a sum $\sum_i[4B]_{k-i}[v_\ell]_i$, of absolute value at most $5\|v_\ell\|$, and the exponents $k\le0$ that occur are $-d,\dots,0$. By Lemma~\ref{lem:fin_laurent}(c),
\[
\|\mathcal H(4Bv_\ell)\|\le10(d+1)\|v_\ell\|\le8(2d+1)U_d .
\]
The coefficients of $Gw_\ell$ at exponents $\le0$ are $G_0$ for $\ell=0$ and $G_0,\dots,G_\ell$ (at the exponents $-\ell,\dots,0$) for $\ell\ge1$, since $y^\ell G$ has only positive exponents when $\ell\ge1$. By \eqref{eq:fin_sixg} their absolute values sum to at most $3839$, so $\|\mathcal H(4Gw_\ell)\|\le8\cdot3839<10^6$. As $\mathcal H$ is linear, $\|4\theta_\ell\|\le Q_d$.

\emph{Proof of (d).} Assume $\Delta_d\ne0$. Then the six columns of the matrix with the rows \eqref{eq:fin_sixcert} are linearly independent; in particular the $6\times2$ matrix $(c_\ell(d+1),c_\ell(d+2))_{0\le\ell\le5}$ formed by its first two columns has rank two, and $\dim\mathcal K_d=4$ by \eqref{eq:fin_sixker}. Let $\Phi:\mathbb R^6\to\mathbb R^4$ be the linear map $\lambda\mapsto\sum_\ell\lambda_\ell\big(A_\ell(2),A_\ell(1/2),w_\ell(2),\theta_\ell(2)\big)$. If $\lambda\in\mathcal K_d$ and $\Phi(\lambda)=0$, then $\lambda$ annihilates all six columns of the matrix, so $\lambda=0$. Thus $\Phi$ is injective on $\mathcal K_d$, and $\Phi(\lambda^{(1)}),\dots,\Phi(\lambda^{(4)})$ are linearly independent. Now let $\rho_\lambda=(u,v,w,\theta)$ and $A=\sum_\ell\lambda_\ell A_\ell$, so $A=u+yv$. The point $y=2$ has $M=5/4$, and $u,v$ are symmetric, so
\[
A(2)=u(5/4)+2\,v(5/4),\qquad A(1/2)=u(5/4)+\tfrac12\,v(5/4),
\]
while the values of $w$ and $\theta$ at $y=2$ are $w(5/4)$ and $\theta(5/4)$. Hence $\Phi(\lambda)$ is the image of the row vector $\rho_\lambda(5/4)\in\mathbb R^4$ under a fixed invertible linear map (its determinant is $\tfrac12-2\ne0$). The four vectors $\rho_{\lambda^{(i)}}(5/4)$ are therefore linearly independent, which is the assertion.
\end{proof}

\begin{lemma}

For every integer $d$ with $5\le d\le155$ one has $\Delta_d\ne0$.
\label{lem:fin_sixcert}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:fin_sixmode}(a) and (c), the numbers $c_\ell(d+1),c_\ell(d+2)$ are integers and $A_\ell$, $w_\ell$, $4\theta_\ell$ are Laurent polynomials with integer coefficients. Hence every entry of the matrix with the rows \eqref{eq:fin_sixcert} lies in $\mathbb Z[1/2]$, and so does $\Delta_d$. Let $p=10^9+7$, an odd prime. Reduction modulo $p$ is a ring homomorphism $\mathbb Z[1/2]\to\mathbb F_p$, so $\Delta_d\ne0$ as soon as the determinant of the reduced matrix is nonzero in $\mathbb F_p$. That it is nonzero for every $5\le d\le155$ is a finite exact computation, carried out by computer (Computation C2 of the appendix); what is computed is the following.

The reduced matrix is obtained from the definitions \eqref{eq:fin_modes}, \eqref{eq:fin_modetrunc}, \eqref{eq:fin_sixrow} in exact arithmetic modulo $p$. The residues of the integers $g_j$, $0\le j\le162$, come from $g_0=1$ and the recurrence $j\,g_j=4(2j-3)\,g_{j-1}$ of Lemma~\ref{lem:fin_gcoef}(b), in which every $j\le162$ is invertible modulo $p$. They give $c_\ell(d+1)$, $c_\ell(d+2)$, the coefficients $-c_\ell(j)$ of $A_\ell$, and with them $A_\ell(2)$ and $A_\ell(1/2)$. By \eqref{eq:fin_symproj},
\[
\theta_\ell(2)=-\Big([P]_0+\sum_{k<0}[P]_k\,\big(2^{|k|}+2^{-|k|}\big)\Big),\qquad P=B\,v_\ell+G\,w_\ell ,
\]
and the coefficients $[P]_k$, $-d\le k\le0$, are computed from the identity $B\,v_\ell=b_0\,(A_\ell-A_\ell^{\#})$, which holds by \eqref{eq:fin_skew} and \eqref{eq:fin_mult}, from the expansion $b_0=-\tfrac14+\sum_{a\ge1}a\,y^{2a}$, and from the coefficients \eqref{eq:fin_sixg} of $G$.

For each of the $151$ values $5\le d\le155$ the determinant of the reduced matrix is a nonzero element of $\mathbb F_p$. The first three residues are
\[
\Delta_5\equiv924024022,\qquad\Delta_6\equiv289016137,\qquad\Delta_7\equiv477279344\pmod p ,
\]
and the product of the $151$ residues is $488190958$ modulo $p$.

\end{proof}

\begin{lemma}

Let $m\ge5$, $H\ge1$, $V$ and $Z\ge0$ be integers with $V<mH$ which satisfy \eqref{eq:fin_hvconic} and \eqref{eq:fin_hvsquare}. Let $T=\log H/\log m$ be the slope, assume $T\ge13/2$, and let $d=\lfloor T-3/2\rfloor$, so that $d\ge5$.
\begin{enumerate}
\item[(i)] If $\Delta_d\ne0$, then $m\le24K_d^4$.
\item[(ii)] If $T<315/2$, then $m<10^{2085}$.
\end{enumerate}
\label{lem:fin_middle}
\end{lemma}

\begin{proof}

The idea for (i) is to produce four rows with integer coefficients whose values at $(m;H,V,Z)$ are integers of absolute value less than $1$ as soon as $m$ is large, while their determinant is a nonzero polynomial in $M$ of controlled size; the vanishing of the four values then makes $m$ a root of this determinant.

Assume $\Delta_d\ne0$. Since $24K_d^4>17$ we may assume $m\ge17$. Then $H=m^T>11$, so Lemma~\ref{lem:fin_approx} applies; let $x$ be the base point of $m$ and $\eta,\zeta$ the approximation errors of $(m,H,V,Z)$.

\emph{Four integral rows.} By Lemma~\ref{lem:fin_sixmode}(d), $\dim\mathcal K_d=4$. So the $6\times2$ matrix $(c_\ell(d+1),c_\ell(d+2))_{0\le\ell\le5}$, which has integer entries by Lemma~\ref{lem:fin_sixmode}(c) and defines $\mathcal K_d$ by \eqref{eq:fin_sixker}, has rank two. Choose indices $p_1<p_2$ for which the minor $\mu$ on the rows $p_1,p_2$ is nonzero. For each of the four remaining indices $q$ let $\lambda^{(q)}\in\mathbb Z^6$ be the vector supported on $\{p_1,p_2,q\}$ whose three coordinates there are those of the cross product of $(c_{p_1}(d+1),c_{p_2}(d+1),c_q(d+1))$ and $(c_{p_1}(d+2),c_{p_2}(d+2),c_q(d+2))$. It lies in $\mathcal K_d$, and its coordinate of index $q$ is $\mu\ne0$; so the four vectors $\lambda^{(q)}$ form a basis of $\mathcal K_d$. Each coordinate is a $2\times2$ minor, so by Lemma~\ref{lem:fin_sixmode}(c) it has absolute value at most $2\,(2\cdot8^{d+7})^2=8^{2d+15}$. Put
\[
R_q=4\,\rho_{\lambda^{(q)}} .
\]
By Lemma~\ref{lem:fin_sixmode}(a),(c) the four entries of $R_q$ are symmetric Laurent polynomials with integer coefficients, exponents in $[-d,d]$, $[-(d-1),d-1]$, $[-5,5]$, $[-d,d]$, and Laurent norm at most $3\cdot8^{2d+15}\max\{4U_d,8,Q_d\}=3\cdot8^{2d+15}Q_d$. By Lemma~\ref{lem:fin_laurent}(b) they are polynomials in $\mathbb Z[M]$ of degrees at most $d,d-1,5,d$ and monomial norm at most $K_d$.

\emph{The determinant.} Let $\Omega\in\mathbb Z[M]$ be the determinant of the matrix with rows $R_q$. By Lemma~\ref{lem:fin_sixmode}(d), $\Omega(5/4)\ne0$, so $\Omega\ne0$. The monomial norm is subadditive and submultiplicative, so $\|\Omega\|_M\le24K_d^4$. If $\Omega=\sum_{i\le n}a_iM^i$ with $a_n\ne0$ vanishes at an integer $m\ge1$, then $n\ge1$, $|a_n|\ge1$ because $a_n$ is a nonzero integer, and $m^n\le|a_n|m^n\le m^{n-1}\sum_{i<n}|a_i|$, that is, $m\le\|\Omega\|_M-|a_n|\le24K_d^4-1$. So
\begin{equation}\label{eq:fin_midroot}
\Omega(m)=0\ \Longrightarrow\ m<24K_d^4 .
\end{equation}

\emph{The values are small.} Fix $q$ and write $R_q=(u,v,w,\theta)$. On the circle $|y|=1/16$ we have $|M|<9$, hence $|u|,|\theta|\le K_d9^d$, $|v|\le K_d9^{d-1}$ and $|w|\le K_d9^5\le K_d9^d$; moreover $|g|<2$, and from \eqref{eq:fin_series}
\[
|B|\le\frac{16+\tfrac38+16^{-3}}{4(1-16^{-2})}<5,\qquad|G|\le\frac{1+\tfrac58+\tfrac1{256}+\tfrac6{4096}}{(1-16^{-2})\sqrt{1/2}}<3 .
\]
Thus $|f_{R_q}|\le5K_d9^d$ and $|k_{R_q}|\le5K_d9^d$ on this circle.  By Lemma~\ref{lem:fin_sixmode}(b) the functions $f_{R_q}/y^{d+3}$ and $k_{R_q}/y$ are holomorphic on $|y|<1/8$, and the maximum principle on $|y|\le1/16$ gives
\[
|f_{R_q}(y)|\le5K_d9^d(16|y|)^{d+3},\qquad|k_{R_q}(y)|\le5K_d9^d\cdot16|y|\qquad(|y|\le1/16).
\]
By \eqref{eq:fin_approx}, $0<x<1/m\le1/17$. Hence $H|f_{R_q}(x)|\le5\cdot16^3K_d144^d\,m^{T-d-3}$ and $|k_{R_q}(x)|\le80K_d9^d\,m^{-1}$. Since $m\ge1$, $|v(m)|\le K_dm^{d-1}$ and $|w(m)|\le K_dm^5$, so by \eqref{eq:fin_approx} and $d\ge5$
\[
|v(m)\eta|+|w(m)\zeta|\le\frac{K_dm^d}{2H}+\frac{6K_dm^6}{H}\le7K_d\,m^{d+1-T}.
\]
As $d+3/2\le T<d+5/2$, the three exponents $T-d-3$, $-1$, $d+1-T$ are at most $-1/2$, and \eqref{eq:fin_valueid} yields
\begin{equation}\label{eq:fin_midsmall}
|\Lambda_{R_q}(m;H,V,Z)|\le(20480+80+7)\,K_d144^d\,m^{-1/2}<21000\,K_d\,144^d\,m^{-1/2}.
\end{equation}

\emph{Conclusion of (i).} Suppose $m>24K_d^4$. Then $m^{1/2}>4K_d^2\ge21000K_d144^d$, because $K_d>3^d8^{2d}\cdot10^6>5250\cdot144^d$. By \eqref{eq:fin_midsmall} the four numbers $\Lambda_{R_q}(m;H,V,Z)$ have absolute value less than $1$. They are integers, since the entries of $R_q$ lie in $\mathbb Z[M]$ and $m,H,V,Z$ are integers; so they vanish. Thus the matrix with rows $R_q(m)$ annihilates the nonzero vector $(H,V,Z,1)$, and $\Omega(m)=0$. This contradicts \eqref{eq:fin_midroot}.

\emph{Proof of (ii).} If $13/2\le T<315/2$, then $5\le d\le155$, so $\Delta_d\ne0$ by Lemma~\ref{lem:fin_sixcert} and (i) gives $m\le24K_d^4\le24K_{155}^4$, as $K_d$ increases with $d$. By \eqref{eq:fin_sixsizes}, $U_{155}=50232\cdot8^{160}$ and $Q_{155}=2488\cdot50232\cdot8^{160}+10^6<1.25\cdot10^8\cdot8^{160}$, so
\[
K_{155}<1.25\cdot10^8\cdot3^{156}\cdot2^{1455}<10^{8.1+74.5+438.0}=10^{520.6},
\]
using $\log_{10}3<0.4772$ and $\log_{10}2<0.30103$. Hence $24K_{155}^4<10^{1.4+2082.4}<10^{2085}$.
\end{proof}

\subsection{Sparse rows} \label{subsec:sparse}

The bound of Lemma~\ref{lem:fin_middle} grows exponentially with the degree, so six modes cannot serve for all slopes up to $8300$. We now use the rows with eliminated second jet of Lemma~\ref{lem:fin_elim}, built from the modes $w_\ell$ with $I\le\ell\le N$. Their number, $7\kappa+8J+44$, depends only on the two parameters: $\kappa$ further coefficients of the first jet and $J-1$ coefficients of the remainder are made to vanish, whatever the degree $d$. This is the sense of the word sparse. The crux of the section is Lemma~\ref{lem:fin_sparsespan}: for every degree and every real $m\ge5$ the rows of the constraint space span $\mathbb R^4$ at $M=m$. Unlike in Subsection~\ref{subsec:six}, no determinant has to be computed for the independence. A computation remains for another purpose: to obtain a basis of the constraint space consisting of integer vectors of controlled size we need one fixed minor, the pivot matrix, to be invertible, and Lemma~\ref{lem:fin_sparsecert} verifies this for the $8145$ degrees in question, together with the inequalities between explicit integers of several thousand digits which the bound for the size of that basis requires. Two pairs of parameters are used, $(\kappa,J)=(11,3)$ for $T\le296$ and $(26,6)$ above.

\begin{definition}

Let $\kappa\ge1$ and $J\ge2$ be integers and put
\begin{equation}\label{eq:fin_spparam}
I=J+3,\qquad N=7\kappa+9J+46,\qquad q=\kappa+J-1 ;
\end{equation}
let $d\ge N$ be an integer. For an integer $1\le\ell\le d$ let $w_\ell$ be the mode of index $\ell$, $c_\ell(j)$ its coefficients and $A_\ell$ its truncation of degree $d$, and let
\begin{equation}\label{eq:fin_sprow}
R_\ell=R_{A_\ell},\qquad E_\ell=E_{A_\ell}
\end{equation}
be the Laurent series and the remainder which \eqref{eq:fin_elim} attaches to $A=A_\ell$. The \textbf{sparse quadruple of mode $\ell$} and degree $d$ is the quadruple with eliminated second jet built from $w_\ell$ and $A_\ell$,
\begin{equation}\label{eq:fin_spquad}
\rho_\ell=\rho_{w_\ell,A_\ell}=\big(D\,u_{A_\ell},\ D\,v_{A_\ell},\ D\,w_\ell,\ -\mathcal H(R_\ell)\big).
\end{equation}
For $\lambda=(\lambda_\ell)_{I\le\ell\le N}\in\mathbb R^{N-I+1}$ put
\begin{gather*}
\rho_\lambda=\sum_{\ell=I}^N\lambda_\ell\rho_\ell,\qquad w_\lambda=\sum_\ell\lambda_\ell w_\ell,\qquad A_\lambda=\sum_\ell\lambda_\ell A_\ell,\\
E_\lambda=\sum_\ell\lambda_\ell E_\ell,\qquad c_\lambda(j)=\sum_\ell\lambda_\ell c_\ell(j).
\end{gather*}
The \textbf{sparse constraint space} is
\begin{equation}\label{eq:fin_spker}
\mathcal K_{\kappa,J,d}=\big\{\lambda\in\mathbb R^{N-I+1}:\ c_\lambda(d+j)=0\ \ (1\le j\le\kappa),\quad[E_\lambda]_j=0\ \ (1\le j<J)\big\}.
\end{equation}
The \textbf{pivot matrix} $\Pi_{\kappa,J,d}$ is the $q\times q$ matrix whose columns are indexed by $\ell=I,\dots,I+q-1$, whose first $\kappa$ rows have the entries $c_\ell(d+j)$, $1\le j\le\kappa$, and whose last $J-1$ rows have the entries $2[E_\ell]_j$, $1\le j<J$.

\textbf{Size integers.} For a positive integer $n$ let $\operatorname{odd}(n)$ be its largest odd divisor. For an integer $d_*\ge N$ the \textbf{size integers} of $(\kappa,J,d_*)$ are the positive integers
\begin{equation}\label{eq:fin_spsizes}
\begin{gathered}
\mathcal I=\{I,\dots,I+q-1\}\cup\{N\},\qquad B_*=(d_*+\kappa+N)(2d_*+2\kappa),\\
\widehat K_\ell=\Big\lceil\frac{4^\ell B_*^{\,\kappa+\ell-1}}{\ell!\,\operatorname{odd}(\ell!)}\Big\rceil\ \ (1\le\ell\le N),\\
\Sigma_*=q!\,2^{\kappa}\,(648\cdot8^{J+2})^{J-1}\,8^{\sum_{\ell\in\mathcal I}\ell}\prod_{\ell\in\mathcal I}\widehat K_\ell,\\
C_F=2048(q+1)\Sigma_*8^{N+d_*+\kappa+1},\qquad C_E=6000(q+1)\Sigma_*8^{N+J+3},\\
A_*=2(q+1)(d_*+N+1)\Sigma_*8^{d_*+N},\qquad C_R=512A_*2^{d_*}+10240(q+1)\Sigma_*2^N ;
\end{gathered}
\end{equation}
here $\mathcal I$ is a set of indices, and $\widehat K_\ell$ is defined for every integer $1\le\ell\le N$.
\label{def:fin_sparse}
\end{definition}

\begin{lemma}

Let $\kappa\ge1$, $J\ge2$ and $d\ge N$ be integers.
\begin{enumerate}
\item[(a)] For $1\le\ell\le d$ the quadruple $\rho_\ell$ is a row, and the four entries of $4\rho_\ell$ lie in $\mathbb Z[M]$.
\item[(b)] For $1\le\ell\le d$ the jets of $\rho_\ell$ are
\begin{equation}\label{eq:fin_spjets}
f_{\rho_\ell}=D\,(A_\ell+g\,w_\ell)=D\sum_{j>d}c_\ell(j)\,y^j,\qquad k_{\rho_\ell}=\chi\,f_{\rho_\ell}+E_\ell ,
\end{equation}
and $E_\ell$ is a Laurent polynomial with only positive exponents and
\begin{equation}\label{eq:fin_spelim}
[E_\ell]_j=[L\,A_\ell]_j-[L\,A_\ell]_{-j}\qquad(j\ge1).
\end{equation}
\item[(c)] For $I\le\ell\le d$ and $1\le j<J$,
\begin{equation}\label{eq:fin_spcentral}
2[E_\ell]_j=-\sum_{a=-3}^{3}[2L]_a\,\big(g_{\ell+j-a}-g_{\ell-j-a}\big),
\end{equation}
which is an integer, and all indices of $g$ on the right are at least $1$.
\item[(d)] For $1\le\ell\le d$: $|c_\ell(j)|\le2\cdot8^{j+\ell}$ for $j\ge0$, $\|A_\ell\|\le2(d+\ell+1)\,8^{d+\ell}$, and $|[E_\ell]_j|\le648\cdot8^{\ell+j+3}$ for $j\ge1$.
\item[(e)] Let $m,H,V,Z$ satisfy the hypotheses of Lemma~\ref{lem:fin_approx}, and let $\lambda\in\mathcal K_{\kappa,J,d}$. Then
\begin{equation}\label{eq:fin_spvalue}
\begin{aligned}
\Lambda_{\rho_\lambda}(m;H,V,Z)={}&\big(H+\chi(x)\big)\,D(x)\sum_{j\ge d+\kappa+1}c_\lambda(j)\,x^j+\sum_{j\ge J}[E_\lambda]_j\,x^j\\
&+D(x)\,v_{A_\lambda}(x)\,\eta+D(x)\,w_\lambda(x)\,\zeta ,
\end{aligned}
\end{equation}
where $D(x)=4(m^2-1)(16m-65)$, the first series converges absolutely and the second sum is finite.
\end{enumerate}
\label{lem:fin_symbolic}
\end{lemma}

\begin{proof}
Let $1\le\ell\le d$, and recall from \eqref{eq:fin_sprow} and \eqref{eq:fin_spquad} that, in the notation \eqref{eq:fin_elim}, $R_\ell=R_{A_\ell}$, $E_\ell=E_{A_\ell}$ and $\rho_\ell=\rho_{w_\ell,A_\ell}$. The Laurent polynomials $w_\ell$ and $A_\ell$ have exponents in $[-\ell,\ell]$ and $[-\ell,d]$, hence in $[-d,d]$, and integer coefficients, because the $g_j$ are integers by Lemma~\ref{lem:fin_gcoef}(a). So Lemma~\ref{lem:fin_elim} applies with $n=d$.

\emph{Proof of (a).} This is Lemma~\ref{lem:fin_elim}(a).

\emph{Proof of (b).} By Lemma~\ref{lem:fin_elim}(b), $f_{\rho_\ell}=D(A_\ell+g\,w_\ell)$ and $k_{\rho_\ell}=\chi f_{\rho_\ell}+E_\ell$; and $A_\ell+g\,w_\ell=\sum_{j>d}c_\ell(j)y^j$ by \eqref{eq:fin_modetrunc}, because $g\,w_\ell$ has no exponent below $-\ell$. By Lemma~\ref{lem:fin_elim}(c), $E_\ell=LA_\ell-\mathcal H(LA_\ell)$ is a Laurent polynomial with only positive exponents, and its coefficients are given by \eqref{eq:fin_spelim}.

\emph{Proof of (c).} Let $I\le\ell\le d$ and $1\le j<J$. By Lemma~\ref{lem:fin_mult}(a), $[LA_\ell]_{\pm j}=\sum_{a=-3}^3[L]_a[A_\ell]_{\pm j-a}$, and the index $i=\pm j-a$ satisfies $|i|\le J+2<I\le\ell\le d$, so $[A_\ell]_i=-c_\ell(i)=-g_{i-\ell}-g_{i+\ell}=-g_{i+\ell}$, because $i-\ell<0$. Inserting this in \eqref{eq:fin_spelim} gives \eqref{eq:fin_spcentral}; the indices $\ell\pm j-a$ are at least $I-(J-1)-3=1$. The right-hand side is an integer, because the $[2L]_a$ and the $g_j$ are integers (Lemma~\ref{lem:fin_mult}(a), Lemma~\ref{lem:fin_gcoef}(a)).

\emph{Proof of (d).} By Lemma~\ref{lem:fin_gcoef}(b), $|c_\ell(j)|\le8^{j-\ell}+8^{j+\ell}\le2\cdot8^{j+\ell}$ for $j\ge0$ (with $g_i=0$ for $i<0$), and $|c_\ell(j)|=|g_{j+\ell}|\le8^{\ell}$ for $-\ell\le j<0$. Thus $|[A_\ell]_i|\le2\cdot8^{\ell+\max(i,0)}$ for all $i$, and $\|A_\ell\|\le(d+\ell+1)\cdot2\cdot8^{d+\ell}$. For $j\ge1$, using $\sum_a|[L]_a|=162$ from Lemma~\ref{lem:fin_mult}(a), we get $|[LA_\ell]_j|\le162\cdot2\cdot8^{\ell+j+3}$ and $|[LA_\ell]_{-j}|\le162\cdot2\cdot8^{\ell+2}$, and \eqref{eq:fin_spelim} gives the bound for $[E_\ell]_j$.

\emph{Proof of (e).} By (a) and linearity, $\rho_\lambda=(u,v,w,\theta)$ is a row, with $v=Dv_{A_\lambda}$ and $w=Dw_\lambda$. Since $(x+x^{-1})/2=m$, the values of these polynomials at $M=m$ are the values of the Laurent polynomials at $y=x$; in particular $D(x)=4(m^2-1)(16m-65)$, as in Lemma~\ref{lem:fin_mult}(c). By \eqref{eq:fin_valueid},
\[
\Lambda_{\rho_\lambda}(m;H,V,Z)=H\,f_{\rho_\lambda}(x)+k_{\rho_\lambda}(x)+v(m)\,\eta+w(m)\,\zeta .
\]
By linearity and \eqref{eq:fin_spjets}, $f_{\rho_\lambda}=D\sum_{j>d}c_\lambda(j)y^j$ and $k_{\rho_\lambda}=\chi f_{\rho_\lambda}+E_\lambda$ on $0<|y|<1/8$; the power series converges there because $g\,w_\lambda$ is holomorphic on $0<|y|<1/8$, and $0<x<1/8$ by \eqref{eq:fin_approx}. For $\lambda\in\mathcal K_{\kappa,J,d}$ the coefficients $c_\lambda(d+1),\dots,c_\lambda(d+\kappa)$ and $[E_\lambda]_1,\dots,[E_\lambda]_{J-1}$ vanish by \eqref{eq:fin_spker}, and $E_\lambda$ is a Laurent polynomial with only positive exponents by (b). This gives \eqref{eq:fin_spvalue}.
\end{proof}

\begin{lemma}

Let $\kappa\ge1$, $J\ge2$ and $d\ge N$ be integers and let $m\ge5$ be a real number. Then the $\kappa+J+3$ linear forms on $\mathbb R^{N-I+1}$
\begin{gather*}
\lambda\mapsto c_\lambda(d+j)\ \ (1\le j\le\kappa),\qquad\lambda\mapsto[E_\lambda]_j\ \ (1\le j<J),\\
\text{the four coordinates of }\lambda\mapsto\rho_\lambda(m)\in\mathbb R^4
\end{gather*}
are linearly independent; here $\rho_\lambda(m)$ is the vector of the values at $M=m$ of the four entries of $\rho_\lambda$. Consequently $\dim\mathcal K_{\kappa,J,d}=N-I+1-q$, and for every family $(\lambda^{(i)})_i$ spanning $\mathcal K_{\kappa,J,d}$ the vectors $\rho_{\lambda^{(i)}}(m)$ span $\mathbb R^4$.
\label{lem:fin_sparsespan}
\end{lemma}

\begin{proof}

The idea is to write the $\kappa+J+3$ forms as integrals, against explicit algebraic weights on $(0,\infty)$, of a polynomial which encodes $\lambda$. A vanishing linear combination of the forms then yields a piecewise algebraic function $\Theta$ which is orthogonal to all polynomials of degree at most $N-I-2$, and a count of its sign changes by Descartes' rule of signs shows that $\Theta=0$.

Let $x$ be the base point of $m$ and $\xi=1/x$. Since $m\ge5>65/16$, Lemma~\ref{lem:fin_mult}(c) gives $0<x<1/8$, hence $\xi>8$. As $(x+x^{-1})/2=m$, the value at $M=m$ of a polynomial in $M$ is the value at $y=x$ of the corresponding symmetric Laurent polynomial. Put $Q_0(s)=(s-x)(s-\xi)=s^2-2ms+1=(1-sx)(1-s\xi)$ and $n_0=N-I=7\kappa+8J+43$. To $\lambda$ associate $\mathcal W(t)=\sum_\ell\lambda_\ell t^\ell=t^Ip(t)$; then $p$ ranges over all real polynomials of degree at most $n_0$, and $w_\lambda=\mathcal W(y)+\mathcal W(1/y)$.

\emph{Step 1: replacing the four evaluations.} By linearity and \eqref{eq:fin_spquad}, $\rho_\lambda$ is the quadruple $\rho_{w_\lambda,A_\lambda}$ of \eqref{eq:fin_elim}, where $w_\lambda$ and $A_\lambda$ have exponents in $[-d,d]$. Hence, by Lemma~\ref{lem:fin_elim}(d), the four coordinates of $\rho_\lambda(m)$ are the image of
\[
\big(A_\lambda(x),\ A_\lambda(\xi),\ w_\lambda(x),\ \mathcal H(LA_\lambda)(x)\big)
\]
under an invertible linear map of $\mathbb R^4$ that does not depend on $\lambda$. It therefore suffices to prove: if real numbers $a_1,\dots,a_\kappa$, $e_1,\dots,e_{J-1}$, $\alpha,\beta,\gamma,\delta$ satisfy
\begin{equation}\label{eq:fin_sprel}
\sum_{j=1}^{\kappa}a_jc_\lambda(d+j)+\sum_{j=1}^{J-1}e_j[E_\lambda]_j+\alpha A_\lambda(x)+\beta A_\lambda(\xi)+\gamma w_\lambda(x)+\delta\,\mathcal H(LA_\lambda)(x)=0\qquad\text{for all }\lambda,
\end{equation}
then all these numbers vanish.

\emph{Step 2: integral formulas.} Let $\varpi(s)=(4\pi)^{-1}\sqrt{(8-s)/s}$ for $0<s<8$ and $\varpi(s)=0$ otherwise. Thus $\varpi(s)\,ds$ is the measure $d\mu(s)$ of \eqref{eq:fin_measure}, and the moment identity \eqref{eq:fin_rodgmom} of Lemma~\ref{lem:fin_gcoef}(c) reads $g_k=-4\int_0^8s^{k-1}\varpi(s)\,ds$ for $k\ge1$.

(i) For $k>d$ and $I\le\ell\le N$ both indices $k\pm\ell$ are at least $1$, so by \eqref{eq:fin_rodgmom}
\[
c_\lambda(k)=-4\int_0^8s^{k-1}\big(\mathcal W(s)+\mathcal W(1/s)\big)\varpi(s)\,ds .
\]
(ii) By Lemma~\ref{lem:fin_mult}(a), $L$ is a Laurent polynomial with exponents in $[-3,3]$, so $L(1/s)=\sum_{a=-3}^{3}[L]_as^{-a}$. For $1\le j<J$, the formula \eqref{eq:fin_spcentral} of Lemma~\ref{lem:fin_symbolic}(c) and \eqref{eq:fin_rodgmom} give
\[
[E_\lambda]_j=4\int_0^8L(1/s)\,\big(s^{j-1}-s^{-j-1}\big)\,\mathcal W(s)\,\varpi(s)\,ds .
\]
The integrand is $\varpi$ times a polynomial, because $L(1/s)\,(s^{j-1}-s^{-j-1})$ has no exponent below $-J-3$ and $\mathcal W(s)$ is divisible by $s^{I}=s^{J+3}$.

In (iii), (iv) and in Step 3 we consider only those $\lambda$ for which $p$ is divisible by $Q_0$. Then $\mathcal W(x)=\mathcal W(\xi)=0$, so $w_\lambda(x)=0$.

(iii) The polynomial $\mathcal W$ has exponents in $[I,N]\subseteq[I,d]$ with $I\ge5$, it vanishes at $x$ and $\xi$, and $A_\lambda=-\sum_{j=-d}^{d}[g\,w_\lambda]_j\,y^j$ by \eqref{eq:fin_modetrunc}, because $[g\,w_\ell]_j=0$ for $j<-\ell$. So Lemma~\ref{lem:fin_cauchy} applies with $W=\mathcal W$ and $n=d$. With the polynomial $n_\lambda(s)=s^d(\mathcal W(s)+\mathcal W(1/s))$, \eqref{eq:fin_cauchya} reads
\[
A_\lambda(\tau)=-4\tau^{d+1}\int_0^8\frac{n_\lambda(s)}{1-s\tau}\,\varpi(s)\,ds\qquad(\tau\in\{x,\xi\}),
\]
where $n_\lambda(s)/(1-s\tau)$ is a polynomial.

(iv) By \eqref{eq:fin_cauchyh} of the same lemma,
\[
\mathcal H(LA_\lambda)(x)=4\int_0^8L(1/s)\,\frac{s^2-1}{s\,Q_0(s)}\,\mathcal W(s)\,\varpi(s)\,ds ,
\]
where the integrand is $\varpi$ times a polynomial.

\emph{Step 3: an orthogonality relation and a count of sign changes.} Let $p=Q_0p_1$ with $\deg p_1\le n_0-2$, and put
\[
\mathcal F(s)=\sum_{j=1}^{\kappa}a_js^{j-1}+\frac{\alpha x^{d+1}}{1-sx}+\frac{\beta\xi^{d+1}}{1-s\xi},\qquad
K(s)=\sum_{j=1}^{J-1}e_j\big(s^{j-1}-s^{-j-1}\big)+\delta\,\frac{s^2-1}{sQ_0(s)} .
\]
By Step 2 and $w_\lambda(x)=0$, relation \eqref{eq:fin_sprel} divided by $-4$ reads
\[
\int_0^8s^d\mathcal F(s)\big(\mathcal W(s)+\mathcal W(1/s)\big)\varpi(s)\,ds-\int_0^8L(1/s)K(s)\mathcal W(s)\varpi(s)\,ds=0 .
\]
Define the polynomials
\[
P_A=Q_0\mathcal F,\qquad P_A^\vee(s)=s^{\kappa+1}P_A(1/s),\qquad P_B(s)=-\,s^3L(1/s)\cdot s^{J}Q_0(s)K(s),
\]
of degrees at most $\kappa+1$, $\kappa+1$ and $b=2J+6$. Insert $\mathcal W(s)=s^IQ_0(s)p_1(s)$ with $I=J+3$. The function $\mathcal F$ has a pole at $s=x\in(0,8)$, but after the insertion $s^d\mathcal F(s)\mathcal W(s)=s^{d+I}P_A(s)p_1(s)$ and $s^d\mathcal F(s)\mathcal W(1/s)=s^{d-I-2}P_A(s)p_1(1/s)$ are polynomials, the second because $\deg p_1\le n_0-2=N-I-2$ and $d\ge N$; so the first integral splits into the two corresponding parts. In the part with $\mathcal W(1/s)$ substitute $s\mapsto1/s$, using $Q_0(s)=s^2Q_0(1/s)$. With $\widetilde\varpi(s)=s^{-2}\varpi(1/s)=(4\pi)^{-1}s^{-2}\sqrt{8s-1}$ for $s>1/8$ and $\widetilde\varpi(s)=0$ otherwise, the relation becomes
\begin{equation}\label{eq:fin_sporth}
\int_0^\infty p_1(s)\,\Theta(s)\,ds=0,\qquad
\Theta(s)=\varpi(s)\big(s^{d+I}P_A(s)+P_B(s)\big)+\widetilde\varpi(s)\,s^{I+1-d-\kappa}P_A^\vee(s),
\end{equation}
for every polynomial $p_1$ of degree at most $n_0-2$. The integral converges absolutely: near $0$ because $\varpi(s)=O(s^{-1/2})$, and near $\infty$ because the integrand is $O(s^{(n_0-2)+(I+1-d-\kappa)+(\kappa+1)-3/2})=O(s^{N-d-3/2})$ and $d\ge N$.

The function $\Theta$ is continuous on $(0,\infty)$, since $\varpi(8)=0=\widetilde\varpi(1/8)$. Put $P_{AB}=s^{d+I}P_A+P_B$ and
\[
\Psi(s)=(8-s)\,s^{2(d+\kappa-I)+1}P_{AB}(s)^2-(8s-1)\,P_A^\vee(s)^2 .
\]
On $(0,1/8]$, $\Theta=\varpi P_{AB}$; on $[8,\infty)$, $\Theta=\widetilde\varpi s^{I+1-d-\kappa}P_A^\vee$; and on $(1/8,8)$ every zero of $\Theta$ is a zero of $\Psi$, as one sees by squaring $\varpi P_{AB}=-\widetilde\varpi s^{I+1-d-\kappa}P_A^\vee$ and using $\varpi^2=(16\pi^2)^{-1}(8-s)/s$, $\widetilde\varpi^2=(16\pi^2)^{-1}s^{-4}(8s-1)$. By Descartes' rule of signs a nonzero real polynomial with at most $n$ monomials has at most $n-1$ positive zeros. The numbers of monomials are at most $(\kappa+2)+(b+1)$ for $P_{AB}$, $\kappa+2$ for $P_A^\vee$, and, for $\Psi$,
\[
(2\kappa+4)+(\kappa+b+3)+(2b+2)+(2\kappa+4)=5\kappa+3b+13,
\]
from $(8-s)P_A^2$, $(8-s)P_AP_B$, $(8-s)P_B^2$ and $(8s-1)(P_A^\vee)^2$ (each product with a shift of exponents). If $\Psi=0$ identically, then $P_A^\vee=0$ and $P_{AB}=0$: otherwise $(8s-1)(8-s)s$ would be the square of the rational function $(8-s)s^{d+\kappa-I+1}P_{AB}/P_A^\vee$, which is impossible because it has a simple zero at $s=8$.

Suppose that $\Theta$ is not identically zero. Let $\mathcal Z$ consist of the points $1/8$ and $8$ and of the zeros of $\Theta$ in those of the three intervals $(0,1/8)$, $(1/8,8)$, $(8,\infty)$ on which $\Theta$ is not identically zero. On such an interval the corresponding polynomial $P_{AB}$, $\Psi$ or $P_A^\vee$ is nonzero (if $\Psi=0$ then $P_{AB}=P_A^\vee=0$ and $\Theta=0$ everywhere), so
\[
\#\mathcal Z\le(\kappa+b+2)+(5\kappa+3b+12)+(\kappa+1)+2=7\kappa+8J+41=n_0-2 .
\]
On each component of $(0,\infty)\setminus\mathcal Z$ the function $\Theta$ is identically zero or has no zero, hence has a constant sign. List the components on which $\Theta\ne0$ in increasing order, and for each consecutive pair with opposite signs choose one point of $\mathcal Z$ between them. If $p_1$ is the product of the factors $s-s_i$ over the chosen points $s_i$, with a suitable sign, then $\deg p_1\le n_0-2$, $p_1\Theta\ge0$ on $(0,\infty)$ and $p_1\Theta>0$ on a nonempty open set. This contradicts \eqref{eq:fin_sporth}. Hence $\Theta=0$ identically.

\emph{Step 4: all coefficients vanish.} On $(8,\infty)$, $\Theta=0$ gives $P_A^\vee=0$, so $P_A=0$ and $\mathcal F=0$. The partial fractions of $\mathcal F$ have the distinct poles $s=\xi$ and $s=x$, so $\alpha=\beta=0$ and then $a_1=\dots=a_\kappa=0$. On $(0,1/8)$, $\Theta=0$ now gives $P_B=0$; as $s^3L(1/s)$ is a nonzero polynomial, $Q_0K=0$, that is,
\[
\sum_{j=1}^{J-1}e_j\big(s^{j-1}-s^{-j-1}\big)=-\delta\,\frac{s^2-1}{sQ_0(s)} .
\]
The left side is a Laurent polynomial, while the right side has poles at $x$ and $\xi$ unless $\delta=0$ (note $x^2\ne1$). So $\delta=0$, and since the exponents $-j-1$, $1\le j<J$, are negative and distinct, all $e_j$ vanish. With all other coefficients zero, relation \eqref{eq:fin_sprel} reads $\gamma w_\lambda(x)=0$ for all $\lambda$, now without restriction on $p$; for $p=1$ we have $w_\lambda(x)=x^I+\xi^I\ne0$, so $\gamma=0$.

\emph{Consequences.} The $q=\kappa+J-1$ forms defining $\mathcal K_{\kappa,J,d}$ are independent, so $\dim\mathcal K_{\kappa,J,d}=N-I+1-q$. If a linear form $\psi$ on $\mathbb R^4$ vanishes on $\rho_\lambda(m)$ for all $\lambda\in\mathcal K_{\kappa,J,d}$, then $\lambda\mapsto\psi(\rho_\lambda(m))$ is a linear combination of the $q$ defining forms, and independence gives $\psi=0$. Hence the vectors $\rho_\lambda(m)$, $\lambda\in\mathcal K_{\kappa,J,d}$, span $\mathbb R^4$, and it suffices to let $\lambda$ run over a spanning family.
\end{proof}

\begin{lemma}

\begin{enumerate}
\item[(a)] $\det\Pi_{11,3,d}\ne0$ for every integer $151\le d\le290$, and $\det\Pi_{26,6,d}\ne0$ for every integer $283\le d\le8287$.
\item[(b)] For $(\kappa,J,d_*)=(11,3,290)$ and for $(\kappa,J,d_*)=(26,6,8287)$ the size integers $C_F,C_E,C_R$ of $(\kappa,J,d_*)$ in \eqref{eq:fin_spsizes} satisfy, with $m_0=10^{2440}$,
\[
\big(2(C_F+C_R)\big)^2<m_0^{\,\kappa-6}\qquad\text{and}\qquad2C_E<m_0^{\,J}.
\]
Moreover $10^{2440}<2^{8300}$.
\end{enumerate}
\label{lem:fin_sparsecert}
\end{lemma}

\begin{proof}
Both parts are finite exact computations, carried out by computer (Computation C3 of the appendix); what is computed is the following.

\emph{Part (a).} For $(\kappa,J)=(11,3)$ and $(26,6)$ we have $(I,N,q)=(6,150,13)$ and $(9,282,31)$ by \eqref{eq:fin_spparam}, so $d\ge N+1$ in both ranges. By \eqref{eq:fin_modes}, Lemma~\ref{lem:fin_gcoef}(a) and Lemma~\ref{lem:fin_symbolic}(c) the entries of $\Pi_{\kappa,J,d}$ are the integers $g_{d+j-\ell}+g_{d+j+\ell}$ ($1\le j\le\kappa$) and $-\sum_{a=-3}^3[2L]_a(g_{\ell+j-a}-g_{\ell-j-a})$ ($1\le j<J$), for $I\le\ell\le I+q-1$, where $g_i=0$ for $i<0$ and $[2L]_a$ are the coefficients listed in Lemma~\ref{lem:fin_mult}(a). Let $p=10^9+7$, a prime. The residues of $g_i$ modulo $p$ are computed from $g_0=1$ and the recurrence $i\,g_i=4(2i-3)g_{i-1}$ of Lemma~\ref{lem:fin_gcoef}(b) for $1\le i\le8361$; every such $i$ is invertible modulo $p$. For each $d$ in the two ranges the determinant of the reduced matrix is computed by Gaussian elimination over $\mathbb F_p$. All $140+8005$ residues are nonzero; hence the integer determinants are nonzero. For the record: the first four residues are $995817143,36473320,433531795,882528770$ ($(\kappa,J)=(11,3)$, $d=151,\dots,154$) and $111566861,490667115,376049623,768135402$ ($(\kappa,J)=(26,6)$, $d=283,\dots,286$), and the products of all residues of the two ranges are $533082769$ and $903472906$ modulo $p$.

\emph{Part (b).} The size integers are computed exactly from their definition and the three inequalities are checked as comparisons of integers. For the record: the numbers of decimal digits of $\Sigma_*,C_F,C_E,A_*,C_R$ are $2236,2649,2382,2638,2728$ for $(11,3,290)$, to be compared with $m_0^{5/2}=10^{6100}$ and $m_0^3=10^{7320}$; and $14148,21916,14416,21892,24390$ for $(26,6,8287)$, to be compared with $m_0^{10}=10^{24400}$ and $m_0^6=10^{14640}$.

\end{proof}

\begin{lemma}

Let $m\ge5$, $H\ge1$, $V$ and $Z\ge0$ be integers with $V<mH$ which satisfy \eqref{eq:fin_hvconic} and \eqref{eq:fin_hvsquare}, and let $T=\log H/\log m$ be the slope. If
\[
\frac{13}2\le T\le8300,
\]
then $m<10^{2440}$; in particular $m<2^{8300}$.
\label{lem:fin_sparsecap}
\end{lemma}

\begin{proof}

If $T<315/2$, then $m<10^{2085}$ by Lemma~\ref{lem:fin_middle}(ii). For the remaining slopes the argument has the structure of the proof of Lemma~\ref{lem:fin_middle}(i), with sparse rows in place of the six-mode rows: integral rows which span a constraint space take integer values of absolute value less than $1$ at $(m;H,V,Z)$, and by Lemma~\ref{lem:fin_sparsespan} these values cannot all vanish.

Let $313/2\le T\le8300$ and suppose that $m\ge m_0=10^{2440}$. Then $m\ge17$ and $H=m^T\ge11$, so Lemma~\ref{lem:fin_approx} applies; let $x$ be the base point of $m$, $\xi=1/x$, and $\eta,\zeta$ the approximation errors of $(m,H,V,Z)$. Put
\[
(\kappa,J,d_*)=\begin{cases}(11,3,290)&\text{if }T\le296,\\(26,6,8287)&\text{if }T>296,\end{cases}\qquad d=\lfloor T-\kappa/2\rfloor,\qquad\delta=\frac{\kappa}2-3 .
\]
Then $N=150$, respectively $N=282$, and
\begin{equation}\label{eq:fin_spwindow}
N+1\le d\le d_*,\qquad T-d-3\ge\delta,\qquad d+\kappa-2-T>\delta .
\end{equation}

\emph{Step 1: integral vectors spanning the constraint space.} Let $\mathcal M$ be the $q\times(N-I+1)$ integer matrix with columns indexed by $\ell=I,\dots,N$, whose first $\kappa$ rows have the entries $c_\ell(k)$, $k=d+1,\dots,d+\kappa$, and whose last $J-1$ rows have the entries $2[E_\ell]_j$, $1\le j<J$ (integers by Lemma~\ref{lem:fin_gcoef}(a) and Lemma~\ref{lem:fin_symbolic}(c)). Its real kernel is $\mathcal K_{\kappa,J,d}$, and its columns $\ell\in\mathcal P=\{I,\dots,I+q-1\}$ form $\Pi_{\kappa,J,d}$, which is invertible by Lemma~\ref{lem:fin_sparsecert}(a) and \eqref{eq:fin_spwindow}. For $I\le\ell\le N$ put
\[
P^{\rm odd}_\ell=\prod_{a=d-\ell+1}^{d+\kappa-1}(2a-1),\qquad P^{\rm int}_\ell=\prod_{a=d+2}^{d+\kappa+\ell}a,\qquad K_\ell=\frac{4^\ell\,P^{\rm odd}_\ell\,P^{\rm int}_\ell}{\ell!\,\operatorname{odd}(\ell!)} ,
\]
and let $\mathcal M'$ be obtained from $\mathcal M$ by dividing the row of each $k$ by $g_k$, which is nonzero by Lemma~\ref{lem:fin_gcoef}(a), and multiplying the column of each $\ell$ by $K_\ell$. We use three divisibility facts: a product of $n\ge\ell$ consecutive integers is divisible by $\ell!$; a product of $n\ge\ell$ consecutive odd integers is divisible by $\operatorname{odd}(\ell!)$ (for an odd prime power $p^e$, at least $\lfloor\ell/p^e\rfloor$ of them are multiples of $p^e$); and $4^\ell$ is divisible by the power of $2$ in $\ell!$. Both products defining $K_\ell$ have $\kappa+\ell-1\ge\ell$ factors, so $K_\ell$ is a positive integer. By the recurrence of Lemma~\ref{lem:fin_gcoef}(b), for $d+1\le k\le d+\kappa$,
\[
\frac{g_{k+\ell}}{g_k}=\frac{4^\ell\prod_{j=1}^\ell(2k+2j-3)}{\prod_{j=1}^\ell(k+j)},\qquad
\frac{g_{k-\ell}}{g_k}=\frac{\prod_{j=1}^\ell(k-j+1)}{4^\ell\prod_{j=1}^\ell(2(k-j)-1)} ,
\]
and therefore
\begin{gather*}
K_\ell\frac{g_{k+\ell}}{g_k}=\frac{P^{\rm int}_\ell}{\prod_j(k+j)}\cdot\frac{4^\ell\prod_j(2k+2j-3)}{\ell!}\cdot\frac{4^\ell P^{\rm odd}_\ell}{\operatorname{odd}(\ell!)},\\
K_\ell\frac{g_{k-\ell}}{g_k}=\frac{P^{\rm odd}_\ell}{\prod_j(2(k-j)-1)}\cdot\frac{\prod_j(k-j+1)}{\ell!}\cdot\frac{P^{\rm int}_\ell}{\operatorname{odd}(\ell!)} .
\end{gather*}
All six factors are integers: the numbers $k+j$ are distinct factors of $P^{\rm int}_\ell$, the numbers $2(k-j)-1$ are distinct factors of $P^{\rm odd}_\ell$ (as $d+1-\ell\le k-j\le d+\kappa-1$), and the rest follows from the three facts. Hence $\mathcal M'$ has integer entries. Moreover each factor $4(2i-3)/i$ of $g_{k+\ell}/g_k$ lies in $(0,8)$ and each factor $i/(4(2i-3))$ of $g_{k-\ell}/g_k$ lies in $(0,1]$ (here $i\ge2$), so $|c_\ell(k)/g_k|\le2\cdot8^\ell$; and by \eqref{eq:fin_spcentral}, Lemma~\ref{lem:fin_mult}(a) and Lemma~\ref{lem:fin_gcoef}(b), $|2[E_\ell]_j|\le324\,(8^{\ell+j+3}+8^{\ell-j+3})\le648\cdot8^{\ell+J+2}$ for $1\le j<J$. Thus
\begin{equation}\label{eq:fin_spentries}
|\mathcal M'_{k,\ell}|\le2\cdot8^\ell K_\ell\ \ (\text{rows }k),\qquad|\mathcal M'_{j,\ell}|\le648\cdot8^{J+2}\cdot8^\ell K_\ell\ \ (\text{rows }j).
\end{equation}

For each $\ell'$ with $I+q\le\ell'\le N$ let $\mathcal S=\mathcal P\cup\{\ell'\}$, let $\mu_\ell$ ($\ell\in\mathcal S$) be the signed maximal minors of the $q\times(q+1)$ matrix formed by the columns $\mathcal S$ of $\mathcal M'$ (the minor omitting the column $\ell$, with alternating signs), and put
\[
\lambda^{(\ell')}_\ell=K_\ell\,\mu_\ell\ \ (\ell\in\mathcal S),\qquad\lambda^{(\ell')}_\ell=0\ \ (\ell\notin\mathcal S).
\]
By Cramer's rule $\mathcal M'\mu=0$, hence $\mathcal M\lambda^{(\ell')}=0$: the vector $\lambda^{(\ell')}$ is an integer vector of $\mathcal K_{\kappa,J,d}$. Its coordinate of index $\ell'$ is $\pm K_{\ell'}\det\Pi_{\kappa,J,d}\prod_{\ell\in\mathcal P}K_\ell\prod_kg_k^{-1}\ne0$, while the other vectors $\lambda^{(\ell'')}$ vanish there. So the $N-I+1-q$ vectors $\lambda^{(\ell')}$ are linearly independent, and by the dimension formula of Lemma~\ref{lem:fin_sparsespan} they form a basis of $\mathcal K_{\kappa,J,d}$.

\emph{Step 2: the size of these vectors.} Each $P^{\rm odd}_\ell P^{\rm int}_\ell$ is a product of $\kappa+\ell-1$ numbers $(2a-1)a'$ with $2a-1<2d+2\kappa$ and $a'\le d+\kappa+N$, so by \eqref{eq:fin_spwindow} $K_\ell\le\widehat K_\ell$. The numbers $8^\ell\widehat K_\ell$ are nondecreasing for $\ell\le N$, because the quotient of consecutive values of $4^\ell B_*^{\kappa+\ell-1}/(\ell!\operatorname{odd}(\ell!))$ is $4B_*/((\ell+1)\operatorname{odd}(\ell+1))\ge4B_*/N^2>1$. Expanding the minors by the Leibniz formula and using \eqref{eq:fin_spentries}, for $\ell\in\mathcal S$,
\[
|\lambda^{(\ell')}_\ell|\le K_\ell\cdot q!\,2^{\kappa}(648\cdot8^{J+2})^{J-1}\prod_{\ell''\in\mathcal S\setminus\{\ell\}}8^{\ell''}K_{\ell''}
\le q!\,2^{\kappa}(648\cdot8^{J+2})^{J-1}\prod_{\ell''\in\mathcal I}8^{\ell''}\widehat K_{\ell''}=\Sigma_* .
\]
So every $\lambda=\lambda^{(\ell')}$ has at most $q+1$ nonzero coordinates, each of absolute value at most $\Sigma_*$.

\emph{Step 3: the values are small.} Fix $\lambda=\lambda^{(\ell')}$ and let $\rho=4\rho_\lambda$. By Lemma~\ref{lem:fin_symbolic}(a), $\rho\in\mathbb Z[M]^4$, so $\Lambda_\rho(m;H,V,Z)$ is an integer. By the value identity \eqref{eq:fin_spvalue} of Lemma~\ref{lem:fin_symbolic}(e) for $\lambda\in\mathcal K_{\kappa,J,d}$,
\begin{equation}\label{eq:fin_spthree}
\begin{aligned}
|\Lambda_\rho(m;H,V,Z)|\le{}&4|D(x)|\big(H+|\chi(x)|\big)\sum_{j\ge d+\kappa+1}|c_\lambda(j)|x^j+4\sum_{j\ge J}|[E_\lambda]_j|x^j\\
&+4|D(x)|\big(|v_{A_\lambda}(x)||\eta|+|w_\lambda(x)||\zeta|\big).
\end{aligned}
\end{equation}
We use from \eqref{eq:fin_approx}: $0<x<1/m$, $8x<1/2$, $|\chi(x)|<4/3\le H$, $|\eta|\le m/(2H)$, $|\zeta|\le6m/H$; also $0<D(x)=4(m^2-1)(16m-65)<64m^3$ by Lemma~\ref{lem:fin_mult}(c), and $\xi<2m$, $\xi-x=2\sqrt{m^2-1}>m$ by \eqref{eq:fin_base}.

We bound the three terms on the right of \eqref{eq:fin_spthree} in turn. For the first term, by Lemma~\ref{lem:fin_symbolic}(d), $|c_\lambda(j)|\le2(q+1)\Sigma_*8^{N+j}$, so the sum is at most
\[
2(q+1)\Sigma_*8^N\cdot2(8x)^{d+\kappa+1}\le4(q+1)\Sigma_*8^{N+d+\kappa+1}m^{-d-\kappa-1},
\]
and the first term is at most
\[
4\cdot64m^3\cdot2H\cdot4(q+1)\Sigma_*8^{N+d+\kappa+1}m^{-d-\kappa-1}\le C_F\,m^{-(d+\kappa-2-T)} .
\]
For the second term, by Lemma~\ref{lem:fin_symbolic}(d), $|[E_\lambda]_j|\le648(q+1)\Sigma_*8^{N+j+3}$, so the second term is at most $4\cdot648(q+1)\Sigma_*8^{N+3}\cdot2(8x)^J\le C_E\,m^{-J}$.

For the third term, by Lemma~\ref{lem:fin_symbolic}(d), $\|A_\lambda\|\le(q+1)\Sigma_*\cdot2(d+N+1)8^{d+N}\le A_*$. The Laurent polynomial $A_\lambda$ has exponents in $[-N,d]$ and $N\le d$, so $|A_\lambda(x)|\le\|A_\lambda\|\xi^N$ and $|A_\lambda(\xi)|\le\|A_\lambda\|\xi^d$; by \eqref{eq:fin_skew}, $|v_{A_\lambda}(x)|=|A_\lambda(x)-A_\lambda(\xi)|/(\xi-x)\le2A_*(2m)^d/m$. Also $|w_\lambda(x)|\le(q+1)\Sigma_*(x^N+\xi^N)\le2(q+1)\Sigma_*(2m)^N$, and $N+1\le d$. Hence the third term is at most
\begin{align*}
4\cdot64m^3\Big(\frac{2A_*(2m)^d}{m}\cdot\frac m{2H}+2(q+1)\Sigma_*(2m)^N\cdot\frac{6m}H\Big)&\le\big(256A_*2^{d}+3072(q+1)\Sigma_*2^N\big)\frac{m^{d+3}}H\\
&\le C_R\,m^{-(T-d-3)} .
\end{align*}
By \eqref{eq:fin_spwindow}, $m\ge m_0$ and Lemma~\ref{lem:fin_sparsecert}(b),
\[
|\Lambda_\rho(m;H,V,Z)|\le(C_F+C_R)\,m_0^{-\delta}+C_E\,m_0^{-J}<\tfrac12+\tfrac12 .
\]
Being an integer, $\Lambda_\rho(m;H,V,Z)$ vanishes.

\emph{Conclusion.} Thus $(H,V,Z,1)$ is orthogonal to $\rho_{\lambda}(m)$ for every $\lambda=\lambda^{(\ell')}$. These $\lambda$ form a basis of $\mathcal K_{\kappa,J,d}$ by Step 1, and $d\ge N$, so by Lemma~\ref{lem:fin_sparsespan} the vectors $\rho_\lambda(m)$ span $\mathbb R^4$. This contradicts $(H,V,Z,1)\ne0$. Hence $m<10^{2440}$, and $10^{2440}<2^{8300}$ by Lemma~\ref{lem:fin_sparsecert}(b).
\end{proof}

\section{The tall range} \label{sec:tall}

For slopes beyond $8300$ the number of conditions on a row has to grow in proportion to the slope, and linear algebra with control of the size of a basis is replaced by explicit formulas. The starting point is Lemma~\ref{lem:fin_gcoef}(c): for $w=W(y)+W(1/y)$ with a polynomial $W$, a coefficient of $g\,w$ of large index is an integral of a monomial times $W(z)+W(1/z)$ against $\mu$, so that the vanishing of a block of coefficients is the orthogonality of $W$, or of its reversal, to a block of monomials. Polynomials orthogonal to a block of monomials are produced by Rodrigues' formula. The operator $\mathcal R_{\alpha,\nu}$ of the definition below, which we call a divided Jacobi operator, is the operator of Rodrigues' formula for the Jacobi weight $z^{\alpha-1/2}(8-z)^{1/2}$ on $(0,8)$, with $\Delta(z)=(8-z)(8z-1)$ in place of $8-z$; the additional factor makes the construction compatible with the substitution $z\mapsto1/z$, which exchanges $W$ and its reversal. It maps every polynomial to one that is orthogonal to $z^\alpha,\dots,z^{\alpha+\nu-1}$ (Lemma~\ref{lem:fin_rodop}). A composition of three such operators, one for each block of conditions, applied to an arbitrary polynomial $P$, the seed, gives the auxiliary row $\rho_P$; Lemma~\ref{lem:fin_rodop} and Lemma~\ref{lem:fin_rodjets} control its integrality, its size and its jets. The definition comes first; it points forward to these two lemmas for the facts that the operators map polynomials to polynomials and that the auxiliary rows are rows.

\begin{definition}

\textbf{Pairing and operators.} Let $z$ be a real variable, and let $\phi$ and $\mu$ be the weight and the measure of \eqref{eq:fin_measure}. Put
\begin{equation}\label{eq:fin_rodweight}
\Delta(z)=(8-z)(8z-1),\qquad\langle P,Q\rangle=\int_0^8PQ\,d\mu\quad(P,Q\in\mathbb R[z]).
\end{equation} For $Q=\sum_iQ_iz^i\in\mathbb R[z]$ let $\|Q\|=\sum_i|Q_i|$. For integers $\alpha,\nu\ge0$ the \textbf{divided Jacobi operator} of order $\nu$ is
\begin{equation}\label{eq:fin_rodop}
\mathcal R_{\alpha,\nu}Q=\frac1{\nu!\,\phi(z)\,z^{\alpha}}\,\frac{d^{\nu}}{dz^{\nu}}\Big(\phi(z)\,z^{\alpha+\nu}\Delta(z)^{\nu}Q(z)\Big)\qquad(Q\in\mathbb R[z]),
\end{equation}
a function on $(0,8)$; that it is a polynomial in $z$, of degree at most $\deg Q+2\nu$, is Lemma~\ref{lem:fin_rodop}(a). For an integer $\beta\ge0$ and a Laurent polynomial $Q$ in $z$ put $\operatorname{rv}_\beta Q(z)=z^\beta Q(1/z)$. The \textbf{reversed divided Jacobi operator} of order $\nu$ with ceiling $\beta\ge2\nu$ is $\operatorname{rv}_\beta\mathcal R_{\alpha,\nu}\operatorname{rv}_{\beta-2\nu}$, defined on polynomials of degree at most $\beta-2\nu$.

A differential operator $\mathcal T=\sum_{j=0}^Nc_j(z)\,d^j/dz^j$ with $c_j\in\mathbb R[z]$ is \textbf{of type} $N$ if
\begin{equation}\label{eq:fin_rodtype}
\begin{gathered}
\deg c_j\le j+2N,\qquad z^j\Delta(z)^j\ \text{divides}\ c_j\quad(0\le j\le N),\\
c_N=\kappa_{\mathcal T}\,z^N\Delta(z)^N\ \text{with a constant}\ \kappa_{\mathcal T}\ne0 .
\end{gathered}
\end{equation}
Its \textbf{formal adjoint} acts on smooth functions by $\mathcal T^*\Psi=\sum_{j=0}^N(-1)^j(c_j\Psi)^{(j)}$.

\textbf{Parameter sets.} A \textbf{parameter set} is a quadruple of integers $(e,I,d,U)$ with $e\ge0$, $I\ge e+6$ and $U\ge d+3$. It determines
\begin{equation}\label{eq:fin_rodpar}
\begin{gathered}
h=d-I,\quad\kappa=U-d-2,\quad\nu_3=2e+7,\quad\nu_2=\kappa+2\nu_3,\quad\nu_1=\kappa+2\nu_2+2\nu_3,\\
S=\nu_1+\nu_2+\nu_3=4\kappa+9\nu_3,\quad h_1=h-2\nu_2-2\nu_3,
\end{gathered}
\end{equation}
and it is \textbf{admissible} if $h\ge2S$. For an admissible parameter set put
\begin{equation}\label{eq:fin_rodcomp}
O_1=\operatorname{rv}_{h_1}\mathcal R_{1,\nu_1}\operatorname{rv}_{h_1-2\nu_1},\qquad O_2=\mathcal R_{I+d+1,\nu_2},\qquad O_3=\mathcal R_{I-e-4,\nu_3},\qquad\mathcal O=O_3O_2O_1 .
\end{equation}

\textbf{Seeds and auxiliary rows.} For an admissible parameter set, a \textbf{seed} is a polynomial $P\in\mathbb R[z]$ of degree at most $h-2S$; the \textbf{monomial seeds} are $z^i$, $0\le i\le h-2S$. For a seed $P$ put
\begin{equation}\label{eq:fin_rodseed}
\Omega_P=\mathcal OP,\qquad W_P(z)=z^I\Omega_P(z),\qquad w_P(y)=W_P(y)+W_P(1/y),\qquad A_P=-\sum_{j=-d}^{d+1}[g\,w_P]_j\,y^j .
\end{equation}
The \textbf{auxiliary row} of the seed $P$ is the quadruple with eliminated second jet built from $w_P$ and $A_P$ by \eqref{eq:fin_elim}, which is a row by Lemma~\ref{lem:fin_rodjets}(d); we write $R_P$ and $E_P$ for the corresponding series and remainder:
\begin{equation}\label{eq:fin_rodrow}
R_P=R_{A_P},\qquad E_P=E_{A_P},\qquad\rho_P=\rho_{w_P,A_P}=\big(D\,u_{A_P},\ D\,v_{A_P},\ D\,w_P,\ -\mathcal H(R_P)\big).
\end{equation}
\label{def:fin_rod}
\end{definition}

\begin{lemma}

Let $\alpha,\nu\ge0$ and $\beta\ge2\nu$ be integers.
\begin{enumerate}
\item[(a)] For every integer $i\ge0$,
\begin{equation}\label{eq:fin_rodmono}
\mathcal R_{\alpha,\nu}z^i=\sum_{l+p+q=\nu}\binom{\alpha+\nu+i-\frac12}{l}(-1)^p\binom{\nu+\frac12}{p}8^q\binom{\nu}{q}\,z^{\,i+\nu-l}(8-z)^{\nu-p}(8z-1)^{\nu-q},
\end{equation}
the sum being over integers $l,p,q\ge0$. This polynomial has exponents in $[i,i+2\nu]$, coefficients in $4^{-\nu}\mathbb Z$, and $\|\mathcal R_{\alpha,\nu}z^i\|\le648^{\nu}\binom{\alpha+i+3\nu+1}{\nu}$. Consequently, for $Q\in\mathbb R[z]$ of degree at most $\delta$,
\[
\deg\mathcal R_{\alpha,\nu}Q\le\delta+2\nu,\qquad\|\mathcal R_{\alpha,\nu}Q\|\le648^{\nu}\binom{\alpha+\delta+3\nu+1}{\nu}\|Q\|,
\]
and for $Q$ of degree at most $\beta-2\nu$,
\[
\deg\operatorname{rv}_\beta\mathcal R_{\alpha,\nu}\operatorname{rv}_{\beta-2\nu}Q\le\beta,\qquad\|\operatorname{rv}_\beta\mathcal R_{\alpha,\nu}\operatorname{rv}_{\beta-2\nu}Q\|\le648^{\nu}\binom{\alpha+\beta+\nu+1}{\nu}\|Q\| .
\]
Both operators map polynomials with integer coefficients to polynomials with coefficients in $4^{-\nu}\mathbb Z$.
\item[(b)] $\langle z^k,\mathcal R_{\alpha,\nu}Q\rangle=0$ for every $Q\in\mathbb R[z]$ and every integer $k$ with $\alpha\le k\le\alpha+\nu-1$.
\item[(c)] $\mathcal R_{\alpha,\nu}$ is of type $\nu$. There is an operator of type $\nu$ which coincides with $\operatorname{rv}_\beta\mathcal R_{\alpha,\nu}\operatorname{rv}_{\beta-2\nu}$ on all polynomials of degree at most $\beta-2\nu$. The composition of an operator of type $N_1$ with an operator of type $N_2$ is of type $N_1+N_2$.
\item[(d)] Let $\mathcal T$ be of type $N$ and $k\ge0$ an integer. There is a polynomial $q_k$ of degree at most $2N$ such that $\langle z^k,\mathcal TQ\rangle=\langle z^kq_k,Q\rangle$ for every $Q\in\mathbb R[z]$.
\end{enumerate}
\label{lem:fin_rodop}
\end{lemma}

\begin{proof}
\emph{Proof of (a).} Write $\phi z^{\alpha+\nu+i}\Delta^{\nu}=z^{\alpha+\nu+i-1/2}(8-z)^{\nu+1/2}(8z-1)^{\nu}$ and apply the Leibniz rule in the form $\frac1{\nu!}(f_1f_2f_3)^{(\nu)}=\sum_{l+p+q=\nu}\frac{f_1^{(l)}}{l!}\frac{f_2^{(p)}}{p!}\frac{f_3^{(q)}}{q!}$; division by $\phi z^{\alpha}=z^{\alpha-1/2}(8-z)^{1/2}$ gives \eqref{eq:fin_rodmono}. In each term the exponents of $z$ range from $i+\nu-l\ge i$ to $i+\nu-l+(\nu-p)+(\nu-q)=i+2\nu$.

For an integer $N$ and $l\ge0$ the number $\binom{N+1/2}{l}$ is the coefficient of $t^l$ in $(1+t)^N(1+t)^{1/2}$. Since $\sqrt{1-4u}=1-2\sum_{k\ge1}C_{k-1}u^k$ with the Catalan numbers $C_k$, the series $(1+t)^{1/2}$ has its coefficient of $t^j$ in $4^{-j}\mathbb Z$; as $(1+t)^N\in\mathbb Z[[t]]$, we get $\binom{N+1/2}{l}\in4^{-l}\mathbb Z$. Hence each coefficient in \eqref{eq:fin_rodmono} lies in $4^{-l-p}\mathbb Z\subset4^{-\nu}\mathbb Z$. If moreover $0\le l\le N+1$, the $l$ factors of the numerator of $\binom{N+1/2}{l}$ are positive and each is smaller than the corresponding factor of $\binom{N+1}{l}$, so $0<\binom{N+1/2}{l}\le\binom{N+1}{l}$. This applies to both half-integral binomials, since $l\le\nu\le\alpha+\nu+i$ and $p\le\nu$. With $\|(8-z)^j\|=\|(8z-1)^j\|=9^j$ and the Vandermonde identity,
\[
\|\mathcal R_{\alpha,\nu}z^i\|\le8^{\nu}9^{2\nu}\sum_{l+p+q=\nu}\binom{\alpha+\nu+i}{l}\binom{\nu+1}{p}\binom{\nu}{q}=648^{\nu}\binom{\alpha+i+3\nu+1}{\nu}.
\]
The statements for $Q$ of degree at most $\delta$ follow by linearity, the bound being increasing in $i$. The reversal $\operatorname{rv}_\beta$ preserves $\|\cdot\|$ and integrality, and for $0\le i\le\beta-2\nu$ it maps $z^i$ to $z^{\beta-2\nu-i}$ and the exponent range $[\beta-2\nu-i,\beta-i]$ of $\mathcal R_{\alpha,\nu}z^{\beta-2\nu-i}$ to $[i,i+2\nu]$; the bound for the reversed operator is the previous one with $i$ replaced by $\beta-2\nu-i\le\beta-2\nu$.

\emph{Proof of (b).} Put $\Gamma=\phi z^{\alpha+\nu}\Delta^{\nu}Q=z^{\alpha+\nu-1/2}(8-z)^{\nu+1/2}(8z-1)^{\nu}Q$. Its derivatives of order at most $\nu-1$ are $O(z^{\alpha+1/2})$ at $0$ and $O((8-z)^{3/2})$ at $8$. Hence $\nu$ integrations by parts have no boundary terms, and
\[
4\pi\,\nu!\,\langle z^k,\mathcal R_{\alpha,\nu}Q\rangle=\int_0^8z^{k-\alpha}\,\Gamma^{(\nu)}\,dz=(-1)^{\nu}\int_0^8\big(z^{k-\alpha}\big)^{(\nu)}\Gamma\,dz=0,
\]
because $z^{k-\alpha}$ is a polynomial of degree less than $\nu$.

\emph{Proof of (c).} By the Leibniz rule $\mathcal R_{\alpha,\nu}=\sum_{j=0}^{\nu}c_j\,d^j/dz^j$ with $c_j=\binom{\nu}{j}(\phi z^{\alpha+\nu}\Delta^{\nu})^{(\nu-j)}/(\nu!\,\phi z^{\alpha})$. As in (a), $c_j$ is a linear combination of the polynomials $z^{\nu-l}(8-z)^{\nu-p}(8z-1)^{\nu-q}$ with $l+p+q=\nu-j$; these have degree $2\nu+j$ and are divisible by $z^j(8-z)^j(8z-1)^j$. Moreover $c_\nu=z^{\nu}\Delta^{\nu}/\nu!$. So $\mathcal R_{\alpha,\nu}$ is of type $\nu$.

For the reversed operator let $Q$ have degree at most $\beta-2\nu$. By induction on $j$, using $\frac d{dz}\big(z^{\epsilon}Q^{(l)}(1/z)\big)=\epsilon z^{\epsilon-1}Q^{(l)}(1/z)-z^{\epsilon-2}Q^{(l+1)}(1/z)$,
\[
\frac{d^j}{dz^j}\Big(z^{\beta-2\nu}Q(1/z)\Big)=\sum_{l=0}^{j}\gamma_{j,l}\,z^{\beta-2\nu-j-l}\,Q^{(l)}(1/z),\qquad\gamma_{j,j}=(-1)^j,
\]
with constants $\gamma_{j,l}$ depending only on $\beta-2\nu,j,l$. Applying $\sum_jc_j\,d^j/dz^j$ and then $\operatorname{rv}_\beta$ gives
\[
\operatorname{rv}_\beta\mathcal R_{\alpha,\nu}\operatorname{rv}_{\beta-2\nu}Q=\sum_{l=0}^{\nu}\tilde c_l\,Q^{(l)},\qquad\tilde c_l(z)=\sum_{j=l}^{\nu}\gamma_{j,l}\,z^{l}\cdot z^{2\nu+j}c_j(1/z).
\]
Since $c_j$ has degree at most $2\nu+j$ and is divisible by $z^j$, the function $z^{2\nu+j}c_j(1/z)$ is a polynomial of degree at most $2\nu$; it vanishes to order at least $j$ at $z=8$ and at $z=1/8$, because $c_j$ does so at $1/8$ and at $8$. Hence $\deg\tilde c_l\le l+2\nu$ and $z^l\Delta^l$ divides $\tilde c_l$. Finally $\Delta(1/z)=\Delta(z)/z^2$ gives $\tilde c_\nu=(-1)^{\nu}z^{4\nu}c_\nu(1/z)=(-1)^{\nu}z^{\nu}\Delta(z)^{\nu}/\nu!$. So $\sum_l\tilde c_l\,d^l/dz^l$ is of type $\nu$.

Let $\mathcal T_1=\sum_ja_j\,d^j/dz^j$ and $\mathcal T_2=\sum_ib_i\,d^i/dz^i$ be of types $N_1,N_2$. Then
\[
\mathcal T_1\mathcal T_2=\sum_{j,i}\sum_{s=0}^{j}\binom js a_j\,b_i^{(s)}\,d^{\,i+j-s}/dz^{\,i+j-s}.
\]
The polynomial $a_jb_i^{(s)}$ has degree at most $(j+2N_1)+(i+2N_2)-s$, and at each of the points $0,8,1/8$ it vanishes to order at least $j+\max(i-s,0)\ge i+j-s$. The coefficient of the derivative of order $N_1+N_2$ comes from $j=N_1$, $i=N_2$, $s=0$ only, and equals $\kappa_{\mathcal T_1}\kappa_{\mathcal T_2}z^{N_1+N_2}\Delta^{N_1+N_2}$. So the composition is of type $N_1+N_2$.

\emph{Proof of (d).} Let $\mathcal T=\sum_jc_j\,d^j/dz^j$. Since $z^j(8-z)^j$ divides $c_j$, the function $z^k\phi c_j$ is $z^{k+j-1/2}(8-z)^{j+1/2}$ times a polynomial; its derivatives of order less than $j$ are $O(z^{k+1/2})$ at $0$ and $O((8-z)^{3/2})$ at $8$. Integrating by parts $j$ times without boundary terms,
\[
4\pi\langle z^k,\mathcal TQ\rangle=\sum_{j=0}^N\int_0^8z^k\phi\,c_j\,Q^{(j)}\,dz=\sum_{j=0}^N(-1)^j\int_0^8\big(z^k\phi\,c_j\big)^{(j)}Q\,dz .
\]
Now $(z^k\phi\,c)'=z^k\phi\cdot\big(c'+\big(\tfrac{k-1/2}{z}-\tfrac{1/2}{8-z}\big)c\big)$. If $c$ is a polynomial divisible by $z^i(8-z)^i$ with $i\ge1$, then $c'+\big(\tfrac{k-1/2}{z}-\tfrac{1/2}{8-z}\big)c$ is a polynomial divisible by $z^{i-1}(8-z)^{i-1}$ of degree at most $\deg c-1$. Applying this $j$ times to $c_j$ gives $(z^k\phi c_j)^{(j)}=z^k\phi\,q_{k,j}$ with a polynomial $q_{k,j}$ of degree at most $\deg c_j-j\le2N$. The assertion holds with $q_k=\sum_j(-1)^jq_{k,j}$.
\end{proof}

\begin{lemma}

Let $(e,I,d,U)$ be an admissible parameter set and $P$ a seed.
\begin{enumerate}
\item[(a)] $\Omega_P$ is a polynomial of degree at most $h$; $w_P$ is a symmetric Laurent polynomial with exponents in $[-d,d]$, with $[w_P]_j=0$ for $|j|<I$ and $\|w_P\|=2\|\Omega_P\|$. If $P\in\mathbb Z[z]$, then $4^S\Omega_P\in\mathbb Z[z]$.
\item[(b)] $\langle z^k,\Omega_P\rangle=0$ for $I-e-4\le k\le I+e+2$ and for $I+d+1\le k\le I+U-2$, and $\langle z^k,\operatorname{rv}_h\Omega_P\rangle=0$ for $1\le k\le\kappa$.
\item[(c)] $[g\,w_P]_j=0$ for $d+2\le j\le U-1$ and for $|j|\le e+3$.
\item[(d)] The entries of $\rho_P$ are symmetric Laurent polynomials with exponents in $[-(d+4),d+4]$, so $\rho_P$ is a row with entries of degree at most $d+4$ in $M$; its second and third entries are $D\,v_{A_P}$ and $D\,w_P$, where $v_{A_P}$ and $w_P$ have exponents in $[-d,d]$ and $\|v_{A_P}\|\le(d+1)\|A_P\|$. If $P\in\mathbb Z[z]$, then the entries of $4^{S+1}\rho_P$ lie in $\mathbb Z[M]$.
\item[(e)] The jets of $\rho_P$ are
\begin{equation}\label{eq:fin_rodjet}
f_{\rho_P}=D\sum_{j\ge U}[g\,w_P]_j\,y^j,\qquad k_{\rho_P}=E_P+\chi\,f_{\rho_P},\qquad E_P=\sum_{j=e+1}^{d+4}\big([LA_P]_j-[LA_P]_{-j}\big)y^j ,
\end{equation}
and $E_P=LA_P-\mathcal H(LA_P)$.
\end{enumerate}
\label{lem:fin_rodjets}
\end{lemma}

\begin{proof}
Since the parameter set is admissible, $h_1-2\nu_1=h-2S\ge0$; moreover $I-e-4\ge2$ and $I+d+1\ge0$. So the three operators in \eqref{eq:fin_rodcomp} are defined, and $O_1$ is a reversed operator with ceiling $h_1$.

\emph{Proof of (a).} By Lemma~\ref{lem:fin_rodop}(a) the degrees of $O_1P$, $O_2O_1P$ and $\Omega_P$ are at most $h_1$, $h_1+2\nu_2$ and $h_1+2\nu_2+2\nu_3=h$, and each $O_i$ multiplies denominators by at most $4^{\nu_i}$; so $4^S\Omega_P\in\mathbb Z[z]$ if $P\in\mathbb Z[z]$. Hence $W_P$ has exponents in $[I,I+h]=[I,d]$. As $I\ge6$, the Laurent polynomials $W_P(y)$ and $W_P(1/y)$ have disjoint sets of exponents; so $w_P$ is symmetric with exponents in $[-d,d]$, $[w_P]_j=0$ for $|j|<I$, and $\|w_P\|=2\|W_P\|=2\|\Omega_P\|$.

\emph{Proof of (b).} The first range is Lemma~\ref{lem:fin_rodop}(b) for $O_3=\mathcal R_{I-e-4,\nu_3}$, since $I-e-4+\nu_3-1=I+e+2$.

For the second range put $\Upsilon=O_2O_1P$. By Lemma~\ref{lem:fin_rodop}(b) for $O_2=\mathcal R_{I+d+1,\nu_2}$, $\langle z^k,\Upsilon\rangle=0$ for $I+d+1\le k\le I+d+\nu_2$. As $O_3$ is of type $\nu_3$ by Lemma~\ref{lem:fin_rodop}(c), Lemma~\ref{lem:fin_rodop}(d) gives $\langle z^k,\Omega_P\rangle=\langle z^kq_k,\Upsilon\rangle$ with $\deg q_k\le2\nu_3$. This vanishes when $I+d+1\le k$ and $k+2\nu_3\le I+d+\nu_2$, that is for $I+d+1\le k\le I+d+\kappa=I+U-2$.

For the third range put $\beta_2=h_1+2\nu_2$ and $\Upsilon_1=\mathcal R_{1,\nu_1}\operatorname{rv}_{h_1-2\nu_1}P$, a polynomial of degree at most $h_1$ with $O_1P=\operatorname{rv}_{h_1}\Upsilon_1$. Since $\operatorname{rv}_\beta\operatorname{rv}_\beta$ is the identity on polynomials of degree at most $\beta$,
\[
\operatorname{rv}_h\Omega_P=\big(\operatorname{rv}_hO_3\operatorname{rv}_{\beta_2}\big)\big(\operatorname{rv}_{\beta_2}O_2\operatorname{rv}_{h_1}\big)\Upsilon_1 .
\]
The two factors are reversed operators with ceilings $h=\beta_2+2\nu_3$ and $\beta_2=h_1+2\nu_2$, applied to polynomials of degree at most $\beta_2$ and $h_1$ respectively. By Lemma~\ref{lem:fin_rodop}(c) their composition acts on $\Upsilon_1$ as an operator of type $\nu_2+\nu_3$. By Lemma~\ref{lem:fin_rodop}(b), $\langle z^k,\Upsilon_1\rangle=0$ for $1\le k\le\nu_1$. Hence, by Lemma~\ref{lem:fin_rodop}(d), $\langle z^k,\operatorname{rv}_h\Omega_P\rangle=\langle z^kq_k,\Upsilon_1\rangle$ with $\deg q_k\le2\nu_2+2\nu_3$, which vanishes for $1\le k\le\nu_1-2\nu_2-2\nu_3=\kappa$.

\emph{Proof of (c).} By (a),
\[
[g\,w_P]_n=\sum_{I\le|i|\le d}[w_P]_i\,g_{n-i} .
\]
The moment identity \eqref{eq:fin_rodgmom} of Lemma~\ref{lem:fin_gcoef}(c) expresses each $g_{n-i}$ with $n-i\ge1$ as a moment of $\mu$.

Let $d+2\le n\le U-1$. Then $n-i\ge2$ for all $|i|\le d$, and \eqref{eq:fin_rodgmom} gives
\begin{align*}
[g\,w_P]_n&=-4\int_0^8z^{n-1}w_P(1/z)\,d\mu=-4\int_0^8z^{n-1}\big(W_P(z)+W_P(1/z)\big)\,d\mu\\
&=-4\langle z^{n-1+I},\Omega_P\rangle-4\langle z^{n-1-d},\operatorname{rv}_h\Omega_P\rangle,
\end{align*}
because $W_P(1/z)=z^{-I-h}\operatorname{rv}_h\Omega_P(z)$ and $I+h=d$. Both terms vanish by (b), since $n-1+I\in[I+d+1,I+U-2]$ and $n-1-d\in[1,\kappa]$.

Now let $|n|\le e+3$. For $i\ge I$ we have $n-i\le e+3-I<0$, so $g_{n-i}=0$. For $i=-k$ with $I\le k\le d$ we have $n+k\ge I-e-3\ge3$ and $[w_P]_{-k}=[W_P]_k$, so by \eqref{eq:fin_rodgmom}
\[
[g\,w_P]_n=-4\int_0^8z^{n-1}W_P(z)\,d\mu=-4\langle z^{n-1+I},\Omega_P\rangle=0
\]
by (b), since $n-1+I\in[I-e-4,I+e+2]$.

\emph{Proof of (d).} By (a), $w_P$ has exponents in $[-d,d]$, so $g\,w_P$ has no exponent below $-d$ and $A_P$ has exponents in $[-d,d+1]$. By Lemma~\ref{lem:fin_laurent}(a) with $n=d+1$ and $[A_P]_{-(d+1)}=0$, both $u_{A_P}$ and $v_{A_P}$ are symmetric with exponents in $[-d,d]$, and $\|v_{A_P}\|\le(d+1)\|A_P\|$. By \eqref{eq:fin_rodrow}, $\rho_P$ is the quadruple $\rho_{w_P,A_P}$ of \eqref{eq:fin_elim}. So Lemma~\ref{lem:fin_elim}(a) with $n=d+1$ shows that $\rho_P$ is a row whose entries are symmetric Laurent polynomials with exponents in $[-(d+4),d+4]$; by Lemma~\ref{lem:fin_laurent}(b) they have degree at most $d+4$ in $M$. Let $P\in\mathbb Z[z]$. Then $4^Sw_P$ has integer coefficients by (a), and so has $4^SA_P$, because the $g_j$ are integers (Lemma~\ref{lem:fin_gcoef}(a)). The quadruple $\rho_{w,A}$ depends linearly on $(w,A)$, so $4^S\rho_P=\rho_{4^Sw_P,\,4^SA_P}$, and the entries of $4^{S+1}\rho_P$ lie in $\mathbb Z[M]$ by Lemma~\ref{lem:fin_elim}(a).

\emph{Proof of (e).} Write $A=A_P$. By Lemma~\ref{lem:fin_elim}(b), $f_{\rho_P}=D(A+g\,w_P)$ and $k_{\rho_P}=\chi f_{\rho_P}+E_P$. As $g\,w_P$ has no exponent below $-d$, the definition of $A_P$ in \eqref{eq:fin_rodseed} and (c) give
\[
A+g\,w_P=\sum_{j\ge d+2}[g\,w_P]_j\,y^j=\sum_{j\ge U}[g\,w_P]_j\,y^j .
\]
By Lemma~\ref{lem:fin_elim}(c) with $n=d+1$,
\[
E_P=LA-\mathcal H(LA)=\sum_{j=1}^{d+4}\big([LA]_j-[LA]_{-j}\big)\,y^j .
\]
It remains to show that the terms with $j\le e$ vanish. By Lemma~\ref{lem:fin_mult}(a), $[LA]_k=\sum_{|i|\le3}[L]_i[A]_{k-i}$. For $|k|\le e$ the indices $k-i$ lie in $[-(e+3),e+3]\subset[-d,d+1]$, because $d\ge I\ge e+6$; there $[A]_{k-i}=-[g\,w_P]_{k-i}=0$ by (c). So $[LA]_k=0$ for $|k|\le e$, which gives \eqref{eq:fin_rodjet}.
\end{proof}

\begin{lemma}

Let $\mathcal T=\sum_{j=0}^Nc_j\,d^j/dz^j$ be of type $N$, let $x\in(0,1/8)$, $\xi=1/x$ and $q(z)=(z-x)(z-\xi)$. Let $\gamma\in\mathbb R$ and let $\omega$ be one of the two functions
\[
\omega(z)=z^{\gamma}(8-z)^{1/2}\ \text{on}\ (0,8),\qquad\omega(z)=z^{\gamma}(8z-1)^{1/2}\ \text{on}\ (1/8,\infty).
\]
Let $P^0\in\mathbb R[z]$ have degree at most $8$.
\begin{enumerate}
\item[(a)] There is a polynomial $P\in\mathbb R[z]$ of degree at most $4N+8$, depending linearly on $P^0$, such that
\[
\mathcal T^*\Big(\frac{\omega P^0}{q}\Big)=\frac{\omega P}{q^{N+1}}
\]
on the domain of $\omega$ with the points $x,\xi$ removed.
\item[(b)] If $P=0$, then $P^0(x)=P^0(\xi)=0$.
\end{enumerate}
\label{lem:fin_rodrank}
\end{lemma}

\begin{proof}
Put $\lambda=\omega'/\omega$, that is $\lambda=\frac{\gamma}z-\frac1{2(8-z)}$ or $\lambda=\frac{\gamma}z+\frac4{8z-1}$; it is a rational function whose poles lie in $\{0,8\}$ or $\{0,1/8\}$. For a smooth function $\Psi$ let $\nabla\Psi=\Psi'+\lambda\Psi$, so that $(\omega\Psi)'=\omega\nabla\Psi$ and
\begin{equation}\label{eq:fin_adjnabla}
\mathcal T^*(\omega\Psi)=\omega\sum_{j=0}^N(-1)^j\nabla^j(c_j\Psi),\qquad\nabla^j(c\,\Psi)=\sum_{l=0}^j\binom jl\big(\nabla^{j-l}c\big)\,\Psi^{(l)},
\end{equation}
the second identity by induction from $\nabla(c\Psi)=(\nabla c)\Psi+c\Psi'$.

\emph{Proof of (a).} If $c$ is a polynomial divisible by $z^i(8-z)^i(8z-1)^i$ with $i\ge1$, then $\nabla c=c'+\lambda c$ is a polynomial divisible by $z^{i-1}(8-z)^{i-1}(8z-1)^{i-1}$, of degree at most $\deg c-1$. Since $z^j\Delta^j$ divides $c_j$ and $\deg c_j\le j+2N$ by \eqref{eq:fin_rodtype}, it follows that $\nabla^ac_j$ is a polynomial of degree at most $2N+j-a$ for $0\le a\le j$. Next, by induction from $(P^0_l/q^{l+1})'=(P^{0\prime}_lq-(l+1)P^0_lq')/q^{l+2}$, we have $(P^0/q)^{(l)}=P^0_l/q^{l+1}$ with a polynomial $P^0_l$ of degree at most $8+l$. By \eqref{eq:fin_adjnabla} with $\Psi=P^0/q$, the assertion holds with
\[
P=\sum_{j=0}^N(-1)^j\sum_{l=0}^j\binom jl\big(\nabla^{j-l}c_j\big)\,P^0_l\,q^{N-l},
\]
whose terms have degree at most $(2N+l)+(8+l)+2(N-l)=4N+8$. Each $P^0_l$ is linear in $P^0$, hence so is $P$.

\emph{Proof of (b).} The identity $P/q^{N+1}=\sum_j(-1)^j\nabla^j(c_jP^0/q)$ is an identity of rational functions. Let $\tau\in\{x,\xi\}$ and suppose $P^0(\tau)\ne0$. The point $\tau$ is none of $0,1/8,8$, so $\lambda$ and the $c_j$ are regular at $\tau$, and $P^0/q$ has a simple pole there. Then $\nabla^j(c_jP^0/q)$ has at $\tau$ a pole of order at most $j+1$; for $j=N$ the coefficient of $(z-\tau)^{-N-1}$ is $(-1)^NN!\,c_N(\tau)$ times the residue of $P^0/q$ at $\tau$, and $c_N(\tau)=\kappa_{\mathcal T}\tau^N\Delta(\tau)^N\ne0$. Hence $P/q^{N+1}$ has a pole of order $N+1$ at $\tau$, and $P\ne0$.
\end{proof}

The crux of the section, and the most technical part of the paper, is the next lemma: when the number of seeds is large in comparison with the total order $S$ of the three operators, the auxiliary rows span $\mathbb R^4$ at every $M_0>65/16$. Lemma~\ref{lem:fin_rodrank}, which precedes it, is the step of its proof that transfers the operators to the other side of an integral. Lemma~\ref{lem:fin_tall} then chooses the parameters as functions of the slope.

\begin{lemma}

Let $(e,I,d,U)$ be a parameter set with $h>38S+88$. Then for every real number $M_0>65/16$ the values $\rho_{z^i}(M_0)\in\mathbb R^4$ of the auxiliary rows of the monomial seeds $z^i$, $0\le i\le h-2S$, at $M=M_0$ span $\mathbb R^4$.
\label{lem:fin_rankrange}
\end{lemma}

\begin{proof}

We show that a linear relation among the coordinates of all the vectors $\rho_P(M_0)$ forces an explicit function $\Phi$ on $(0,\infty)$ to be orthogonal, against a nonnegative weight, to every polynomial of degree at most $h-6S-4$. The function $\Phi$ changes sign at most $32S+77$ times, so it vanishes when $h>38S+88$, and its poles then show that the relation is trivial. The argument has six steps.

\emph{Setting.} Since $h>38S+88$, the parameter set is admissible. Let $x$ be the base point of $M_0$ and $\xi=1/x$; by Lemma~\ref{lem:fin_mult}(c), $0<x<1/8$, so $\xi>8$. Put
\[
q(z)=(z-x)(z-\xi)=(1-zx)(1-z\xi),\qquad b=4S+8 ;
\]
the two forms of $q$ agree because $x\xi=1$. By Lemma~\ref{lem:fin_rodop}(c), $O_2$ and $O_3$ are of type $\nu_2$ and $\nu_3$, and $O_1$ coincides with an operator of type $\nu_1$ on the polynomials of degree at most $h_1-2\nu_1=h-2S$, that is, on the seeds. By the same item, $\mathcal O$ acts on seeds as an operator
\[
\mathcal T=\sum_{j=0}^Sc_j\,\frac{d^j}{dz^j}
\]
of type $S$; thus $\Omega_P=\mathcal TP$ for every seed $P$.

\emph{Reduction.} The map $P\mapsto\rho_P$ is linear, so the span in question is that of all $\rho_P(M_0)$, $P$ a seed. As $\rho_P=\rho_{w_P,A_P}$ by \eqref{eq:fin_rodrow}, Lemma~\ref{lem:fin_elim}(d) shows that it suffices to prove: if $\lambda\in\mathbb R^4$ satisfies
\begin{equation}\label{eq:fin_rkrel}
\lambda_1A_P(x)+\lambda_2A_P(\xi)+\lambda_3w_P(x)+\lambda_4\,\mathcal H(LA_P)(x)=0\qquad\text{for every seed }P,
\end{equation}
then $\lambda=0$. Assume \eqref{eq:fin_rkrel}. Steps 1 to 5 use only the seeds divisible by $q^{2S+2}$; Step 6 uses one further seed.

\emph{Step 1: on seeds divisible by $q^{2S+2}$ the relation is an integral identity for $\mathcal TP$.} Let $\Pi=q^{2S+2}$ and $P=\Pi Q$ with $Q\in\mathbb R[z]$ of degree at most $h-6S-4$; then $\deg P\le h-2S$, so $P$ is a seed. Since $\mathcal T$ has order $S$ and $P$ vanishes to order $2S+2$ at $x$ and at $\xi$, the polynomial $\Omega_P=\mathcal TP$ vanishes at $x$ and $\xi$. Hence $W_P(x)=W_P(\xi)=0$ and $w_P(x)=W_P(x)+W_P(\xi)=0$, and the term with $\lambda_3$ drops out of \eqref{eq:fin_rkrel}. By Lemma~\ref{lem:fin_rodjets}(a), $W_P$ has exponents in $[I,d]$, and $I\ge6$; so Lemma~\ref{lem:fin_cauchy} applies with $W=W_P$ and $n=d+1$, for which the Laurent polynomials $w$ and $A$ of \eqref{eq:fin_cauchyw} are $w_P$ and $A_P$. Put
\begin{gather*}
k^0(z)=\lambda_1x^{d+2}(1-z\xi)+\lambda_2\xi^{d+2}(1-zx),\qquad k^1(z)=\lambda_1x^{d+2}(z-\xi)+\lambda_2\xi^{d+2}(z-x),\\
n^0(z)=4z^3L(1/z)(z^2-1),
\end{gather*}
polynomials of degree at most $1,1,8$ (recall that $L$ has exponents in $[-3,3]$), and
\[
\omega_1=z^{I+d+1/2}(8-z)^{1/2},\quad\omega_2=z^{I-9/2}(8-z)^{1/2}\ \ \text{on }(0,8),\qquad\omega_3=z^{I-d-2}(8z-1)^{1/2}\ \ \text{on }(1/8,\infty).
\]
We insert \eqref{eq:fin_cauchya} and \eqref{eq:fin_cauchyh} in \eqref{eq:fin_rkrel}, write $\lambda_1x^{d+2}/(1-zx)+\lambda_2\xi^{d+2}/(1-z\xi)=k^0(z)/q(z)$, and multiply by $4\pi$. By \eqref{eq:fin_measure} the relation reads
\[
\int_0^8W_P(z)\Big(\frac{-4z^{d+1}k^0(z)}{q(z)}+\lambda_4\frac{n^0(z)}{z^4q(z)}\Big)\phi(z)\,dz+\int_0^8W_P(1/z)\,\frac{-4z^{d+1}k^0(z)}{q(z)}\,\phi(z)\,dz=0 .
\]
In the second integral we substitute $z\mapsto1/z$, using $\phi(1/z)\,z^{-2}=z^{-2}(8z-1)^{1/2}$, $q(1/z)=q(z)/z^2$ and $k^0(1/z)=k^1(z)/z$. With $W_P=z^I\,\mathcal TP$ we obtain
\begin{equation}\label{eq:fin_rkint}
\int_0^8(\mathcal TP)\,\Psi_1\,dz+\int_{1/8}^{\infty}(\mathcal TP)\,\Psi_2\,dz=0,\qquad\Psi_1=\frac{\omega_1\cdot(-4k^0)+\omega_2\cdot\lambda_4n^0}{q},\qquad\Psi_2=\frac{\omega_3\cdot(-4k^1)}{q}.
\end{equation}

\emph{Step 2: integration by parts moves $\mathcal T$ from $P$ to $\Psi_1$ and $\Psi_2$.} We claim that
\begin{equation}\label{eq:fin_rkphi}
\int_0^{\infty}Q\,\Pi\,\Phi\,dz=0,\qquad\Phi=\mathcal T^*\Psi_1\cdot\mathbf 1_{(0,8)}+\mathcal T^*\Psi_2\cdot\mathbf 1_{(1/8,\infty)},
\end{equation}
with an absolutely convergent integral. To see this, write $\mathcal TP=\sum_jc_jP^{(j)}$ in \eqref{eq:fin_rkint} and integrate each term $\int c_j\Psi_iP^{(j)}dz$ by parts $j$ times, on $(0,x)$ and $(x,8)$ for $i=1$ and on $(1/8,\xi)$ and $(\xi,\infty)$ for $i=2$. This gives $(-1)^j\int(c_j\Psi_i)^{(j)}P\,dz$, and summing over $j$ gives \eqref{eq:fin_rkphi}, provided the boundary terms vanish. These are $\pm(c_j\Psi_i)^{(a)}P^{(j-1-a)}$ with $0\le a\le j-1$, and they vanish at every endpoint:
\begin{itemize}
\item at $x$ and at $\xi$: $\Psi_i$ has at most a simple pole, so $(c_j\Psi_i)^{(a)}$ has a pole of order at most $a+1\le S$, while $P^{(j-1-a)}$ vanishes to order at least $S+3$; for the same reason $(c_j\Psi_i)^{(j)}P$ is bounded there;
\item at $8$ and at $1/8$: by \eqref{eq:fin_rodtype}, $c_j\Psi_1$ is $(8-z)^{j+1/2}$ times a function holomorphic near $8$, and $c_j\Psi_2$ is $(8z-1)^{j+1/2}$ times a function holomorphic near $1/8$; their derivatives of order less than $j$ vanish at these points;
\item at $0$: $\Psi_1$ is $z^{I-9/2}$ times a function holomorphic near $0$ and $z^j$ divides $c_j$, so $(c_j\Psi_1)^{(a)}=O(z^{I-7/2})$ with $I\ge6$;
\item at $\infty$: $\Psi_2$ is $z^{-h-5/2}$ times a function holomorphic in $1/z$ near $1/z=0$ (recall $I-d=-h$), a class stable under differentiation with the exponent lowered by one; as $\deg c_j\le j+2S$ and $\deg P\le h-2S$, we get $(c_j\Psi_2)^{(a)}P^{(j-1-a)}=O(z^{-3/2})$ and $(c_j\Psi_2)^{(j)}P=O(z^{-5/2})$.
\end{itemize}
The same estimates show that $(c_j\Psi_i)^{(j)}P$ is integrable near every endpoint. This proves \eqref{eq:fin_rkphi}, for every polynomial $Q$ of degree at most $h-6S-4$.

\emph{Step 3: $\Phi$ is determined by three polynomials of degree at most $b$.} By Lemma~\ref{lem:fin_rodrank}(a) with $N=S$, applied to $\omega_1,\omega_2,\omega_3$ and to the polynomials $-4k^0$, $n^0$, $-4k^1$ of degree at most $8$, there are polynomials $P_1,\tilde P_2,P_3$ of degree at most $4S+8=b$ with
\[
\mathcal T^*\Big(\frac{\omega_1(-4k^0)}q\Big)=\frac{\omega_1P_1}{q^{S+1}},\qquad\mathcal T^*\Big(\frac{\omega_2n^0}q\Big)=\frac{\omega_2\tilde P_2}{q^{S+1}},\qquad\mathcal T^*\Big(\frac{\omega_3(-4k^1)}q\Big)=\frac{\omega_3P_3}{q^{S+1}} .
\]
Put $P_2=\lambda_4\tilde P_2$ and $\psi(z)=z^{3/2}(8-z)^{1/2}(8z-1)^{-1/2}>0$ on $(1/8,8)$, so that $\omega_1=z^{d+5}\omega_2$ on $(0,8)$ and $\omega_1=\psi z^{2d+1}\omega_3$, $\omega_2=\psi z^{d-4}\omega_3$ on $(1/8,8)$. The bound $\deg P_3\le b$ is what the count of zeros in Step 4 uses; the convergence of the integral \eqref{eq:fin_rkphi} at $\infty$ does not rest on it, but on the decay of $\Psi_2$ established in Step 2. With the polynomial $A_*=z^{2d+1}P_1+z^{d-4}P_2$ we get, away from $x$ and $\xi$,
\begin{equation}\label{eq:fin_rkshape}
q^{S+1}\Phi=\begin{cases}\omega_2\,(z^{d+5}P_1+P_2)&\text{on }(0,1/8),\\ \omega_3\,(\psi A_*+P_3)&\text{on }(1/8,8),\\ \omega_3\,P_3&\text{on }(8,\infty).\end{cases}
\end{equation}

\emph{Step 4: on each of the three intervals $q^{S+1}\Phi$ vanishes identically or has few zeros.} We show that on the three intervals of \eqref{eq:fin_rkshape} the function $q^{S+1}\Phi$ either vanishes identically or has at most $2b+1$, $5b+6$ and $b$ zeros respectively. We use Descartes' rule of signs: a nonzero real polynomial with at most $N$ nonzero coefficients has at most $N-1$ positive zeros.

On $(0,1/8)$ the polynomial $z^{d+5}P_1+P_2$ has at most $2b+2$ nonzero coefficients, so it has at most $2b+1$ positive zeros unless it is zero. On $(8,\infty)$ the zeros are those of $P_3$, a polynomial of degree at most $b$. On $(1/8,8)$ there are three cases.
\begin{itemize}
\item If $A_*=0$, the zeros are those of $P_3$.
\item If $P_3=0\ne A_*$, the zeros are zeros of $A_*=z^{d-4}(z^{d+5}P_1+P_2)$, at most $2b+1$ by Descartes' rule.
\item Let $A_*\ne0\ne P_3$. Put $G_c=\gcd(A_*,P_3)$, $A_*=G_cA_1$, $P_3=G_cP_{31}$. A zero of $\psi A_*+P_3$ in $(1/8,8)$ which is not a root of $G_c$ is a zero of $\psi A_1+P_{31}$; there $P_{31}\ne0$, because $A_1$ and $P_{31}$ have no common root and $\psi>0$. So it is a solution of $J=-1$, where $J=\psi A_1/P_{31}$ on $(1/8,8)$ minus the roots of $P_{31}$. This set has at most $\deg P_{31}+1$ components, and by Rolle's theorem the number of solutions of $J=-1$ on a component is at most one plus the number of zeros of $J'$ there. Now $\psi'/\psi=n_\psi/(2z(8-z)(8z-1))$ with a polynomial $n_\psi$ of degree at most $2$, and
\[
J'=\frac{\psi\,\mathcal Y_1}{2z(8-z)(8z-1)P_{31}^2},\qquad G_c^2\,\mathcal Y_1=\mathcal Y:=n_\psi A_*P_3+2z(8-z)(8z-1)\big(A_*'P_3-A_*P_3'\big).
\]
Expanding $A_*$, we find $\mathcal Y=z^{2d+1}\mathcal Y_a+z^{d-4}\mathcal Y_b$ with
\[
\mathcal Y_a=n_\psi P_1P_3+2(8-z)(8z-1)\big((2d+1)P_1P_3+z(P_1'P_3-P_1P_3')\big)
\]
and $\mathcal Y_b$ given by the same formula with $P_2$ and $d-4$ in place of $P_1$ and $2d+1$; both have degree at most $2b+2$. The polynomial $\mathcal Y$ is not zero: otherwise $J$ would be a nonzero constant $c_0$ on a component, and $\psi^2=c_0^2P_{31}^2/A_1^2$ as rational functions, which is impossible, because $\psi^2=z^3(8-z)/(8z-1)$ has a simple zero at $z=8$. So $\mathcal Y$ has at most $4b+6$ nonzero coefficients and at most $4b+5$ positive zeros, and these include the zeros of $J'$. Altogether $\psi A_*+P_3$ has at most $\deg G_c+(\deg P_{31}+1)+(4b+5)\le5b+6$ zeros in $(1/8,8)$.
\end{itemize}

Consequently there is a set $\Theta\subset(0,\infty)$ of at most $(2b+1)+(5b+6)+b+4<8b+13$ points, containing $x,1/8,8,\xi$, such that on each component of $(0,\infty)\setminus\Theta$ the function $\Phi$ is either identically zero, or positive, or negative.

\emph{Step 5: $\Phi$ vanishes.} Here the hypothesis $h>38S+88$ enters. Suppose $\Phi$ is not identically zero on $(0,\infty)\setminus\Theta$. Going through the components from left to right, give each component on which $\Phi\equiv0$ the sign of the preceding component (and the first ones the sign of the first component with $\Phi\not\equiv0$), and let $Q$ be $\pm\prod(z-\tau)$ over those $\tau\in\Theta$ at which the sign so assigned changes, with the sign chosen so that $Q\Phi\ge0$ on $(0,\infty)\setminus\Theta$. Then $\deg Q\le8b+13=32S+77\le h-6S-4$, so \eqref{eq:fin_rkphi} holds for this $Q$. But $Q\Pi\Phi\ge0$, and it is positive on an open interval, since $\Pi\ge0$ vanishes only at $x$ and $\xi$. This contradicts \eqref{eq:fin_rkphi}. Hence $\Phi=0$ off $\Theta$, and by \eqref{eq:fin_rkshape}
\[
P_3=0,\qquad z^{d+5}P_1+P_2=0 .
\]

\emph{Step 6: $\lambda=0$.} By Lemma~\ref{lem:fin_rodrank}(b), $P_3=0$ gives $k^1(x)=k^1(\xi)=0$, that is $\lambda_1x^{d+2}(x-\xi)=0=\lambda_2\xi^{d+2}(\xi-x)$, so $\lambda_1=\lambda_2=0$. Then $k^0=0$, hence $P_1=0$ by the linearity in Lemma~\ref{lem:fin_rodrank}(a), and $\lambda_4\tilde P_2=P_2=0$. If $\lambda_4\ne0$, then $\tilde P_2=0$ and Lemma~\ref{lem:fin_rodrank}(b) gives $n^0(x)=4x^3L(\xi)(x^2-1)=0$; but $L(\xi)\ne0$, because by the factorisation \eqref{eq:fin_multfact} of Lemma~\ref{lem:fin_mult}(b) the three factors $y-8$, $y^2+1$, $4y^3-y^2+12y-1$ are positive at $y=\xi>8$. So $\lambda_4=0$. Finally take the seed $P=(z-x)^S(z-\xi)^{S+1}$, of degree $2S+1\le h-2S$. Then $\Omega_P(\xi)=0$ and $\Omega_P(x)=c_S(x)P^{(S)}(x)=\kappa_{\mathcal T}\,x^S\Delta(x)^S\,S!\,(x-\xi)^{S+1}\ne0$, so $w_P(x)=W_P(x)+W_P(\xi)=x^I\Omega_P(x)\ne0$, and \eqref{eq:fin_rkrel} gives $\lambda_3=0$.
\end{proof}

\begin{lemma}

Let $m\ge5$, $H\ge1$, $V$ and $Z\ge0$ be integers with $V<mH$ which satisfy \eqref{eq:fin_hvconic} and \eqref{eq:fin_hvsquare}, and put $n=\lfloor\log H/\log m\rfloor$. Let $K\ge6000$ be a real number such that
\[
n\ge6000\qquad\text{and}\qquad n\,(1-4580/K)>3710 .
\]
Then $m<2^K$. In particular, if $\log H/\log m\ge8300$, then $m<2^{8300}$.
\label{lem:fin_tall}
\end{lemma}

\begin{proof}

The last assertion is the case $K=8300$: then $n\ge8300$ and $n(1-4580/8300)\ge8300-4580=3720$. Assume, for contradiction, that $m\ge2^K$. We choose a parameter set adapted to $n$ and $K$ for which the auxiliary rows of the monomial seeds, scaled to integer coefficients, take values of absolute value less than $1$ at $(m;H,V,Z)$. These values are integers, so they vanish, and this contradicts the spanning property of Lemma~\ref{lem:fin_rankrange}.

\emph{Parameters.} Put
\begin{gather*}
p=\lceil5.7n/K\rceil,\qquad q=\lceil7.7n/K\rceil,\qquad e=\lfloor3.7n/K\rfloor,\\
I=e+6,\qquad d=n-4-q,\qquad U=n+4+p .
\end{gather*}
Then $(e,I,d,U)$ is a parameter set with $\kappa=6+p+q$, $\nu_3=2e+7$,
\[
S=4\kappa+9\nu_3=87+4p+4q+18e\le95+120.2\,n/K,\qquad h=n-10-q-e\ge n-11-11.4\,n/K,
\]
so $h-38S-88\ge n(1-4579/K)-3709>0$. In particular the parameter set is admissible, and
\begin{equation}\label{eq:fin_tallpar}
38S<h\le n-10,\qquad e\le q,\qquad d+U=2n+p-q\le2n,\qquad d+e+4\le n,\qquad d+4=n-q .
\end{equation}

\emph{Integral rows and the contradiction.} For $0\le i\le h-2S$ let $P=4^{S+1}z^i$ and $\rho=\rho_P=4^{S+1}\rho_{z^i}$. By Lemma~\ref{lem:fin_rodjets}(d) the entries of $\rho$ lie in $\mathbb Z[M]$, so $\Lambda_\rho(m;H,V,Z)$ is an integer. We show in the remaining paragraphs that $|\Lambda_\rho(m;H,V,Z)|<1$ for each $i$. Then all these values vanish, that is, the nonzero vector $(H,V,Z,1)$ is orthogonal to all $\rho_{z^i}(m)$, $0\le i\le h-2S$. Since $m>65/16$ and $h>38S+88$, this contradicts Lemma~\ref{lem:fin_rankrange}.

\emph{Size of $w_P$.} By Lemma~\ref{lem:fin_rodop}(a), applied to $O_1$ (reversed, with first index $1$ and ceiling $h_1$), to $O_2$ (on polynomials of degree at most $h_1$) and to $O_3$ (with $I-e-4=2$, on polynomials of degree at most $h_1+2\nu_2$),
\begin{align*}
\|\Omega_{z^i}\|&\le648^S\binom{h_1+\nu_1+2}{\nu_1}\binom{I+d+h_1+3\nu_2+2}{\nu_2}\binom{h_1+2\nu_2+3\nu_3+3}{\nu_3}\\
&\le648^S\binom{3n}{\nu_1}\binom{3n}{\nu_2}\binom{3n}{\nu_3}\le648^S\binom{9n}{S}.
\end{align*}
Here the three upper indices are at most $3n$ by \eqref{eq:fin_tallpar}: $h_1\le h$, $I+d=n+2+e-q\le n+2$ and $3S+4\le n$; the last step is the Vandermonde identity. As $S!\ge(S/2.72)^S$, $\binom{9n}{S}\le(24.48\,n/S)^S$, and by Lemma~\ref{lem:fin_rodjets}(a)
\[
\|w_P\|=2\cdot4^{S+1}\|\Omega_{z^i}\|\le8\,(64000\,n/S)^S .
\]
The function $S\mapsto(64000n/S)^S$ increases on $0<S\le n/38$, where it is at most $2432000^{n/38}<2^{0.5583n}$. Hence, as $n\ge6000$,
\begin{equation}\label{eq:fin_tallw}
\|w_P\|\le2^{0.57n}.
\end{equation}

\emph{Coefficients.} By Lemma~\ref{lem:fin_gcoef}(b), $|g_j|\le8^j$ for $j\ge0$, and $g_j=0$ for $j<0$. As $w_P$ has exponents in $[-d,d]$ (Lemma~\ref{lem:fin_rodjets}(a)), \eqref{eq:fin_tallw} gives
\begin{equation}\label{eq:fin_tallcoef}
|[g\,w_P]_j|\le2^{0.57n}\,8^{d+j}\quad(j\ge-d),\qquad\|A_P\|\le2^{0.57n}\sum_{k=-d}^{d+1}8^{d+k}<2^{0.57n}\cdot8^{2d+2}/7\le2^{6.57n-20},
\end{equation}
the last step by $2d+2\le2n-6$. By Lemma~\ref{lem:fin_mult}(a), $L=2y^3-\tfrac{33}2y^2+12y-65+14y^{-1}-\tfrac{97}2y^{-2}+4y^{-3}$, so $\|L\|=162$; since $|[A_P]_k|\le2^{0.57n}8^{d+k}$ for all $k$,
\begin{equation}\label{eq:fin_talle}
\big|[LA_P]_j-[LA_P]_{-j}\big|\le324\cdot2^{0.57n}\,8^{d+j+3}\qquad(j\ge1).
\end{equation}

\emph{The value as a sum of three terms.} We have $m\ge2^K\ge17$ and $H\ge m^n\ge11$, so Lemma~\ref{lem:fin_approx} applies; let $x$ be the base point of $m$ and $\eta,\zeta$ the approximation errors of $(m,H,V,Z)$. Then $x<1/(2m-1)<1/(1.99\,m)$, $8x<1/4$, and by \eqref{eq:fin_valueid} and Lemma~\ref{lem:fin_rodjets}(e),
\begin{equation}\label{eq:fin_tallval}
\Lambda_\rho(m;H,V,Z)=\big(H+\chi(x)\big)f_\rho(x)+E_P(x)+D(m)\,v_{A_P}(m)\,\eta+D(m)\,w_P(m)\,\zeta ,
\end{equation}
where $D(m)=4(m^2-1)(16m-65)\in(0,64m^3)$ is also the value of $D$ at $y=x$.

\emph{First term.} By \eqref{eq:fin_rodjet} and \eqref{eq:fin_tallcoef},
\[
|f_\rho(x)|\le64m^3\cdot2^{0.57n}8^d\sum_{j\ge U}(8x)^j\le\tfrac{256}3\,2^{0.57n}\,8^{d+U}\,m^3x^U .
\]
Now $8^{d+U}\le2^{6n}$ by \eqref{eq:fin_tallpar}, $H<m^{n+1}$, and $x^U<(1.99m)^{-U}$ with $U=n+4+p\ge n$ and $1.99>2^{0.99}$; so $Hm^3x^U\le2^{-0.99n}m^{-p}$ and $H|f_\rho(x)|\le\frac{256}3\,2^{5.58n}m^{-p}\le2^{5.59n}m^{-p}$. Since $|\chi(x)|=|G(x)/g(x)|<4/3\le H$ by \eqref{eq:fin_approx}, the first term of \eqref{eq:fin_tallval} is at most $2^{5.59n+1}m^{-p}$ in absolute value.

\emph{Second term.} By \eqref{eq:fin_rodjet}, \eqref{eq:fin_talle}, $x<1/m$ and $d+e+4\le n$,
\[
|E_P(x)|\le324\cdot2^{0.57n}8^{d+3}\sum_{j\ge e+1}(8x)^j\le432\cdot2^{0.57n}\,8^{d+e+4}\,x^{e+1}\le2^{3.58n}\,m^{-e-1}.
\]

\emph{Remainder terms.} The values at $M=m$ of the symmetric Laurent polynomials $v_{A_P}$ and $w_P$, which have exponents in $[-d,d]$, are their values at $y=x$, where $|y^j|\le x^{-d}<(2m)^d$ for $|j|\le d$. By Lemma~\ref{lem:fin_rodjets}(d), \eqref{eq:fin_tallw} and \eqref{eq:fin_tallcoef},
\[
|v_{A_P}(m)|\le(d+1)\,2^{6.57n-20}(2m)^d,\qquad|w_P(m)|\le2^{0.57n}(2m)^d .
\]
With $0\le\eta\le m/(2H)$, $|\zeta|\le6m/H$ from \eqref{eq:fin_approx}, $d+1\le n$, $m^{d+4}=m^{n-q}$ and $H\ge m^n$,
\[
|D(m)v_{A_P}(m)\eta|+|D(m)w_P(m)\zeta|\le\big(n\,2^{7.57n-15}+384\cdot2^{1.57n}\big)\frac{m^{d+4}}H\le2^{7.58n}\,m^{-q}.
\]

\emph{Conclusion.} Since $m\ge2^K$ and $Kp\ge5.7n$, $K(e+1)>3.7n$, $Kq\ge7.7n$, the three bounds give
\[
|\Lambda_\rho(m;H,V,Z)|\le2^{5.59n+1}m^{-p}+2^{3.58n}m^{-e-1}+2^{7.58n}m^{-q}\le2^{1-0.11n}+2\cdot2^{-0.12n}<1 .
\]
This is the bound $|\Lambda_\rho(m;H,V,Z)|<1$ used above, and the proof is complete.
\end{proof}

\section{Further results, obstructions and open questions} \label{sec:open}

The ranges $m<2^{8300}$ and $\log X<m^{500000}$ of Theorem~\ref{thm:fin_main} are beyond any computation. In this section we collect the sharpest results which we have obtained by the methods of this paper (Subsection~\ref{subsec:open_results}), describe the curve of genus one behind a fixed label (Subsection~\ref{subsec:open_curve}), list the approaches by which we tried to prove that $(5,7,24)$ is the only solution, each with the obstruction it met (Subsection~\ref{subsec:open_obst}), and formulate some open questions (Subsection~\ref{subsec:open_q}).

As to Theorem~\ref{thm:fin_main} itself, the bound $2^{8300}$ reflects a choice of parameters which keeps the proof short. Lemma~\ref{lem:fin_tall} is stated with a free parameter $K\ge6000$; with $K=6000$ it gives $m<2^{6000}$ for slopes from $15677$ on, and one would then have to extend Lemma~\ref{lem:fin_sparsecap}, and the computations behind it, up to that slope. The constants $4580$ and $3710$ of that lemma, like the numerical constants of Section~\ref{sec:mid}, come from estimates which we have not tried to sharpen here.

\subsection{Further results} \label{subsec:open_results}

The results (A) to (D) below are stated without proof. Their proofs are long and depend on considerably more computation than the four computations used for Theorem~\ref{thm:fin_main}; they are not included here, and nothing in Sections~\ref{sec:labels} to~\ref{sec:tall} depends on them. Put $\beta=m+\sqrt{m^2-1}$, and for integers $m,X,F,Z$ satisfying the fibre equations \eqref{eq:fin_conic} and \eqref{eq:fin_square} let $n=\lfloor\log_\beta X^2\rfloor$; we call $n$ the \emph{height index}.
\begin{description}
\item[(A) Localisation of the label.] Every solution other than $(5,7,24)$ satisfies
\[
26\le m\le2^{149},\qquad F>m^6,\qquad X>m^{11}.
\]
The particular label $m=1045$, which occurs as a threshold in our estimates, can also be excluded by a separate sieve argument.
\item[(B) Tall solutions have small labels.] Let $m\ge17$ and let $0<F<X$ and $Z\ge0$ be integers satisfying the fibre equations. Then $n\ge n_0$ implies $\beta<2^K$ for each of the following pairs:
\[
\begin{array}{c|ccccccccc}
K&111&115&117&120&125&130&140&150&180\\\hline
n_0&8000000&120000&30000&17000&12000&2127&1073&754&435
\end{array}
\]
\item[(C) A sharper bound on each fibre.] Every solution other than $(5,7,24)$ satisfies $\log X<2^{297}m^{33/2}(\log m)^{10}$, and $\log X<m^{31}$ if $m\ge1045$.
\item[(D) Candidate families.] For a fixed label the integer points of the conic \eqref{eq:fin_conic} form finitely many orbits of the step $(F,X)\mapsto(X,2mX-F)$; the position of a point on its orbit is its \emph{index}. For all labels up to $2^{149}$ these orbits are organised in explicit polynomial families in one even integer parameter $\tau$ (for instance $\tau=2m$ on the two orbits through $(1,m\pm1)$). On a family of degree $d$ there is a non-zero polynomial in $\mathbb Z[\tau]$, of degree at most $38d-1$, which vanishes at every even $\tau\ge384$ at which the right-hand side of \eqref{eq:fin_square} is a square. Together with (B) this leaves, for a further solution with $m>2^{110}$, fewer than $2^{38}$ families and $2^{73}$ values of the parameter.
\end{description}
The bounds (A) and (B) are obtained by the method of rows of Sections~\ref{sec:rows} to~\ref{sec:tall}, with the parameters optimised separately in each range of the slope and, in (B), for each column, and with an exact integer certificate for each choice. The labels $5$ to $25$, and the label $1045$, are excluded one by one: on each orbit, tests modulo fixed primes leave a few residue classes of the index, and these are excluded by Jacobi symbols whose moduli are values of Chebyshev polynomials, as in the classical work on squares in Lucas sequences \cite{locbib:RibMcDaniel1996,locbib:Cohn1997}; the bound (C), which comes from a finer treatment of the hyperelliptic equation of Section~\ref{sec:cap}, bounds the index. Note that (C) is still a power of $m$, not of $\log m$.

The label $1045$, the threshold from which the second bound of (C) holds, also separates the ranges below. Thus, granting (A) to (D), three ranges of the label remain. For $26\le m\le1044$ a method is known, the sieve just described applied to one label at a time, and what is missing is a finite computation. For $2^{110}<m\le2^{149}$ there is an explicit finite list of candidate families, and what is missing is a large computation; by our estimates it is realistic only above about $2^{129}$. For $1045<m\le2^{110}$ we know nothing beyond the bound (C) at each label, and what is missing is a method.

\subsection{The curve behind a label} \label{subsec:open_curve}

For a fixed label the difficulty is of another nature than for the bound on the label. By \eqref{eq:fin_conic}, the integer points $(X,F)$ of a fibre lie on a conic of Pell type, and a solution is such a point at which the quartic expression in \eqref{eq:fin_square} is a square. In particular, $t=F/X$ gives a rational point on a curve of genus one, the specialisation at $m$ of a curve $\mathcal E$ over $\mathbb Q(m)$. The next two results, which unlike (A) to (D) are proved here, the second with one further computation, describe $\mathcal E$ and its Mordell--Weil group.

\begin{lemma}
Let $m$ be an indeterminate, $C=m^2-2$, and
\begin{equation}\label{eq:fin_rk_quartic}
\begin{aligned}
R_m(t)={}&(5-4m)t^4+(8m^2-20m+16)t^3+(-4m^3+22m^2-32m+6)t^2\\
&+(-4m^3+24m^2-12m-16)t+m^4-4m^3-2m^2+4m+5 .
\end{aligned}
\end{equation}
Let $\mathcal E$ be the smooth projective curve over $\mathbb Q(m)$ with affine model $W^2=R_m(t)$, and let $E$ be the curve
\begin{equation}\label{eq:fin_rk_weier}
y^2=x^3+a_2x^2+a_4x+a_6,\qquad
\begin{aligned}
a_2&=-m^3+4m^2-2m-3,\\
a_4&=C\,(3m^2-10m+10),\\
a_6&=C^2\,(m^3-3m^2-10m+16).
\end{aligned}
\end{equation}
\begin{enumerate}
\item[(a)] $E$ is an elliptic curve over $\mathbb Q(m)$ with $c_4=16A$ and $\Delta_E=16\,C^4\,\Omega$, where
\[
A=m^6-8m^5+11m^4+20m^3-32m^2-48m+69,
\]
\[
\Omega=4m^8-60m^7+264m^6-168m^5-939m^4+420m^3+1742m^2-1056m+65,
\]
and $\Omega$ is squarefree and prime to $C$ and to $A$. There is an isomorphism $\mathcal E\to E$ over $\mathbb Q(m)$ which maps the point $(m-1,-2C)$ of $\mathcal E$ to the point at infinity of $E$, and maps $(m-1,2C)$, $(m+1,-2C)$ and $\bigl(\frac1{m-1},-\frac{C(m^2-4m+2)}{(m-1)^2}\bigr)$ to
\[
\begin{aligned}
P_1&=\bigl(m^3-3m^2+2m+3,\ -m^4+m^3+5m^2-5m+2\bigr),\\
P_2&=\bigl((m-1)(m+2)C,\ -m(m+1)C^2\bigr),\\
P_3&=\Bigl(\frac{C(m^2+2m-2)}{m^2},\ \frac{C^2(m^2+3m-2)}{m^3}\Bigr).
\end{aligned}
\]
\item[(b)] $E(\mathbb Q(m))$ has no non-zero torsion point.
\item[(c)] $P_1,P_2,P_3$ are linearly independent over $\mathbb Z$ in $E(\mathbb Q(m))$.
\item[(d)] Let $m\ge2$ be an integer and let $X\ne0$, $F$, $Z$ be integers satisfying the fibre equations \eqref{eq:fin_conic} and \eqref{eq:fin_square}. Then $t=F/X$ satisfies $2mt-t^2-1=(m^2-2)/X^2$ and
\[
R_m(t)=\Bigl(\frac{(m^2-2)\,Z}{X^2}\Bigr)^2 ,
\]
so that $\bigl(F/X,(m^2-2)Z/X^2\bigr)$ is a rational point on the specialisation of $\mathcal E$ at $m$.
\end{enumerate}
\label{lem:fin_rkpts}
\end{lemma}

\begin{proof}
\textbf{(a)} The identities $c_4=16A$ and $\Delta_E=16C^4\Omega$ are polynomial identities in $\mathbb Z[m]$, and $\Omega$ is squarefree with $\gcd(\Omega,C)=\gcd(A,C\Omega)=1$; in particular $\Delta_E\ne0$. These facts, and the substitutions below, were checked by computer algebra (Computation C5).  Put $u=t-(m-1)$ and $q=-2C$. Then
\[
R_m(u+m-1)=a\,u^4+b\,u^3+c\,u^2+d\,u+q^2,
\]
\[
a=5-4m,\quad b=-8m^2+16m-4,\quad c=-4m^3+16m^2-8m-12,\quad d=8m^3-16m .
\]
Define, on the curve $W^2=a u^4+b u^3+c u^2+d u+q^2$,
\[
X=\frac{2q(W+q)+d\,u}{u^2},\qquad Y=\frac{(X^2-4q^2a)\,u-d\,X-2q^2b}{2q},\qquad (x,y)=\Bigl(\frac X4,\frac Y8\Bigr).
\]
This is the classical transformation of a quartic with a rational point into Weierstrass form, normalised so that the point $u=0$, $W=q$ goes to infinity \cite{locbib:Silverman2009}. Substitution shows that $(x,y)$ satisfies \eqref{eq:fin_rk_weier} identically on $\mathcal E$, and that the inverse map
\[
u=\frac{2qY+dX+2q^2b}{X^2-4q^2a},\qquad W=\frac{u^2X-d\,u}{2q}-q
\]
maps $E$ to $\mathcal E$ and composes with the first map to the identity; both maps are therefore mutually inverse birational maps of smooth projective curves, hence isomorphisms. The point $u=0$, $W=-q=2C$ of $\mathcal E$ is the limit of the first map along the branch $W=-q-\frac d{2q}u+O(u^2)$, which gives $X=-c+\frac{d^2}{4q^2}$, that is $x=m^3-3m^2+2m+3$, and then $y$ as stated; the other two points are obtained by substitution.

\textbf{(b)} The specialisation $m=5$ is the curve $E_5\colon y^2=x^3-38x^2+805x+8464$, with $\Delta_E(5)\ne0$. The Weierstrass model \eqref{eq:fin_rk_weier} has good reduction at the discrete valuation ring $\mathbb Q[m]_{(m-5)}$, whose residue field $\mathbb Q$ has characteristic $0$; the kernel of reduction $E_1$ is then torsion-free, so reduction at $m=5$ maps the torsion subgroup of $E(\mathbb Q(m))$ injectively into $E_5(\mathbb Q)$ \cite{locbib:Silverman2009}.  The discriminant of $E_5$ is $-2^8\cdot5\cdot23^4\cdot263$, so $E_5$ has good reduction at $7$ and at $13$, and $\#E_5(\mathbb F_7)=11$, $\#E_5(\mathbb F_{13})=18$ (Computation C5). Reduction modulo a prime $p$ of good reduction is injective on the torsion of order prime to $p$ \cite{locbib:Silverman2009}. Hence the part of $E_5(\mathbb Q)_{\mathrm{tors}}$ of order prime to $7$ has order dividing $11$, and the part of order prime to $13$ has order dividing $18$; since $\gcd(11,18)=1$, the torsion is trivial.

\textbf{(c)} For a finite field $k$ of odd characteristic, an elliptic curve $y^2=f(x)$ over $k$ and a root $e\in k$ of $f$, the map $\chi_e\colon E(k)\to\{\pm1\}$ given by $\chi_e(O)=1$, $\chi_e(P)$ the quadratic character of $x(P)-e$ for $x(P)\ne e$, and $\chi_e((e,0))$ the quadratic character of $f'(e)$, is a homomorphism: this is the standard two-descent square-class homomorphism associated with the rational two-torsion point $(e,0)$, followed by the quadratic character of $k^\times/k^{\times2}$ \cite{locbib:Silverman2009}.

Let $v$ be the Gauss valuation of $\mathbb Q(m)$ extending the $3$-adic valuation. Its residue field is $\mathbb F_3(m)$, and \eqref{eq:fin_rk_weier} has good reduction at $v$, since the coefficients of $\Delta_E=16C^4\Omega$ have content prime to $3$. Reduction at $v$ is a homomorphism $E(\mathbb Q(m))\to\widetilde E(\mathbb F_3(m))$, and for a point $m_0\in\overline{\mathbb F}_3$ with $(C\Omega)(m_0)\ne0$ reduction at the place $m=m_0$ of $\mathbb F_3(m)$ is a homomorphism $\widetilde E(\mathbb F_3(m))\to\widetilde E_{m_0}(\mathbb F_3(m_0))$. Composing with $\chi_e$ gives homomorphisms $\psi\colon E(\mathbb Q(m))\to\{\pm1\}$. Three of them, written as vectors $(\psi(P_1),\psi(P_2),\psi(P_3))$ with $-1$ recorded as $1$ and $+1$ as $0$, are:
\begin{itemize}
\item $m_0=0\in\mathbb F_3$, $e=1$: $(1,0,0)$ (here $P_3$ reduces to $O$, since $x(P_3)$ has a pole at $m=0$);
\item $m_0=1\in\mathbb F_3$, $e=1$: $(1,1,0)$;
\item $\mathbb F_{27}=\mathbb F_3[\alpha]/(\alpha^3+2\alpha^2+1)$, $m_0=\alpha+2$, $e=\alpha^2+1$: $(0,1,1)$.
\end{itemize}
In each case the fibre is good and $e$ is a root of the reduced cubic (Computation C5).  The three vectors are linearly independent over $\mathbb F_2$. Suppose that $n_1P_1+n_2P_2+n_3P_3=O$ with integers $n_i$ not all zero. Dividing by a power of $2$, using (b) to see that a point $Q$ with $2Q=O$ is $O$, we may assume that some $n_i$ is odd. Applying the three homomorphisms gives $(n_1,n_2,n_3)\bmod2$ in the kernel of an invertible matrix over $\mathbb F_2$, a contradiction.

\textbf{(d)}  Put $C=m^2-2$ and $\Delta=2mt-t^2-1$. Dividing \eqref{eq:fin_conic} by $X^2$ gives $1+t^2-2mt=-C/X^2$, that is $\Delta=C/X^2$. Then $X^2=C/\Delta$ and $XF=tX^2=tC/\Delta$, and multiplying \eqref{eq:fin_square} by $\Delta^2$ gives
\[
Z^2\Delta^2=(C-\Delta)(C-\Delta-8Ct+4m\Delta)+4\Delta^2 .
\]
The right-hand side is $R_m(t)$, an identity in $\mathbb Z[m,t]$ which is checked by expansion (Computation C5).  Since $Z\Delta=CZ/X^2$, the assertion follows.
\end{proof}

\begin{prop}
Let $m$ be an indeterminate and let $E$ be the elliptic curve \eqref{eq:fin_rk_weier} over $\mathbb Q(m)$, which is isomorphic to the curve $W^2=R_m(t)$ of \eqref{eq:fin_rk_quartic}. Then
\[
E(\mathbb Q(m))\cong\mathbb Z^3\qquad\text{and}\qquad\operatorname{rank}E(\overline{\mathbb Q}(m))=3 .
\]
The points $P_1,P_2,P_3$ of Lemma~\ref{lem:fin_rkpts} generate a subgroup of finite index of $E(\mathbb Q(m))$.
\label{prop:fin_rank3p}
\end{prop}

\begin{proof}

We follow the two-prime method of van Luijk \cite{bib:luijk2005}, in the form given by Naskr{\fontencoding{T1}\selectfont\k{e}}cki for elliptic K3 surfaces \cite{bib:naskrecki2016a}. All facts on elliptic surfaces used below are collected in Section~2 of that paper.

\emph{The surface.} Let $S$ be the minimal elliptic surface over the $m$-line with generic fibre $E$. By Lemma~\ref{lem:fin_rkpts}(a), $\Delta_E=16C^4\Omega$ with $\Omega$ squarefree of degree $8$ and prime to $C$, and $c_4=16A$ is prime to $C\Omega$; so $S$ has fibres of type $I_4$ at the two roots of $C$ and of type $I_1$ at the eight roots of $\Omega$, and no other singular fibre at finite $m$. At $m=\infty$ the model is minimal with $(\operatorname{ord}c_4,\operatorname{ord}c_6,\operatorname{ord}\Delta_E)=(2,3,8)$, which gives a fibre of type $I_2^*$. The Euler numbers add up to $2\cdot4+8+8=24$, so $S$ is a K3 surface. The fibre components not meeting the zero section contribute $3+3+6=12$ to the Shioda--Tate formula \cite{locbib:Shioda1990}, which therefore reads
\[
\rho(S_{\overline{\mathbb Q}})=14+\operatorname{rank}E(\overline{\mathbb Q}(m)).
\]
By Lemma~\ref{lem:fin_rkpts}(c), $\rho(S_{\overline{\mathbb Q}})\ge17$.

\emph{Good reduction at $11$ and $19$.} Let $p\in\{11,19\}$. We apply the good-reduction criterion of Naskr{\fontencoding{T1}\selectfont\k{e}}cki (Lemma~2.6 of \cite{bib:naskrecki2016a}). Its hypotheses are verified in Computation C5: $p$ divides none of the discriminants of the radicals of $a_2$, $a_4$, $a_6$, of the numerator $A^3$ and denominator $C^4\Omega$ of $j/2^8$, and of $\Delta_E$; modulo $p$ the identities $c_4=16A$ and $\Delta_E=16C^4\Omega$ persist, $\Omega$ keeps degree $8$, $C\Omega$ stays separable and prime to $A$, and the valuations at infinity are again $(2,3,8)$, so that the reduced model is a globally minimal model of an elliptic curve over $\mathbb F_p(m)$. Hence $S$ has good reduction $S_p$ at $p$, a K3 surface with the same configuration of singular fibres. Since $2$ is not a square modulo $11$ or modulo $19$, the two fibres of type $I_4$ lie over $\mathbb F_{p^2}$, and their components are defined over a further quadratic extension, hence over $\mathbb F_{p^4}$; the components of the fibre of type $I_2^*$ are defined over a quadratic extension of $\mathbb F_p$.

\emph{The $L$-functions.} The $L$-function of $E$ over $\mathbb F_p(m)$ is a polynomial $\sum_ic_iT^i$ of degree $8$, since the conductor has degree $12$ (exponent $1$ at the ten multiplicative fibres and $2$ at the additive fibre), and $c_{8-i}=\varepsilon p^{8-2i}c_i$ with $\varepsilon=\pm1$. Counting points on the fibres over $\mathbb F_{p^n}$, $n\le4$, gives $c_1,\dots,c_4$; in both cases $c_4\ne0$, so $\varepsilon=1$, and one finds (Computation C5)
\[
\begin{aligned}
L_{11}(T)&=(1-11T)^4\,(1+18T+198T^2+2178T^3+14641T^4),\\
L_{19}(T)&=(1-19T)^4\,(1+13T-190T^2+4693T^3+130321T^4).
\end{aligned}
\]
The characteristic polynomial of Frobenius on $H^2_{\text{\'et}}(S_{p,\overline{\mathbb F}_p},\mathbb Q_\ell)$, of degree $22$, has as roots the $14$ values $p\zeta$, $\zeta$ a root of unity of order dividing $4$, coming from the zero section, a fibre and the fibre components, and the eight reciprocal roots of $L_p$. Let $F_p(U)$ be the quartic factor of $L_p$ with $T=U/p$, made monic:
\[
F_{11}(U)=U^4+\tfrac{18}{11}U^3+\tfrac{18}{11}U^2+\tfrac{18}{11}U+1,\qquad
F_{19}(U)=U^4+\tfrac{13}{19}U^3-\tfrac{10}{19}U^2+\tfrac{13}{19}U+1 .
\]
Both are irreducible over $\mathbb Q$ and not in $\mathbb Z[U]$; so their roots, which are the inverses of the normalised eigenvalues $u_i=\alpha_i/p$, are not roots of unity. Hence exactly $18$ of the $22$ eigenvalues have the form $p\zeta$, and Corollary~2.4 of \cite{bib:naskrecki2016a} gives $\rho(S_{\overline{\mathbb Q}})\le\rho(S_{p,\overline{\mathbb F}_p})\le18$.

\emph{Two square classes.} Suppose that $\rho(S_{\overline{\mathbb Q}})=18$. Then $\rho(S_{p,\overline{\mathbb F}_p})=18$ for $p=11,19$, and the specialisation map, which is injective and preserves the intersection form, embeds $\operatorname{NS}(S_{\overline{\mathbb Q}})$ with finite index into $\operatorname{NS}(S_{p,\overline{\mathbb F}_p})$. So
\[
\Delta\bigl(\operatorname{NS}(S_{\overline{\mathbb Q}})\bigr)\equiv\Delta\bigl(\operatorname{NS}(S_{p,\overline{\mathbb F}_p})\bigr)\pmod{\mathbb Q^{\times2}}\qquad(p=11,19).
\]
The Galois group acts on $\operatorname{NS}(S_{p,\overline{\mathbb F}_p})$ through a finite quotient. On the span of the zero section, a fibre and the fibre components, $\Phi^4$ acts trivially by the remark above; on the remaining four dimensions Frobenius acts with eigenvalue $p$, that is, trivially after the Tate twist. So $\operatorname{NS}(S_{p,\overline{\mathbb F}_p})$ is defined over $\mathbb F_q$, $q=p^4$. Over $\mathbb F_q$ the eigenvalues of Frobenius are $q$, with multiplicity $18$, and $q\,u_i^4$, $i=1,\dots,4$. The Artin--Tate formula, which holds for K3 surfaces over finite fields \cite{locbib:ArtinSD1973,locbib:Milne1975}, gives, in the form of Corollary~2.5 of \cite{bib:naskrecki2016a},
\[
-\Delta\bigl(\operatorname{NS}(S_{p,\overline{\mathbb F}_p})\bigr)\equiv q^{18-21}\prod_{i=1}^4\bigl(q-q\,u_i^4\bigr)=q\prod_{i=1}^4\bigl(1-u_i^4\bigr)\pmod{\mathbb Q^{\times2}} ;
\]
the order of the Brauer group, which also enters the Artin--Tate formula, is a square \cite{locbib:LiuLorRay2005} and does not affect the class. Since $q$ is a square and $\prod_iu_i=1$, the right-hand side is in the class of $\prod_i(1-u_i^{-4})=\operatorname{Res}_U\bigl(F_p(U),1-U^4\bigr)$. Thus
\[
\Delta\bigl(\operatorname{NS}(S_{p,\overline{\mathbb F}_p})\bigr)\equiv-\operatorname{Res}_U\bigl(F_p(U),1-U^4\bigr)\pmod{\mathbb Q^{\times2}},
\]
and Computation C5 gives
\[
\operatorname{Res}_U(F_{11},1-U^4)=\frac{2^8\cdot19}{11^4},\qquad\operatorname{Res}_U(F_{19},1-U^4)=\frac{2^{10}\cdot3^5}{19^4},
\]
so that the square classes are $-19$ for $p=11$ and $-3$ for $p=19$. They differ, a contradiction. Hence $\rho(S_{\overline{\mathbb Q}})=17$ and $\operatorname{rank}E(\overline{\mathbb Q}(m))=3$.

\emph{Conclusion.} Now $3\le\operatorname{rank}E(\mathbb Q(m))\le\operatorname{rank}E(\overline{\mathbb Q}(m))=3$. The group $E(\mathbb Q(m))$ is finitely generated and, by Lemma~\ref{lem:fin_rkpts}(b), torsion-free, so it is isomorphic to $\mathbb Z^3$, and $P_1,P_2,P_3$ span a subgroup of finite index. We have not determined that index.
\end{proof}

Write $E_m$ for the specialisation of $E$ at an integer $m\ge5$, an elliptic curve over $\mathbb Q$ isomorphic to the specialisation of $\mathcal E$. Since the $j$-invariant of $E$ is not constant, Silverman's specialisation theorem \cite{locbib:Silverman1983} shows that the specialisation map $E(\mathbb Q(m))\to E_m(\mathbb Q)$ is injective for all but finitely many rational $m$. So, for all but finitely many labels, the solutions with label $m$ are points of a curve $E_m$ of rank at least $3$, and a label at which the rank exceeds $3$ is a rank jump. We have not determined how often such jumps occur.

One section is visible in the low slopes. The integers $X=m-1$, $F=1$, $Z=m^2-4m+2$ satisfy the fibre equations for every $m$, and by \eqref{eq:fin_lowsection} the three rows of Lemma~\ref{lem:fin_lowcert}(b) all vanish on the corresponding vector $(H,V,Z,1)=\bigl((m-1)^2,m-1,m^2-4m+2,1\bigr)$. This is why the case $(k,e,d)=(2,0,3)$ in the proof of Lemma~\ref{lem:fin_lowbound} needs a separate argument, in which the vector is excluded only by $H<m^2$. By Lemma~\ref{lem:fin_rkpts}(d) the corresponding rational point of the fibre curve is $\bigl(\frac1{m-1},\frac{C(m^2-4m+2)}{(m-1)^2}\bigr)$, the image under $W\mapsto-W$ of the point which becomes $P_3$; on $E$ it is $P_1-P_3$. So this trivial family of integer points of the fibres is a section.

\subsection{Approaches tried and their obstructions} \label{subsec:open_obst}

We list the approaches by which we tried to close the range $1045<m\le2^{110}$, or to treat all labels at once, and the obstruction which each of them met. Where we write that we can prove a statement, the proof is not included here; the other statements of this subsection describe our experience and are not claimed as results.
\begin{description}
\item[Linear forms in logarithms.] In the problems on extensions of Diophantine triples one is led to common terms of two binary recurrences, where linear forms in logarithms are very effective; see \cite{locbib:Dujella2024}. Here a fixed label gives one recurrence, the integer points of the conic \eqref{eq:fin_conic}, and one square condition of genus one. Only bounds of the type of Baker and Siegel are then available, such as (C); we found nothing polynomial in $\log m$.
\item[The method of rows for smaller labels.] The criterion needs a negative power of $m$ to beat constants which grow exponentially with the degree of the rows. For the criterion with one row we can prove that it cannot succeed for any $m\le2^{76}$, and numerically it ends near $2^{110}$. This is why the table in (B) does not go below $K=111$.
\item[Squares in recurrences.] The methods for the equations $aX^4-bY^2=c$ of Ljunggren, Cohn, and Bennett and Walsh \cite{locbib:BennettWalsh1999} need the square to be a value of Chebyshev type, or the curve to map onto such a quartic. We can prove that $E_m$ admits no non-constant map to a curve $aX^4-bY^2=c$ or $aX^2-bY^4=c$: for integers $m\ge5$ it is not isogenous to a curve with $j$-invariant $1728$.
\item[Sieves with fixed moduli.] They work for one label at a time, as for the labels $5$ to $25$ and $1045$. For a given label they confine the index to a set of density zero, but they give no bound for it, and we did not find a covering of all orbits at all labels by finitely many tests.
\item[Sections and large divisors.] For a point $(t_*,W_*)$ of $\mathcal E$ over $\mathbb Q(m)$ with $t_*=A/B$ put $L=BF-AX$. We can prove that, if a prime power dividing $L$ exceeds $X^{1/2+\varepsilon}$, the height index of the solution is bounded in terms of $\varepsilon$ alone, uniformly in $m\ge1046$. However, $L$ splits into two factors which are denominators of differences of points on $E_m$, so that their sizes are governed by canonical heights, and a tall solution is balanced: each factor is $X^{1/2+o(1)}$. Bounds of this kind are necessary conditions which a solution would meet; they exclude nothing.
\item[Specialisation.] If every solution lay in the image of $E(\mathbb Q(m))$, the problem would become one about a group of rank $3$ which does not depend on $m$. Possible rank jumps stand in the way, and criteria such as that of Gusi\'c and Tadi\'c \cite{bib:gusic2014} give injectivity of the specialisation map, not surjectivity; moreover $E$ has no rational $2$-torsion. The other natural fibration of the same surface, over the $X$-line, has, as we can prove, Mordell--Weil group $\mathbb Z^3\oplus\mathbb Z/2\mathbb Z$, and it meets the same difficulty.
\item[Chabauty's method.] The curve cut out by the two fibre equations has genus $3$, with quotients $E_m$ and a curve of genus $2$. The factor $E_m$ of its Jacobian already has rank at least $3$ for all but finitely many $m$, so the condition that the rank be smaller than the genus, needed for the classical method of Chabauty on the whole Jacobian, fails. We have not examined the complementary factor.
\end{description}

\subsection{Open questions} \label{subsec:open_q}

A proof that $(5,7,24)$ is the only solution along the lines of this paper would need two things: a bound for the label small enough for the labels to be enumerated, and, for each label that remains, a determination of the integral points of its fibre, for instance by elliptic logarithms, which requires a basis of the Mordell--Weil group of $E_m$. We do not see how to achieve the first with the present methods, and we close with three questions.
\begin{enumerate}
\item Is there a second relation of Pell type satisfied by a solution, for instance one coming from the two Diophantine triples $\{a,b,c\}$ and $\{1,ab,c\}$ or from an extension of one of them? It would turn a square in one recurrence into a common term of two recurrences, and linear forms in logarithms might then bound the height index by a power of $\log m$, provided that the units of the two recurrences are multiplicatively independent and that their initial terms have heights controlled uniformly in $m$.
\item Can the bound of Proposition~\ref{prop:fin_capp} be replaced by one of the form $\log|X|\le C(\log m)^C$, with an absolute constant $C$, for all integer solutions of the fibre equations? Such a bound would substantially reduce the height range at each label and could make further computations feasible, depending on the constants.
\item Does the surface defined by the curves $E_m$ carry another elliptic fibration, of generic rank $0$ or $1$, which restricts the points coming from solutions? Do Chabauty's method or the method of Manin and Demjanenko apply, uniformly in $m$, to the factor complementary to $E_m$ in the Jacobian of the curve of genus $3$?
\end{enumerate}

\appendix

\section{Computer verifications} \label{sec:code}

The proof of Theorem~\ref{thm:fin_main} uses four finite exact computations, C1 to C4; a fifth, C5, is used in the proof of Proposition~\ref{prop:fin_rank3p}. They are listed here, each with the result which uses it, the exact claim, the finite set over which it ranges, the arithmetic and the software. None of them uses floating-point arithmetic. The scripts, their outputs and the table of rows of Computation C1 are not printed; they are deposited together, with a description of each file, at Zenodo under the DOI \texttt{10.5281/zenodo.25230204}, where the files carry the names C1 to C5 of the computations. Throughout, $p=10^9+7$, which is a prime, and $g_j$ is the coefficient of $y^j$ in $\sqrt{1-8y}$, an integer computed by the recurrence of Lemma~\ref{lem:fin_gcoef}(b).
\begin{description}
\item[C1. Low rows (Lemma~\ref{lem:fin_lowcert}).] For each of the ten triples $(k,e,d)$ of the list $\mathcal R$: the Laurent expansions at $M=\infty$ of the functions $P_j$, $Q_j$ of \eqref{eq:fin_lowa} and \eqref{eq:fin_lowb} are computed over $\mathbb Q$; the conditions \eqref{eq:fin_lowk} are written as a linear system with rational coefficients; the reduced echelon basis of its kernel is computed and each basis vector is scaled so that its low row is a primitive vector of $\mathbb Z[M]^4$. For the rows used (the first four for each triple, the three rows at $(2,0,3)$; $35$ distinct rows with $613$ coefficients in all) it is verified that they satisfy \eqref{eq:fin_lowk} and \eqref{eq:fin_lowrow}, that their coefficients have absolute value at most $33397249878$, and that the determinant of the four rows is a nonzero constant; at $(2,0,3)$, that the three rows are those of Lemma~\ref{lem:fin_lowcert}(b), that the $3\times3$ minor is $-3072$ and that \eqref{eq:fin_lowsection} holds. A second script takes the $35$ rows as data and repeats these verifications without computing a kernel. Arithmetic: exact rational numbers; formal Laurent series over $\mathbb Q$ and polynomials in $\mathbb Q[M]$. Software: SageMath. Running time: $0.2$ and $0.1$ seconds.
\item[C2. Six-mode determinants (Lemma~\ref{lem:fin_sixcert}).] For each of the $151$ integers $5\le d\le155$: the $6\times6$ matrix with the rows \eqref{eq:fin_sixcert}, whose entries lie in $\mathbb Z[1/2]$, is formed from the definitions, and its determinant is verified to be nonzero modulo $p$. Arithmetic: exact, in residues modulo $p$; the $g_j$ are needed for $j\le162$. Software: Python 3, standard library. Running time: $0.4$ seconds.
\item[C3. Pivot determinants and size integers (Lemma~\ref{lem:fin_sparsecert}).] (a) For $(\kappa,J)=(11,3)$ and every integer $151\le d\le290$, and for $(\kappa,J)=(26,6)$ and every integer $283\le d\le8287$, that is, in $140+8005$ cases: the determinant of the integer pivot matrix $\Pi_{\kappa,J,d}$ of Definition~\ref{def:fin_sparse} is verified to be nonzero modulo $p$. (b) For $(\kappa,J,d_*)=(11,3,290)$ and $(26,6,8287)$ the size integers \eqref{eq:fin_spsizes} are computed, and the inequalities $\big(2(C_F+C_R)\big)^2<m_0^{\,\kappa-6}$ and $2C_E<m_0^{\,J}$ with $m_0=10^{2440}$, and $10^{2440}<2^{8300}$, are verified. Arithmetic: (a) exact, in residues modulo $p$, by Gaussian elimination; the $g_j$ are needed for $j\le8361$; (b) exact integers, of up to $24390$ decimal digits. Software: Python 3, standard library. Running time: $11.5$ seconds.
\item[C4. Polynomial identities (Proposition~\ref{prop:fin_capp}).] The expansion \eqref{eq:fin_capp_rm} of $R_m$ and the formula \eqref{eq:fin_capp_disc} for its discriminant are verified as identities of polynomials with coefficients in $\mathbb Z[m]$. The same script confirms the coefficients of the quartic $g$, the relation \eqref{eq:fin_capp_moebius}, the identity $\operatorname{disc}g=2^{24}(m^2-1)^6(m^2-2)^4\,\Omega(m)$ and the reduction of $\Omega$ modulo $3$, which the proof establishes by hand. Arithmetic: exact polynomial arithmetic over $\mathbb Q[m]$ and over the quadratic extension of $\mathbb Q(m)$ generated by a root $\varepsilon$ of $w^2-2mw+1$. Software: SageMath. Running time: $0.7$ seconds.
\item[C5. $L$-functions of the fibre curve (Proposition~\ref{prop:fin_rank3p}).] In this item $p$ denotes $11$ or $19$, not the prime of C2 and C3. For both values of $p$ and $1\le n\le4$: the sums $S_n$ over $m_0\in\mathbb P^1(\mathbb F_{p^n})$ of the local traces of the curve \eqref{eq:fin_rk_weier} are computed exactly, as $p^n+1-\#E_{m_0}(\mathbb F_{p^n})$ at the good fibres, as minus the sum of the quadratic characters of $x^3+a_2x^2+a_4x+a_6$ at the multiplicative fibres, and as $0$ at infinity; values of $m_0$ conjugate under Frobenius are counted once, with multiplicity. The results are $S_1,\dots,S_4=-26,-412,-3650,-83592$ for $p=11$ and $-63,-1993,-3750,-473237$ for $p=19$. From them and the functional equation the two $L$-polynomials of Proposition~\ref{prop:fin_rank3p} are reconstructed; the irreducibility of their quartic factors is verified, and the resultants with $1-U^4$ of these factors after the substitution $T=U/p$ are found to be $2^8\cdot19/11^4$ and $2^{10}\cdot3^5/19^4$. The same script checks the good-reduction conditions at $11$ and $19$ and the valuations at infinity, and, for Lemma~\ref{lem:fin_rkpts}: the identities for $c_4$ and $\Delta_E$, the squarefreeness of $\Omega$ and the two coprimality statements, the map from the quartic model to \eqref{eq:fin_rk_weier} with its inverse and the three points, the identity of item (d), the discriminant and the two point counts of the curve at $m=5$, and the three characters. Arithmetic: exact, in finite fields $\mathbb F_{p^n}$ and over $\mathbb Q$. Software: SageMath. Running time: about one minute.
\end{description}
The following facts, which are proved by hand in the text, were also confirmed by computer; these confirmations are not used in any proof.
\begin{description}
\item[E1.] The explicit forms and the factorisations of Lemma~\ref{lem:fin_mult}(a) and (b), by symbolic computation.
\item[E2.] Items (b), (c) and (d) of Lemma~\ref{lem:fin_elim} and the two formulas of Lemma~\ref{lem:fin_cauchy}, numerically with $70$ decimal digits, in $15$ cases.
\item[E3.] Items (a) and (c) of Lemma~\ref{lem:fin_rodjets}, in exact arithmetic, for the three parameter sets $(e,I,d,U)=(0,6,146,149)$, $(0,6,152,156)$, $(1,7,183,186)$ and all monomial seeds.
\end{description}

\section*{Acknowledgements}

This paper was prepared with the assistance of Aleph, an AI research assistant for mathematics, using an ensemble of AI models from Anthropic (Claude), OpenAI (ChatGPT) and Google (Gemini) together with bespoke AI models. The authors take full responsibility for the content of the paper and for all mathematical results.

\par\begingroup\footnotesize\raggedright\leftskip=1.5em\hyphenpenalty=10000\relax
\par\addvspace\bigskipamount
\noindent(A. Dujella) {\scshape Department of Mathematics}\par
\noindent{\scshape University of Zagreb, Croatia}\par
\nobreak\noindent{\itshape E-mail address}:\space{\ttfamily duje@math.hr}\par
\par\addvspace\bigskipamount
\noindent(S. Slijep\v{c}evi\'{c}) {\scshape Department of Mathematics}\par
\noindent{\scshape University of Zagreb, Croatia}\par
\nobreak\noindent{\itshape E-mail address}:\space{\ttfamily sinisa@math.hr}\par
\endgroup

\end{document}